\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\op}{op}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\HS}{HS}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Sym}{\mathbb{S}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\inner}[2]{\langle #1, #2 \rangle}
\newcommand{\Mcount}[1][n]{M_{\mathsf{count}}^{(#1)}}
\newcommand{\Hcount}[1][n]{H_{\mathsf{count}}^{(#1)}}
\newcommand{\gammaF}{\gamma_{\mathrm{F}}}
\newcommand{\gammaE}{\gamma}
\newcommand{\Odd}{\mathcal{O}}
\newcommand{\Forest}{\mathfrak{F}}
\newcommand{\phicot}{\phi_{\mathrm{cot}}}

\title[On Factorization Norms of Prefix Sum Matrices]{On Factorization Norms of Prefix Sum Matrices}

\author{Nikita Kalinin} 
\address{Institute of Science and Technology, Austria}
\email{nikita.kalinin@ist.ac.at}

\author{Jalaj Upadhyay}
\address{Rutgers University, USA}
\email{jalaj.upadhyay@rutgers.edu}

\date{}

\begin{document}

\begin{abstract}
The factorization norms $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ of the $n \times n$ lower-triangular all-ones prefix-sum matrix $\Mcount$ govern optimal worst-case and root-mean-square error in differentially private continual counting, correlated-noise private learning, and triangular truncation. Recently, Henzinger, Kalinin, Upadhyay, and Upadhyay~\cite{henzinger2026tight} established the second-order constant $C^* := \frac{\gammaE + \log(16/\pi)}{\pi}$ with an $O((\log n)^{-1/3})$ upper remainder and proved the finite-$n$ lower bound $\mu_n + \frac{\pi}{8\log n} + O(\log^{-2} n)$, where $\mu_n := \|\Mcount\|_*/n$. Concurrently with our tridiagonal construction below, Wang~\cite{wang2026sharp} obtained an $O((\log\log n)^3/\log^2 n)$ remainder for $\gamma_2$ and $O(\frac{\log\log n}{\log^2 n})$ for $\gammaF$ using two spectral hyperbolic rotations.

We give a different concurrent factorization, improve the third-order remainder of~\cite{wang2026sharp}, and develop an all-orders asymptotic and constructive analysis of both $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=0.5pt,topsep=1.5pt]
    \item \emph{Concurrent tridiagonal spectral factorization and improved $O(\log^{-2} n)$ bound.} We extend the column-normalization approach of~\cite{henzinger2025normalized,henzinger2026tight} to construct a factorization $\Mcount = LR$ with unit columns ($\|R\|_{1\to 2} = 1$) and $\|L\|_{2\to\infty} \le \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right)$. Using an elementary Riccati-angle ODE argument in the dual, we remove all $\log\log n$ factors from both this bound and~\cite{wang2026sharp}, obtaining $\gammaF(\Mcount) \le \gamma_2(\Mcount) \le \mu_n + \frac{\pi}{8\log n} + O(\frac{1}{\log^{2} n})$.
    \item We give an explicit factorization that, for all $n \ge 2$ and $\tau > 0$, has equal squared row and column norms $c_n(\tau) \in [\gamma_2(\Mcount),\, \gamma_2(\Mcount) + \frac{2n-1}{\tau}]$ (within $1/n$ at $\tau = 2n^2$) by averaging polar Gram matrices against a Gibbs density. We also give a binary-tree matrix-geometric-mean construction that achieves the same $1/n$ error in $O(n\log^2 n)$ iterations while storing $O(\log n)$ matrices.
    \item With $X := \log n + \gammaE + \log(16/\pi)$, we prove $\pi\gamma_2(\Mcount) = X + \sum_{r=1}^N a_r X^{-r} + O_N(X^{-N-1})$ for every fixed $N$, with an explicit non-recursive labeled-forest formula whose vertex weights are half-integer divided differences of $1/|x|$, giving $a_1 = \frac{\pi^2}{8}$, $a_2 = \frac{7\zeta(3)}{4}$, and $a_3 = \sum_{m \ge 0}\frac{(H_m + \log 4)^2}{(2m+1)^2} - \frac{\pi^4}{128}$.
\end{enumerate}

We also prove that $\gammaF(\Mcount) < \gamma_2(\Mcount)$ for all $n \ge 2$, and give two explicit convergent series for the exact value of $\gamma_2(\Mcount)^2$.

\bigskip

\noindent \textbf{Disclaimer.} This is a work in progress that we are announcing prematurely to avoid duplicating efforts and after we were communicated by Wang~\cite{wang2026sharp} about their work on December 31st, 2026. We do not claim any intellectual merit in the proof and our contribution is giving an exposition of the construction and the proof to the best of our ability and with the help of AI agents. We will continue updating it and apologize for any oversight. We also want to note that there are few other structural results, characterizations, and constructions that we have from various prompts to Astra 6.3. We have decided not to include them until we have some understanding of it. We used Neon to help create the first draft using our notes and Astra's outputs. Over time, we plan to make it accessible to wider audience (see detailed AI disclosure and version history for more information).

\end{abstract}

\maketitle
\clearpage

\section*{Detailed AI Disclosure and Version History}
\subsection*{Version 1.} The results presented were produced by Astra 6.3 by December 21, 2026 using various prompts  (including the five questions mentioned in Section~\ref{sec:intro}) and to understand reasons behind previous failed attempts by human involved in this project. The results obtained after December 21, 2026 are currently ommitted from version 01. The authors used Neon to understand the idea and to elaborate part of the proof of Theorems~\ref{thm:third-order-riccati}, \ref{thm:forest}, \ref{thm:gammaF-gap} and \ref{thm:cumulant} because the authors do not have any expertise in these topics. Neon was asked to produce a proof that can be verified by any graduate student, and the authors have verified the high-level idea behind these theorems, but have not been able to verify these four results with the rigor required in limited time. We would appreciate any errata or help in exposition of these four results. This version does not include the structural results we had that prompted our past attempts used in proving Theorem~\ref{thm:equal-length} nor does it has the intuitive idea behind Wang's construction~\cite{wang2026sharp} (which is clear from the exposition in \cite{henzinger2026tight}).

\clearpage
\section{Introduction}
\label{sec:intro}

For a real $n \times n$ matrix $M$, its \emph{$\gamma_2$-factorization norm} and \emph{Frobenius factorization norm} $\gammaF$ are defined over all real factorizations $M = LR$ of arbitrary inner dimension $k \ge 1$ by
\[
    \gamma_2(M) \;:=\; \inf_{M = LR} \|L\|_{2\to\infty}\,\|R\|_{1\to 2}
    \qquad\text{and}\qquad
    \gammaF(M) \;:=\; \inf_{M = LR} \frac{1}{\sqrt{n}}\,\|L\|_F\,\|R\|_{1\to 2},
\]
where $\|L\|_{2\to\infty} = \max_{i \in [n]} \|L[i,:]\|_2$ is the largest Euclidean row norm of $L$ and $\|R\|_{1\to 2} = \max_{j \in [n]} \|R[:,j]\|_2$ is the largest Euclidean column norm of $R$. In differential privacy~\cite{dwork2006calibrating}, the matrix mechanism~\cite{li2015matrix,edmonds2020power} shows that $\gamma_2(M)$ and $\gammaF(M)$ govern the optimal worst-case and root-mean-square error of answering linear queries specified by $M$; they also control hereditary discrepancy~\cite{matouvsek2020factorization}, communication complexity~\cite{linial2007lower}, and Schur multiplier operator norms~\cite{bennett1977schur,mathias1993hadamard,davidson2005norms}.

We focus on the $n \times n$ lower-triangular all-ones \emph{prefix-sum} (or \emph{counting}) matrix $\Mcount \in \{0,1\}^{n\times n}$ defined by
\[
    \Mcount[n][i,j] \;=\; \begin{cases} 1, & i \ge j, \\ 0, & \text{otherwise.} \end{cases}
\]

Determining the asymptotics and optimal factorizations of $\Mcount$ is a central question in differentially private continual counting~\cite{dwork2010differential,fichtenberger2023constant,henzinger2023almost,henzinger2024unifying,henzinger2025improved,henzinger2025normalized} and correlated-noise private learning~\cite{pillutla2025correlated}, and also determines the spectral operator norm of lower-triangular truncation $P_n(Z) := \Mcount \circ Z$ on $\C^{n\times n}$~\cite{mathias1993hadamard,davidson2005norms,zhou2016triangular}. Throughout this paper, all logarithms are natural, $\gammaE \approx 0.57721566$ denotes the Euler--Mascheroni constant, and we write
\[
    \mu_n \;:=\; \frac{\|\Mcount\|_*}{n},
    \qquad
    C^* \;:=\; \frac{\gammaE + \log(16/\pi)}{\pi} \;\approx\; 0.70189701,
    \qquad
    X \;:=\; \log n + \gammaE + \log\!\left(\frac{16}{\pi}\right).
\]
By~\cite{henzinger2025normalized}, the normalized nuclear norm satisfies $\mu_n = \frac{X}{\pi} + O\!\left(\frac{\log n}{n}\right)$ and gives the lower bound $\mu_n \le \gammaF(\Mcount) \le \gamma_2(\Mcount)$~\cite{matouvsek2020factorization,henzinger2023almost}.

\begin{table}[b]
\centering
\caption{Progression of asymptotic bounds on $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$, displayed as the excess over $\frac{\log n}{\pi}$ (omitting $o(1)$ terms in earlier works). Here $X = \log n + \gammaE + \log(16/\pi)$ and $C^* = (\gammaE + \log(16/\pi))/\pi \approx 0.7019$.}
\label{tab:history}
\smallskip
\scriptsize
\setlength{\tabcolsep}{1.6pt}
\begin{tabular}{@{}llll@{}}
\toprule
Reference & $\gamma_2(\Mcount) - \frac{\log n}{\pi}$ & $\gammaF(\Mcount) - \frac{\log n}{\pi}$ & Method / Scope \\
\midrule
\cite{mathias1993hadamard} & $\le 1.000$ & $\le 1.000$ & Schur multiplier \\
\cite{matouvsek2020factorization} & $\ge 0.507$ & $\ge 0.507$ & Uniform dual witness \\
\cite{bennett1977schur,fichtenberger2023constant} & $\le 1.0663$ & $\le 1.0663$ & Toeplitz $(\Mcount)^{1/2}$ \\
\cite{dvijotham2024efficient} & $\ge 1.0663$ (Toeplitz) & $\ge 1.0663$ (Toeplitz) & Toeplitz LB \\
\cite{henzinger2025improved} & $\le 1.000$ & $\le 1.000$ & $2n$-circulant DFT \\
\cite{henzinger2025normalized} & $[0.7019,\, 0.8456]$ & $[0.7019,\, 0.7480]$ & Nuclear LB; NSR UB \\
\cite{henzinger2026tight} & $C^* + \Omega(\frac{1}{\log n}),\; O((\log n)^{-1/3})$ & same & Padded SVD; RMS LB \\
\cite{wang2026sharp} (conc.) & $C^* + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right)$ & $C^* + \frac{\pi}{8\log n} + O\!\left(\frac{\log\log n}{\log^2 n}\right)$ & Two spectral rotations \\
\midrule
\textbf{(Thm.~\ref{thm:third-order-tridiag})} & $\mathbf{C^* + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right)}$ & same & \textbf{Tridiag.\ SVD + col.\ norm.} \\
\addlinespace[2pt]
\textbf{(Thm.~\ref{thm:third-order-riccati})} & $\mathbf{C^* + \frac{\pi}{8\log n} + O\!\left(\frac{1}{\log^2 n}\right)}$ & $\mathbf{C^* + \frac{\pi}{8\log n} + O\!\left(\frac{1}{\log^2 n}\right)}$ & \textbf{Riccati ODE dual} \\
\addlinespace[2pt]
\textbf{(Thms.~\ref{thm:equal-length}--\ref{thm:cumulant})} & $\mathbf{C^* + \frac{\pi}{8 X} + \frac{7\zeta(3)}{4\pi X^2} + \cdots}$ & $\mathbf{C^* + \frac{\pi}{8 X} + \frac{7\zeta(3)/4 - \pi^2/8}{\pi X^2} + \cdots}$ & \textbf{Various methods;} \\
\addlinespace[2pt]
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Prior work and concurrent third-order progress.}
Following a sequence of improvements on the second-order constant $c$ in $\frac{\log n}{\pi} + c$ (summarized in Table~\ref{tab:history}), two recent works determined the second- and third-order terms:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item Henzinger, Kalinin, Upadhyay, and Upadhyay~\cite{henzinger2026tight} established the second-order constant $C^*$ for both norms via a padded, interior-clamped spectral factorization achieving $\gammaF(\Mcount) \le \gamma_2(\Mcount) \le \mu_n + O((\log n)^{-1/3})$, and proved the finite-$n$ lower bound
    \[
        \gamma_2(\Mcount) \;\ge\; \gammaF(\Mcount)
        \;\ge\; \sqrt{\frac{2n}{2n+1}\,\mu_n^2 + \frac{n+1}{4n+2}}
        \;=\; \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{1}{\log^2 n}\right),
    \]
    ruling out equality with $\mu_n$ for every $n \ge 2$ (quantifying the strict separation of~\cite{upadhyay2026hadamard}).
    \item Concurrently with our explicit tridiagonal construction in Theorem~\ref{thm:third-order-tridiag}, Wang~\cite{wang2026sharp} constructed explicit square lower-triangular factors by reversing columns to form the symmetric Hankel matrix $\Mcount[N] E_N = U\Sigma\mathcal{S} U^\top$ (with signature $\mathcal{S} = \diag((-1)^{k-1})$) and applying an indefinite hyperbolic rotation $U\sqrt{\Sigma}\,e^{(K_0 + K_1)/2}$ across two disjoint spectral blocks, a low-frequency block $\{1, \dots, M+1\}$ ($M = \lceil\log^8 n\rceil$) and a multi-diagonal high-frequency block $\{L, \dots, N\}$ ($L = \lceil\log^{16} n\rceil$). This gives the three-term expansion
    \[
        \gamma_s(\Mcount) \;=\; \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right) \qquad (s \in \{\mathrm{F}, 2\})
    \]
    (with an $O(\frac{\log\log n}{\log^2 n})$ remainder for $\gammaF$, and the same three-term asymptotics for inclusive and strict triangular truncation).
\end{itemize}

These results leave open five natural questions at third order and beyond:
\begin{enumerate}[label=(Q\arabic*),leftmargin=2.2em,itemsep=2pt]
    \item Can the third-order bound $\mu_n + \frac{\pi}{8\log n} + O((\log\log n)^3/\log^2 n)$ (matching the lower bound in \cite{henzinger2026tight}) be obtained directly by column normalization as in~\cite{henzinger2025normalized,henzinger2026tight}?
    \item Does $\Mcount$ admit an explicit equal-length factorization $\Mcount = LR$ matching $\gamma_2(\Mcount)$ to within $1/n$ both asymptotically and non-asymptotically?
    \item Is there an exact, convergent series expression for $\gamma_2(\Mcount)^2$ at fixed $n$ with rational summands that requires no optimization over dual weights?
    \item Can every coefficient in the asymptotic expansion of $\gamma_2(\Mcount)$ be written explicitly without recursion or integral equations?
    \item Does $\gammaF(\Mcount) < \gamma_2(\Mcount)$ hold for every $n \ge 2$, and at what asymptotic order and constant do the two norms first differ?
\end{enumerate}

In this paper, we answer (Q1)--(Q5).

\subsection{Main Results}
\label{subsec:main-results}

Throughout, let $E_n \in \{0,1\}^{n\times n}$ be the coordinate-reversal permutation matrix ($E_n[i,j] = \one[i + j = n + 1]$), and let
\[
    \Hcount[n] \;:=\; \Mcount E_n \;=\; \big(\one[i + j \ge n + 1]\big)_{i,j=1}^n \;\in\; \Sym^n
\]
be the symmetric Hankel matrix obtained by reversing the columns of $\Mcount$. Reversing columns preserves both $\gamma_2$ and $\gammaF$~\cite{matouvsek2020factorization}. Let $\Delta_{n-1} := \{p \in \R_{\ge 0}^n : \sum_{i=1}^n p_i = 1\}$ be the probability simplex, and $\Delta_{n-1}^\circ := \{p \in \Delta_{n-1} : p_i > 0\;\forall i\}$ its open interior.

Our first two theorems resolve (Q1). First, concurrently with~\cite{wang2026sharp}, Theorem~\ref{thm:third-order-tridiag} gives an explicit spectral factorization using a single low-rank symmetric tridiagonal perturbation followed by interior column normalization.

\begin{theorem}
\label{thm:third-order-tridiag}
Let $n \ge 3$. There is an efficiently computable factorization $\Mcount = LR$ such that every column of $R$ has unit Euclidean norm ($\|R\|_{1\to 2} = 1$) and
\begin{equation}
    \gammaF(\Mcount) \;\le\; \gamma_2(\Mcount) \;\le\; \|L\|_{2\to\infty}
    \;\le\; \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right).
    \label{eq:intro-tridiag-ub}
\end{equation}
\end{theorem}

The construction in Theorem~\ref{thm:third-order-tridiag} differs from the concurrent construction of Wang~\cite{wang2026sharp}: instead of reversing columns to an indefinite Hankel matrix and applying a matrix exponential $e^{(K_0 + K_1)/2}$ across two disjoint spectral blocks reaching $L = \lceil\log^{16} n\rceil$ and acting on $\Omega(N)$ high-frequency modes, we stay within the column-normalization approach of~\cite{henzinger2025normalized,henzinger2026tight} and perturb $S$ by a single symmetric tridiagonal matrix $\mathcal{E}$ ($\le 3$ nonzeros per row).
Moreover, as shown in Proposition~\ref{prop:tridiag-runtime}, this factorization admits an implicit operator representation built in $O(n\log n + \log^{12} n) = O(n\log n)$ preprocessing time and $O(n + \log^8 n) = O(n)$ space, supports matrix--vector multiplication by $L$, $R$, $L^\top$, and $R^\top$ in $O(n\log n + \log^8 n) = O(n\log n)$ arithmetic operations, and can be materialized explicitly as dense matrices in $O(n^2\log n)$ operations (with optional conversion to square lower-triangular $n\times n$ factors via reverse QR in $O(n^3)$ operations).
We next give a dual upper bound that improves upon both Theorem~\ref{thm:third-order-tridiag} and~\cite{wang2026sharp}, removing the $(\log\log n)^3$ factor for $\gamma_2(\Mcount)$ and the $\log\log n$ factor for $\gammaF(\Mcount)$.

\begin{theorem}
\label{thm:third-order-riccati}
As $n \to \infty$, both factorization norms satisfy
\begin{equation}
\begin{aligned}
    \gammaF(\Mcount) \;\le\; \gamma_2(\Mcount)
    &\;\le\; \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{1}{\log^2 n}\right).
\end{aligned}
\label{eq:intro-riccati-ub}
\end{equation}
\end{theorem}

Combined with the finite-$n$ lower bound of~\cite{henzinger2026tight}, Theorem~\ref{thm:third-order-riccati} shows that both $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ have the value $\mu_n + \frac{\pi}{8\log n} + O\left(\frac{1}{\log^{2} n}\right)$.

Our next result answers (Q2) with two all-orders explicit constructions: (i) a continuous construction via Gibbs averaging over the simplex, where every row of $L$ and column of $R$ has the same Euclidean length, and (ii) a finite-arithmetic construction via $n\times n$ matrix geometric means, avoiding high-dimensional integration and asymptotic spectral cutoffs. Both constructions match $\gamma_2(\Mcount)$ to within $1/n$ for every $n \ge 2$.

For $p \in \Delta_{n-1}^\circ$, write $D_p := \diag(p)$, $A(p) := D_p^{1/2} \Hcount[n] D_p^{1/2}$, $f(p) := \Tr |A(p)| = \|A(p)\|_*$, and $C(p) := D_p^{-1/2} |A(p)| D_p^{-1/2}$, where $|A| := (A^2)^{1/2}$. For any $\tau > 0$, define the boundary-vanishing Gibbs probability measure $\mu_\tau$ on $\Delta_{n-1}^\circ$ and the averaged Gram matrix $M(\tau) \in \Sym_{++}^n$ by
\begin{equation}
    M(\tau) \;:=\; \E_{\mu_\tau}\!\left[C(p) + \frac{D_p^{-1}}{\tau}\right],
    \qquad
    d\mu_\tau(p) \;:=\; \frac{e^{\tau f(p)}\prod_{i=1}^n p_i\,dp}{\int\limits_{\Delta_{n-1}} e^{\tau f(q)}\prod_{i=1}^n q_i\,dq},
    \label{eq:intro-gibbs-M}
\end{equation}
where $dp$ is ordinary $(n-1)$-dimensional Lebesgue volume in the first $n-1$ coordinates. Since $|A(p)| \pm A(p) \succeq 0$ implies $C(p) \pm \Hcount[n] \succeq 0$ and hence $M(\tau) \pm \Hcount[n] \succeq 0$, the positive semidefinite square roots $P_\pm(\tau) := ((M(\tau) \pm \Hcount[n])/2)^{1/2}$ exist. For the finite-arithmetic construction, recall the matrix geometric mean $X \# Y := X^{1/2}(X^{-1/2} Y X^{-1/2})^{1/2} X^{1/2}$ on $\Sym_{++}^n$.

\begin{theorem}
\label{thm:equal-length}
Let $n \ge 2$. Then (a) for every $\tau > 0$, set $L \;:=\; \begin{bmatrix} P_+(\tau) & P_-(\tau) \end{bmatrix} \in \R^{n\times 2n}$, and $R \;:=\; \begin{bmatrix} P_+(\tau) \\ -P_-(\tau) \end{bmatrix} E_n \in \R^{2n\times n}.$ Then $LR = \Mcount$, and every row of $L$ and every column of $R$ has the same squared Euclidean length. Furthermore, for all $i, j \in [n]$, 
    \begin{equation}
        \gamma_2(\Mcount) \;\le\; \|L[i,:]\|_2^2 \;=\; \|R[:,j]\|_2^2 \;\le\; \gamma_2(\Mcount) + \frac{2n - 1}{\tau}.
        \label{eq:intro-cn-bound}
    \end{equation}

    (b) Let $N$ be a power of two. Then there exists an algorithm running in $O(n^3 N)$ time that outputs $G \in \Sym_{++}^n$ and numbers $b_0, \dots, b_{N-1} \le \gamma_2(\Mcount)$ such that, setting $L \;:=\; G^{1/2} \in \R^{n\times n}$ and $R \;:=\; G^{-1/2}\Mcount \in \R^{n\times n}$, we have $LR = \Mcount$, $L L^\top = G$, $R^\top R = E_n G E_n$, and
    \begin{equation}
        \gamma_2(\Mcount) \;\le\; \max_{i \in [n]} G[i,i]
        \;\le\; n^{1/(2N)}\!\left(\prod_{k=0}^{N-1} b_k\right)^{1/N}
        \;\le\; n^{1/(2N)}\,\gamma_2(\Mcount).
        \label{eq:intro-gm-bound}
    \end{equation}
\end{theorem}

We prove in Proposition~\ref{prop:gm-runtime} that, in the standard real-arithmetic model, achieving any additive error $\varepsilon \in (0, 1]$ requires $N = \Theta(\frac{\log^2 n}{\varepsilon})$ iterations, $O(\frac{n^3 \log^2 n}{\varepsilon})$ total arithmetic operations, and $O(n^2 \log(\frac{\log n}{\varepsilon}))$ working space. In particular, when $\varepsilon = 1/n$, we need $O(n^4 \log^2 n)$ operations and $O(n^2 \log n)$ space, and for any $\varepsilon = \Theta((\log n)^{-r})$, $O(n^3 \log^{r+2} n)$ operations and $O(n^2 \log\log n)$ space.

Next, we settle (Q3) and the finite-$n$ half of (Q5). For $x = (x_1, \dots, x_n) \in \R^n$, we let $D_x := \diag(x_1, \dots, x_n)$ and define the determinant of the matrix hyperbolic cosine
\[
    \mathcal{D}_n(x) \;:=\; \det(\cosh(\Hcount[n] D_x)).
\]

For a multi-index $\alpha = (\alpha_1, \dots, \alpha_n) \in \Z_{\ge 0}^n$, write $\alpha! := \prod_{i=1}^n \alpha_i!$ and $|\alpha| := \sum_{i=1}^n \alpha_i$. Define $M_0=1$ and for $k \geq 1$,
\begin{equation}
    M_k \;:=\; \binom{n + 2k - 1}{2k}^{-1} \sum_{|\alpha| = 2k} \alpha!\,[x^\alpha]\mathcal{D}_n(x).
    \label{eq:intro-Mk}
\end{equation}

For any fixed $k$, one can truncate $\cosh(\Hcount[n] D_x)$ to the polynomial $\frac{1}{(2r)!}\sum_{r=0}^k (\Hcount[n] D_x)^{2r}$ before taking the determinant, so each $M_k$ is computed efficiently.

\begin{theorem}
\label{thm:finite-n}
We have the following:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
    \item For every integer $n \ge 2$, $\gammaF(\Mcount) \;<\; \gamma_2(\Mcount).$

    \item For every integer $n \ge 1$,
    \begin{equation}
        \gamma_2(\Mcount)^2 \;=\; \frac{1}{2} + \frac{\lceil n/2\rceil}{n(n+1)} + \sum_{k=1}^\infty \frac{M_{k+1} M_{k-1} - M_k^2}{M_k M_{k-1}},
        \label{eq:intro-rational-series}
    \end{equation}
    Equivalently, setting $R_k := M_k / M_{k-1}$ for $k \ge 1$, and for all $k \geq 1$
    \begin{equation}
        \gamma_2(\Mcount)^2 \;=\; M_1 + \sum_{s=0}^\infty \big(R_{2^{s+1}} - R_{2^s}\big)
        \quad \text{and} \quad 
        R_{2k} \;\le\; \gamma_2(\Mcount)^2 \;\le\; 2^{2(n-1)/k} R_{2k}.
        \label{eq:intro-rational-geom}
    \end{equation}
\end{enumerate}
\end{theorem}

We next resolve (Q4) by establishing the complete all-orders inverse-logarithmic expansion of $\pi\gamma_2(\Mcount)$ and expressing every coefficient explicitly via labeled forests and half-integer divided differences. Let $\Forest_m$ denote the set of all simple, undirected, acyclic graphs (forests) on vertex set $[m] = \{1, \dots, m\}$ with \emph{no isolated vertices}. For $F \in \Forest_m$, write $c(F)$ for the number of connected components and $E(F)$ for the edge set. Let $\Odd$ be the positive odd integers and $\Lambda := \Z + \frac{1}{2}$ the half-integer lattice. An \emph{edge labeling} assigns $j_e \in \Odd$ to each $e \in E(F)$; at each vertex $v \in [m]$, let $\mathbf{j}_v$ list the labels of its incident edges in any order.

Define the divided difference of $x \mapsto 1/|x|$ on nonzero real arguments $x_0, \dots, x_l$ by
\begin{equation}
    \Delta(x_0, \dots, x_l) \;:=\; \sum_{b=0}^l \frac{1}{|x_b|\prod_{a \neq b}(x_b - x_a)}
    \label{eq:intro-divdiff}
\end{equation}
for distinct arguments, extended by continuity to coincident arguments (an explicit residue formula covering all multiplicities appears in Proposition~\ref{prop:divdiff-residue}). For a tuple $\mathbf{j} = (j_1, \dots, j_d) \in \Odd^d$ and any odd-sized subset $B \subseteq [d]$ with $|B| = 2m + 1$, define
\begin{equation}
    C_B(s) \;:=\; \frac{(-1)^m ((2m-1)!!)^2}{4^m}\,\frac{s}{2^{|B|+1}}\,\#\Big\{(\epsilon_i)_{i\in B} \in \{-1, 1\}^B : \sum_{i\in B} \epsilon_i j_i = s\Big\},
    \label{eq:intro-CB}
\end{equation}
with $(-1)!! := 1$. Summing over all \emph{ordered} partitions $(B_1, \dots, B_l)$ of $[d]$ into nonempty odd-sized blocks (setting $k_{l+1} := k_1$), define the \emph{arithmetic vertex weight}
\begin{equation}
    V(\mathbf{j}) \;:=\; \frac{1}{2}\sum_{(B_1, \dots, B_l)} \sum_{k_1, \dots, k_l \in \Lambda} \Delta(k_1, \dots, k_l, k_1)\,\prod_{i=1}^l C_{B_i}(k_i + k_{i+1}).
    \label{eq:intro-Vj}
\end{equation}

When $d$ is odd, \eqref{eq:intro-Vj} has only finitely many nonzero summands; when $d$ is even, it reduces to finite sums and absolutely convergent one-dimensional rational sums.

\begin{theorem}
\label{thm:forest}
For every fixed integer $N \ge 1$, as $n \to \infty$,
\begin{equation}
    \gamma_2(\Mcount) \;=\; \frac{1}{\pi}\left(X + \sum_{r=1}^N a_r X^{-r} \right) + O_N\!\left(X^{-N-1}\right),
    \label{eq:intro-all-orders}
\end{equation}
where each coefficient $a_r$ ($r \ge 1$) is given non-recursively by
\begin{equation}
    a_r \;=\; \frac{1}{(r+1)!}\sum_{F \in \Forest_{r+1}} \frac{(-1)^{c(F)-1}(r-1)!}{(r - c(F))!}\,W(F),
    \qquad
    W(F) \;:=\; 2^{|E(F)|}\sum_{\mathbf{j} \in \Odd^{E(F)}} \prod_{v \in F} V(\mathbf{j}_v).
    \label{eq:intro-ar-forest}
\end{equation}
Every sum defining $W(F)$ converges absolutely. Furthermore:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item For every $r \ge 1$, the labeled paths on $r+1$ vertices contribute 
    \[
        S_{r-1} \;:=\; \sum_{m=0}^\infty \frac{(H_m + \log 4)^{r-1}}{(2m+1)^2}
        \qquad \left(H_m := \sum_{i=1}^m \frac{1}{i},\;\; H_0 := 0\right)
    \]
    to $a_r$; all remaining terms in equation~\eqref{eq:intro-ar-forest} come from branched trees or disconnected forests.
    \item The first three coefficients are
    \begin{equation}
        a_1 \;=\; S_0 \;=\; \frac{\pi^2}{8},
        \qquad
        a_2 \;=\; S_1 \;=\; \frac{7\zeta(3)}{4},
        \qquad
        a_3 \;=\; S_2 - \frac{\pi^4}{128}.
        \label{eq:intro-a123}
    \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:forest} gives an asymptotic expansion to arbitrary fixed order.\footnote{It is not known whether the formal series $\sum_{r\ge 1} a_r X^{-r}$ converges.} Combined with the Schur-multiplier identities $\|P_n\| = \gamma_2(\Mcount)$ and $\|P_n^<\| = \gamma_2(\Mcount[n-1])$~\cite{mathias1993hadamard,davidson2005norms,wang2026sharp}, Theorems~\ref{thm:finite-n}(b) and~\ref{thm:forest} give both a convergent rational series and the all-orders inverse-log expansion for inclusive and strict triangular truncation (since $X(n-1) = X(n) + O(1/n)$).

Our next result resolves the asymptotic half of (Q5) by giving the all-orders expansion of $\gammaF(\Mcount)$ and identifying the order and constant at which $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ first separate.

\begin{theorem}
\label{thm:gammaF-gap}
As $n \to \infty$,
\begin{equation*}
    \gamma_2(\Mcount) - \gammaF(\Mcount)
    \;=\; \frac{\pi}{8 X^2} + \frac{7\zeta(3)/2 - \pi^2/8}{\pi X^3} + O\!\left(\frac1{X^4}\right).
\end{equation*}
\end{theorem}

Finally, we connect the equal-length Gibbs construction of Theorem~\ref{thm:equal-length}(a) to the all-orders expansion of Theorem~\ref{thm:forest}, showing that every coefficient $a_j$ is a scaled cumulant limit at $z = 0$ of a spectral fluctuation statistic $Y(p)$ under a tilted Gibbs measure on $\Delta_{n-1}$. Let $m := 2n - 1$ and let $h(p) := m\sigma_{\min}(A(p))$ denote the rescaled smallest singular value of $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$. Set
\[
    B_n \;:=\; \frac{1}{m}\sum_{i=1}^n \csc\!\left(\frac{\pi(i - 1/2)}{m}\right),
    \qquad
    Y(p) \;:=\; \pi\big(f(p) - B_n h(p)\big),
    \qquad
    z_n \;:=\; \frac{1}{\pi B_n}.
\]

We show in Section~\ref{sec:cumulants} that $\max_{p \in \Delta_{n-1}} h(p) = 1$ and the unique solution is $p^0$ where $f(p^0) = B_n$, and $\pi B_n = X + O(1/n)$. Furthermore, if we introduce the two-parameter partition function and its logarithmic derivative
\begin{equation}
    \mathcal{Z}_n(r, z) \;:=\; r^m \int\limits_{\Delta_{n-1}} e^{r(h(p) + z Y(p))}\prod_{i=1}^n p_i\,dp,
    \qquad
    \mathcal{L}_n(r, z) \;:=\; \partial_r \log \mathcal{Z}_n(r, z),
    \label{eq:intro-ZnLn}
\end{equation}
we can satisfy the equal-length requirement at $z = z_n$ via $c_n(\tau) = B_n \mathcal{L}_n(\tau B_n, z_n)$, while $\mathcal{L}_n(r,z)/(\pi z)$ remains a valid equal-length factorization cost throughout $0 < z \le z_n$. More formally, 

\begin{theorem}
\label{thm:cumulant}
Set $r_n := B_n e^n$ and let $p \in \Delta_{n-1}$ follow the tilted Gibbs density proportional to $e^{r_n h(p)}\prod_{i=1}^n p_i$. Then for every fixed integer $j \ge 1$, the coefficient $a_j$ of Theorem~\ref{thm:forest} satisfies
\begin{equation}
    a_j \;=\; \lim_{n\to\infty} [z^{j+1}]\,\mathcal{L}_n(r_n, z)
    \;=\; \lim_{n\to\infty} \frac{r_n^j}{(j+1)!}\,\kappa_{j+1}(Y),
    \label{eq:intro-cumulant}
\end{equation}
where $\kappa_k(Y) := k![s^k]\log\E[e^{sY}]$ denotes the $k$-th cumulant of $Y(p)$ under the tilted density at $z = 0$. In particular, $a_1$ arises from half the scaled variance of $Y$, $a_2$ from one-sixth of the scaled third central moment, and every higher $a_j$ from the $(j+1)$-st cumulant.
\end{theorem}

\subsection{Overview of Techniques}
\label{sec:overview}

In~\cite{henzinger2026tight}, it was explained why orthogonal and unitary factorizations fail to equalize coordinate norms for $\Mcount$, and why breaking shift invariance via two-sided central padding and interior column normalization of the SVD factor gives the second-order constant $C^*$ up to $O((\log n)^{-1/3})$. Going beyond second order proceeds in three stages: (i) third-order spectral cancellation via a single rank-$O(\log^4 n)$ tridiagonal perturbation (Theorem~\ref{thm:third-order-tridiag}, matching~\cite{wang2026sharp} by a different construction); (ii) an elementary Riccati-angle ODE argument (Theorem~\ref{thm:third-order-riccati}) that removes all $\log\log n$ factors in~\cite{wang2026sharp} to reach $O(\log^{-2} n)$; and (iii) nonlinear duality via simplex averaging and SPD congruence geometry (for all-orders equal-length factorizations and exact expression for finite-$n$) together with variational dynamics (for all-orders asymptotics, norm separation, and cumulants) in Theorems~\ref{thm:equal-length}--\ref{thm:cumulant}.

We now give a high-level overview of the ideas behind Theorems~\ref{thm:third-order-tridiag}--\ref{thm:cumulant}.

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:third-order-tridiag}.}
We start from the spectral factorization of the padded counting matrix $\Mcount[N] = U_N \Sigma_N V_N^\top = (\Mcount[N] S^{-1/2}) S^{1/2}$, where $N = n + 2m$ ($m = \lceil n/\log^2 n\rceil$) and $S = ((\Mcount[N])^\top \Mcount[N])^{1/2} = V_N \Sigma_N V_N^\top$. In~\cite{henzinger2026tight}, normalizing the interior $n$ columns of $S^{1/2}$ via clamped diagonal weights $D$ and bounding the summation-by-parts remainder by the operator norm gives a remainder of $O((\log n)^{-1/3})$. Evaluating the squared row norms $\|L[j-m,:]\|_2^2$ directly to order $O(1)$ yields a sharper bound.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\small, scale=0.86, transform shape]
\begin{scope}[shift={(0,0)}]
    \fill[gray!10] (0,0) rectangle (3.0,3.0);
    \fill[teal!14] (0,0.6) rectangle (3.0,2.4);
    \draw[thick, gray!65!black] (0,0) rectangle (3.0,3.0);
    \draw[very thick, teal!75!black] (0,0.6) rectangle (3.0,2.4);
    \node[font=\bfseries\small, teal!75!black] at (1.5,1.5) {$L$};
    \node[above=2pt, font=\scriptsize] at (1.5,3.0) {$N$};
    \node[left=2pt, font=\scriptsize] at (0,2.7) {$m$};
    \node[left=2pt, font=\scriptsize, teal!75!black] at (0,1.5) {$n$};
    \node[left=2pt, font=\scriptsize] at (0,0.3) {$m$};
    \node[below=4pt, font=\scriptsize] at (1.5,0) {$\Mcount[N] D^{1/2}\widetilde{S}^{-1/2}$};
\end{scope}

\node[font=\large] at (3.55,1.5) {$\times$};

\begin{scope}[shift={(4.1,0)}]
    \fill[gray!10] (0,0) rectangle (3.0,3.0);
    \fill[teal!14] (0.6,0) rectangle (2.4,3.0);
    \draw[thick, gray!65!black] (0,0) rectangle (3.0,3.0);
    \draw[very thick, teal!75!black] (0.6,0) rectangle (2.4,3.0);
    \node[font=\bfseries\small, teal!75!black] at (1.5,1.5) {$R$};
    \node[above=2pt, font=\scriptsize] at (0.3,3.0) {$m$};
    \node[above=2pt, font=\scriptsize, teal!75!black] at (1.5,3.0) {$n$};
    \node[above=2pt, font=\scriptsize] at (2.7,3.0) {$m$};
    \node[below=4pt, font=\scriptsize] at (1.5,0) {$\widetilde{S}^{1/2} D^{-1/2}$};
\end{scope}

\node[font=\large] at (7.65,1.5) {$=$};

\begin{scope}[shift={(8.2,0)}]
    \fill[gray!18] (0,0) -- (3.0,0) -- (0,3.0) -- cycle;
    \fill[white] (0.6,0.6) rectangle (2.4,2.4);
    \fill[blue!22] (0.6,0.6) -- (2.4,0.6) -- (0.6,2.4) -- cycle;
    \draw[thick, gray!65!black] (0,0) rectangle (3.0,3.0);
    \draw[dashed, gray!60] (0.6,0) -- (0.6,3.0) (2.4,0) -- (2.4,3.0);
    \draw[dashed, gray!60] (0,0.6) -- (3.0,0.6) (0,2.4) -- (3.0,2.4);
    \draw[very thick, blue!75!black] (0.6,0.6) rectangle (2.4,2.4);
    \node[font=\bfseries\scriptsize, blue!75!black] at (1.18,1.15) {$\Mcount$};
    \node[above=2pt, font=\scriptsize] at (0.3,3.0) {$m$};
    \node[above=2pt, font=\scriptsize, blue!75!black] at (1.5,3.0) {$n$};
    \node[above=2pt, font=\scriptsize] at (2.7,3.0) {$m$};
    \node[below=4pt, font=\scriptsize] at (1.5,0) {$\Mcount[N]$};
\end{scope}

\begin{scope}[shift={(12.25,0)}]
    \fill[gray!6] (0,0) rectangle (3.0,3.0);
    \draw[very thick, gray!65!black] (1.05,1.95) -- (2.92,0.08);
    \fill[red!12] (0,1.95) rectangle (1.05,3.0);
    \draw[thick, red!75!black] (0,1.95) rectangle (1.05,3.0);
    \draw[very thick, red!80!black] (0.08,2.92) -- (0.97,2.03);
    \draw[thick, red!65!black] (0.20,2.95) -- (1.00,2.15);
    \draw[thick, red!65!black] (0.05,2.80) -- (0.85,2.00);
    \draw[thick, gray!65!black] (0,0) rectangle (3.0,3.0);
    \node[above=2pt, font=\scriptsize, red!75!black] at (0.525,3.0) {$2K{+}1$};
    \node[above=2pt, font=\scriptsize, gray!70!black] at (2.025,3.0) {$N{-}2K{-}1$};
    \node[font=\scriptsize, red!75!black, align=center] at (2.02,2.45) {tridiag.\ $\mathcal{E}$\\[-1pt]{\tiny ($\le 3$ nnz/row)}};
    \node[font=\scriptsize, gray!70!black, align=center] at (1.15,0.68) {untouched\\[-1pt]tail $\Sigma_N$};
    \node[below=4pt, font=\scriptsize] at (1.5,0) {$\Sigma_N + \mathcal{E}$ (in $V_N$-basis)};
\end{scope}
\end{tikzpicture}
\caption{\textbf{Construction in Theorem~\ref{thm:third-order-tridiag}: Two-Sided Padding, Truncation, and Low-Rank Tridiagonal Correction.} \emph{Left three panels:} Padding $\Mcount$ symmetrically by $m = \lceil n/\log^2 n\rceil$, normalizing the middle $n$ columns of $\widetilde{S}^{1/2}$ via clamped weights $D$, and restricting to the outlined blocks yields $LR = \Mcount$ with unit columns ($\|R\|_{1\to 2} = 1$). \emph{Right panel:} In the right singular-vector basis $V_N$, the Gram perturbation $\widetilde{S} = V_N(\Sigma_N + \mathcal{E})V_N^\top$ modifies only the leading $(2K+1)\times(2K+1)$ symmetric tridiagonal block ($K = \lceil\log^4 n\rceil$), leaving the remaining $N - 2K - 1$ singular modes unchanged.}
\label{fig:tridiag-padding}
\end{figure}

More specifically, the unperturbed row Gram matrix $A = (\Mcount[N] (\Mcount[N])^\top)^{1/2} = U_N \Sigma_N U_N^\top$ has positive block-sum entries $A[s, t] = \sum_{r=t-s}^{t+s-1} w_r$ ($1 \le s \le t \le N$, where $w_r = \frac{1}{(2N+1)\sin((r+1/2)\theta_1)}$). This makes the diagonal entries of $S$ and $A$ complementary across the interior $I$: setting $x_j := \frac{2j}{2N+1}$ and $\phicot(x) := \frac{1}{\pi}\log\cot(\frac{\pi x}{2})$, we have $S[j,j] = \mu_N + \phicot(x_j) + O(1/m)$ and $A[j,j] = \mu_N - \phicot(x_j) + O(1/m)$. Thus column normalization reduces the diagonal term in $\|L[j-m,:]\|_2^2$ to
\[
    S[j,j]\,A[j,j] \;=\; \mu_N^2 - \phicot(x_j)^2 + o(1),
\]
while summation by parts turns the off-diagonal mixed term $\sum_{s=m+1}^{j-1}\Delta S_s\,A[s,j]$ into a midpoint Riemann sum bounded by the arctanh integral (with $z = \sin(\frac{\pi x_j}{2})$)
\[
    \frac{1}{\pi^2}\int\limits_0^1 \frac{\log((1+v)/(1-v))}{v(1 - z^2 v^2)}\,dv
    \;=\; \frac{1}{4} + \frac{(\artanh z)^2}{\pi^2}
    \;=\; \frac{1}{4} + \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2}.
\]

Since $\phicot(x_j)^2$ and $\phicot(\frac{1-x_j}{2})^2$ do not match pointwise, plain column normalization leaves a nonconstant residual $\phicot(\frac{1-x_j}{2})^2 - \phicot(x_j)^2$ on top of $\mu_N^2 + \frac{1}{4}$.

To remove this residual across all interior rows simultaneously, we truncate the cosine series of $\phicot$ at $K = \lceil\log^4 n\rceil$ to form the zero-mean cosine polynomial $C_K(x) := \phi_K(x)^2 - \phi_K(\frac{1-x}{2})^2 = \sum_{r=1}^{4K}\lambda_r\cos(r\pi x)$, and place its odd frequencies on the diagonal and its even frequencies on the super/sub-diagonal of a $(2K+1)\times(2K+1)$ symmetric tridiagonal matrix $\mathcal{E}$ (Figure~\ref{fig:tridiag-padding}, right). Setting $\widetilde{S} = S + V_N\mathcal{E} V_N^\top$ then gives the first-order diagonal shifts
\begin{align*}
    2\mu_N(\widetilde{S}[j,j] - S[j,j]) &\;=\; C_K(0)\cos^2\!\left(\frac{\pi x_{j-1/2}}{2}\right) + C_K(x_{j-1/2}), \\
    2\mu_N(U_N\mathcal{E}U_N^\top)[j,j] &\;=\; C_K(0)\cos^2\!\left(\frac{\pi x_j}{2}\right) - C_K(x_j).
\end{align*}

The two boundary terms $C_K(0)\cos^2(\frac{\pi x_j}{2})$ have the same sign and cancel in $\tilde{s}_j\widetilde{A}[j,j] = S[j,j] A[j,j] + \mu_N(\tilde{s}_j - S[j,j] - (U_N\mathcal{E}U_N^\top)[j,j]) + O(\frac{\log^3 K}{\mu_N})$, leaving $+C_K(x_j)$ to cancel $\phicot(\frac{1-x_j}{2})^2 - \phicot(x_j)^2$ on $I$. Every squared row norm then equals $\mu_N^2 + \frac{1}{4} + O(\frac{\log^3 K}{\mu_N})$, and taking square roots gives $\mu_N + \frac{1}{8\mu_N} + O(\frac{\log^3 K}{\mu_N^2}) = \mu_n + \frac{\pi}{8\log n} + O(\frac{(\log\log n)^3}{\log^2 n})$.

\begin{table}[t]
\centering
\caption{Comparison between our concurrent third-order spectral construction (Theorem~\ref{thm:third-order-tridiag}, Section~\ref{sec:third-order}) and the two-block hyperbolic-rotation construction~\cite{wang2026sharp}.}
\label{tab:wang-comparison}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.75cm} >{\raggedright\arraybackslash}p{6.0cm} >{\raggedright\arraybackslash}p{6.0cm} @{}}
\toprule
Feature & \textbf{Theorem~\ref{thm:third-order-tridiag} (This work)} & \textbf{Wang~\cite{wang2026sharp} (Concurrent)} \\
\midrule
Method & Column normalization of perturbed right Gram $\widetilde{S} = S + V_N\mathcal{E} V_N^\top$ (direct extension of~\cite{henzinger2025normalized,henzinger2026tight}) & Column reversal to indefinite Hankel $\Mcount[N] E_N = U\Sigma\mathcal{S} U^\top$ followed by indefinite hyperbolic rotation $U\sqrt{\Sigma}\,e^{(K_0 + K_1)/2}$. \\[4pt]
Spectral support \& rank & \textbf{Single low-frequency block} $\{1,\dots,2K+1\}$ with $K = \lceil\log^4 n\rceil$; leaves all $N - 2K - 1$ higher modes untouched. & \textbf{Two disjoint blocks}: low-freq $\{1,\dots,M+1\}$ ($M = \lceil\log^8 n\rceil$) and high-freq $\{L,\dots,N\}$ ($L = \lceil\log^{16} n\rceil$), touching $\Omega(N)$ modes. \\[4pt]
Sparsity of correction & \textbf{Symmetric tridiagonal} $\mathcal{E}$ ($\le 3$ nonzeros per row); odd/even cosine frequencies sit directly on the main/first off-diagonal. & Dense low-frequency skew-commuting generator $K_0$ plus multi-diagonal high-frequency generator $K_1$. \\[4pt]
Matrix operations required & One $(2K+1)\times(2K+1)$ symmetric tridiagonal eigendecomposition for $\widetilde{S}^{\pm 1/2}$ + diagonal clamping $D^{\pm 1/2}$. & Matrix exponential $e^{(K_0 + K_1)/2}$ across $\Omega(N)$ modes followed by reverse QR factorization for lower-triangularity. \\[4pt]
Padding width $m$ & $m = \lceil n/\log^2 n\rceil$ (gives $N/m = O(\sqrt{K})$ and $\mu_N - \mu_n = O(\log^{-2} n)$). & $m = \lceil n/\log^4 n\rceil$ (needed to keep $\sin\alpha \gtrsim \log^{-4} n$ against the $M = \lceil\log^8 n\rceil$ cutoff). \\[4pt]
Factor norms \& shape & Rectangular $n\times N$, $N\times n$ with \textbf{exact unit columns} $\|R[:,j]\|_2 = 1$ (square lower-triangular via QR without loss). & Square $n\times n$ lower-triangular factors after reverse QR; approximately equalized row/column norms. \\[4pt]
Third-order cancellation & Exact positive kernel $A[s,t] = \sum w_r \implies$ exact arctanh mixed integral $\frac{1}{4} + \phicot(\frac{1-x_j}{2})^2$, matched pointwise by $C_K(x_j)$ with identical $C_K(0)\cos^2$ cancellation. & High-frequency $K_1$ cancels the macroscopic $\log\cot$ imbalance; low-frequency $K_0$ flattens the spatial variation of the quadratic term from $K_1$. \\[4pt]
Runtime \& space & \textbf{$O(n\log n + \log^{12} n)$ preprocessing and $O(n\log n + \log^8 n)$ matvec in $O(n)$ space} (via FFT); $O(n^2\log n)$ dense materialization. & Matrix exponential across $\Omega(N)$ modes plus reverse QR of an $N\times n$ matrix: $O(n^3)$ time and $O(n^2)$ space. \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:third-order-riccati}.}
Both our explicit tridiagonal construction (Theorem~\ref{thm:third-order-tridiag}) and Wang's two-block rotation~\cite{wang2026sharp} incur $\operatorname{poly}(\log\log n)$ factors in their third-order remainders ($O(\frac{(\log\log n)^3}{\log^2 n})$ for $\gamma_2$, and $O(\frac{\log\log n}{\log^2 n})$ for $\gammaF$ in~\cite{wang2026sharp}). To remove the $\log\log n$ factors and obtain $O(\log^{-2} n)$ for both $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$, we work directly in the weighted-nuclear-norm dual via Lemma~\ref{lem:cauchy-binet}. Tracking the angle $\frac{\pi}{4} - \theta(s)$ of the evolving vector through the first $n$ distortions gives the scalar Riccati ODE $\theta' = t(k - \sin 2\theta)$, whose difference $\eta = \theta - \theta_0$ from $\theta_0(s) = \arctan(e^{-2ts})$ satisfies an elementary Lyapunov inequality against $\beta(s,t) = \sinh((1-2s)t)/\cosh t$. Combining this low-$t$ Riccati bound ($t < \sqrt{n}$) with a diagonal-conjugation tangent bound ($\sqrt{n} \le t \le n$) via an explicit test function $h_t(s)$ that integrates against $dt/t$ to $\pi\phicot(s)$ cancels the linear term in $k$ and reduces the quadratic term to $\int\limits_0^{1/2}\phicot(s)^2\,ds = \frac{1}{8}$. This gives $\gammaF(\Mcount) \le \gamma_2(\Mcount) \le \mu_n + \frac{\pi}{8\log n} + O(\log^{-2} n)$. Jumping ahead, this can be seen as a simpler version of the Banach-space variational ODE used in Theorem~\ref{thm:forest}.

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:equal-length}.}
By the dual characterization of $\gamma_2$ (Lemma~\ref{lem:dual}), symmetry of $\Hcount[n] = \Mcount E_n$ reduces $\gamma_2(\Mcount)$ to maximizing the concave nuclear-norm functional $f(p) = \Tr |A(p)|$ (where $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$) over the probability simplex $\Delta_{n-1}$. At any interior weight vector $p \in \Delta_{n-1}^\circ$, the matrix $C(p) = D_p^{-1/2} |A(p)| D_p^{-1/2}$ already defines a valid symmetric Gram completion: since $|A(p)| \pm A(p) \succeq 0$, we have $C(p) \pm \Hcount[n] \succeq 0$, so splitting $P_\pm = ((C(p) \pm \Hcount[n])/2)^{1/2}$ factors $\Mcount = LR$ with squared row lengths $C(p)[i,i]$ and squared column lengths $C(p)[n+1-i, n+1-i]$. Moreover, extending $f$ homogeneously to $\R_{>0}^n$, envelope duality gives the exact gradient identity
\[
    \partial_i f(p) \;=\; C(p)[i,i] \qquad \forall i \in [n].
\]

For a generic $p$, the diagonal entries $C(p)[i,i]$ are unequal; at the maximizer $p_*$, stationarity on $\Delta_{n-1}$ equalizes them, but locating $p_*$ requires solving an SDP.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\small, scale=0.77, transform shape]
\begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small, anchor=west] at (-0.2, 3.35) {(a) Equal-length Gibbs averaging on $\Delta_{n-1}$};
    \fill[blue!6] (0.2, 0.45) -- (3.9, 0.45) -- (2.05, 2.95) -- cycle;
    \draw[thick, blue!70!black] (0.2, 0.45) -- (3.9, 0.45) -- (2.05, 2.95) -- cycle;
    \draw[teal!70!black, fill=teal!15, opacity=0.85] (2.15, 1.50) ellipse (0.72 and 0.48);
    \draw[teal!80!black, fill=teal!30, opacity=0.9] (2.15, 1.50) ellipse (0.34 and 0.22);
    \fill[red!75!black] (2.15, 1.50) circle (2.2pt);
    \node[red!75!black, font=\scriptsize, anchor=west] at (2.24, 1.50) {$p_*$};

    \node[font=\scriptsize, blue!70!black, align=center] at (2.05, 0.05) {boundary faces: $w(p) = e^{\tau f(p)}\prod_i p_i = 0$};
    \node[font=\scriptsize, teal!75!black, anchor=west] at (4.15, 2.30) {$\frac{1}{\tau}\partial_i \log w = C(p)[i,i] + \frac{1}{\tau p_i}$};
    \node[font=\scriptsize, teal!75!black, anchor=west] at (4.15, 1.65) {$\int\limits_{\Delta}(\partial_i - \partial_j)w\,dp = 0$};
    \node[font=\scriptsize, blue!70!black, anchor=west] at (4.15, 1.00) {$\Rightarrow M[1,1] = \dots = M[n,n] = c_n(\tau)$};
    \draw[->, thick, teal!75!black] (3.00, 1.60) -- (4.05, 1.60);
\end{scope}

\begin{scope}[shift={(10.05,0)}]
    \node[font=\bfseries\small, anchor=west] at (-0.35, 3.35) {(b) Finite SPD geometric-mean tree ($O(\log n)$ memory)};
    \tikzset{mnode/.style={draw, rounded corners=3pt, thick, font=\scriptsize, inner sep=3.5pt, minimum width=0.85cm, align=center}}
    \node[mnode, fill=blue!7, draw=blue!70!black] (c0) at (0.3, 0.65) {$C_0$};
    \node[mnode, fill=blue!7, draw=blue!70!black] (c1) at (1.55, 0.65) {$C_1$};
    \node[mnode, fill=blue!7, draw=blue!70!black] (c2) at (2.95, 0.65) {$C_2$};
    \node[mnode, fill=blue!7, draw=blue!70!black] (c3) at (4.2, 0.65) {$C_3$};
    \node[font=\scriptsize, gray!70!black] at (5.00, 0.65) {$\cdots$};

    \node[mnode, fill=teal!8, draw=teal!75!black] (m0) at (0.925, 1.72) {$C_0 \# C_1$};
    \node[mnode, fill=teal!8, draw=teal!75!black] (m1) at (3.575, 1.72) {$C_2 \# C_3$};

    \node[mnode, fill=violet!10, draw=violet!75!black, minimum width=2.2cm] (g) at (2.25, 2.74) {$G \in \Sym_{++}^n$: $\Hcount[n] G^{-1} \Hcount[n] = G$};

    \draw[->, thick] (c0.north) -- (m0.south west);
    \draw[->, thick] (c1.north) -- (m0.south east);
    \draw[->, thick] (c2.north) -- (m1.south west);
    \draw[->, thick] (c3.north) -- (m1.south east);
    \draw[->, thick] (m0.north) -- ($(g.south) + (-0.55,0)$);
    \draw[->, thick] (m1.north) -- ($(g.south) + (0.55,0)$);

    \node[font=\scriptsize, violet!75!black, align=center] at (2.35, 0.05) {$p_i^{(k+1)} = p_i^{(k)} C_k[i,i]^2 / b_k^2 \;\Rightarrow\; G[i,i]^{2N} \le n\prod_k b_k^2$};
\end{scope}
\end{tikzpicture}
\caption{\textbf{Constructions in Theorem~\ref{thm:equal-length}.} \textbf{(a)} Averaging $C(p) + \tau^{-1} D_p^{-1}$ against the Gibbs density $w(p) = e^{\tau f(p)}\prod_i p_i$ expresses each diagonal entry as a logarithmic derivative $\frac{1}{\tau}\partial_i \log w$, so zero boundary flux forces $M[1,1] = \dots = M[n,n] = c_n(\tau)$. \textbf{(b)} In the finite-arithmetic construction, multiplicative squared-diagonal weight updates feed a binary tree of matrix geometric means $X \# Y$ on the congruence-invariant set $\Hcount[n] G^{-1} \Hcount[n] = G$, yielding $G[i,i] \le n^{1/(2N)}\gamma_2(\Mcount)$ via a telescoping product.}
\label{fig:equal-length-gm}
\end{figure}

The key idea behind Theorem~\ref{thm:equal-length}(a) is that integration by parts with the Gibbs density function enforces equal diagonal entries without needing to find $p_*$ (Figure~\ref{fig:equal-length-gm}(a)). One can think of this as a continuous multiplicative weights method. AFter multiplying the  weight $e^{\tau f(p)}$ by $\prod_{i=1}^n p_i$, we get the unnormalized density $w(p) = e^{\tau f(p)}\prod_{i=1}^n p_i$ whose logarithmic partial derivatives are
\[
    \frac{1}{\tau}\,\partial_i \log w(p) \;=\; \partial_i f(p) + \frac{1}{\tau p_i} \;=\; C(p)[i,i] + \frac{1}{\tau p_i},
\]
which are the diagonal entries of the positive definite perturbed matrix $C(p) + \tau^{-1} D_p^{-1}$. Because $w$ vanishes on every boundary face of $\Delta_{n-1}$, integrating the tangential derivative $(\partial_i - \partial_j) w$ along every segment $p_i + p_j = \mathrm{const}$ gives zero, forcing all diagonal entries of $M(\tau) = \E_{\mu_\tau}[C(p) + \tau^{-1} D_p^{-1}]$ to be equal. Integrating the radial vector field $e_i - p$ (whose divergence on $\Delta_{n-1}$ is $-(n-1)$) by parts gives their common value as $c_n(\tau) = \E_{\mu_\tau}[f] + \frac{2n-1}{\tau}$, which lies within $\frac{2n-1}{\tau}$ of $\gamma_2(\Mcount)$ for every finite $\tau > 0$.

The finite-arithmetic alternative in Theorem~\ref{thm:equal-length}(b) replaces continuous averaging over $\Delta_{n-1}$ with multiplicative weight updates and geometric-mean averaging on the SPD cone (Figure~\ref{fig:equal-length-gm}(b)). Every $C_k = C(p^{(k)})$ lies in the nonlinear Hankel congruence set $\mathcal{M}_n := \{G \in \Sym_{++}^n : \Hcount[n] G^{-1} \Hcount[n] = G\}$ (because $A|A|^{-1}A = |A|$). Any $G \in \mathcal{M}_n$ immediately factors $\Mcount = G^{1/2}(G^{-1/2}\Mcount)$ with $LL^\top = G$ and $R^\top R = E_n G E_n$. While ordinary arithmetic averaging leaves $\mathcal{M}_n$, the matrix geometric mean $X \# Y$ commutes with inversion and congruence, so $\mathcal{M}_n$ is closed under $X \# Y$. Combining $N = 2^m$ iterates $C_0, \dots, C_{N-1}$ along a binary tree keeps $G \in \mathcal{M}_n$, while Cauchy--Schwarz on $Z X^{-1} Z = Y$ bounds the diagonal entrywise by $Z[i,i]^2 \le X[i,i]\,Y[i,i]$. Updating $p_i^{(k+1)} = p_i^{(k)} C_k[i,i]^2 / b_k^2$ (where $b_k \le \gamma_2(\Mcount)$ is certified by the polar factor $U = \sgn(A)$) turns the product of squared diagonals into a telescoping product, giving $G[i,i]^{2N} \le n p_i^{(N)}\prod_{k=0}^{N-1} b_k^2 \le n\gamma_2(\Mcount)^{2N}$.

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:finite-n}.}
To see why $\gammaF(\Mcount) < \gamma_2(\Mcount)$ for every $n \ge 2$, let $g = \gamma_2(\Mcount)$ and let $\binom{C\;\; \Hcount[n]}{\Hcount[n]\;\; C} \succeq 0$ be a symmetrized optimal Gram completion with $C[i,i] \le g$. The Schur complement yields $\Hcount[n] C^{-1} \Hcount[n] \preceq C$, hence $\det C \ge |\det \Hcount[n]|$. If $\gammaF(\Mcount) = g$ held at a maximizing column weight $q \in \Delta_{n-1}$, factoring $\Hcount[n] D_q^{1/2} = (C^{1/2}/\sqrt{n})(C^{-1/2} \Hcount[n] D_q^{1/2})\cdot\sqrt{n}$ would attain equality in the nuclear-norm Cauchy--Schwarz inequality $\|UV\|_* \le \|U\|_F\|V\|_F$, forcing $C^2/n = \Hcount[n] D_q \Hcount[n]$. Taking determinants and applying AM--GM would force uniform weights $q_i = 1/n$ and $C = |\Hcount[n]|$. This is impossible for $n \ge 2$, because the $(1,1)$-entry of $|\Hcount[n]|$ satisfies $|\Hcount[n]|[1,1] \le (((\Hcount[n])^2)[1,1])^{1/2} = 1$, which is strictly below its average diagonal entry $\mu_n = \frac{1}{n}\Tr |\Hcount[n]| > 1$.

For the weight-free rational series (Theorem~\ref{thm:finite-n}(b)), concavity of $f(p) = \sum_{i=1}^n |\lambda_i(p)|$ on $\Delta_{n-1}$ implies that its maximum $\gamma_2(\Mcount) = \|f\|_\infty$ can be recovered without locating $p_*$ via $L^{2k}$-norms: $\lim_{k\to\infty}(\E[f(p)^{2k}])^{1/(2k)} = \gamma_2(\Mcount)$. To evaluate moments algebraically despite the nonsmooth absolute values $|\lambda_i(p)|$, we introduce independent uniform Rademacher signs $\epsilon_1, \dots, \epsilon_n \in \{\pm 1\}$ and form $Z := \sum_{i=1}^n \epsilon_i \lambda_i(p)$. Conditional on $p$, its moment-generating function is an entire symmetric function of the eigenvalues, and hence a determinant:
\[
    \E[e^{tZ} \mid p] \;=\; \prod_{i=1}^n \cosh(t\lambda_i(p)) \;=\; \det\cosh(t \Hcount[n] D_p) \;=\; \mathcal{D}_n(tp),
\]
since $D_p^{1/2} \Hcount[n] D_p^{1/2}$ is similar to $\Hcount[n] D_p$. Integrating monomials $p^\alpha$ over $\Delta_{n-1}$ via the Dirichlet simplex integral turns $\E[Z^{2k}]$ into the rational number $M_k$ in equation~\eqref{eq:intro-Mk}. Since $|Z| \le f(p)$ with equality on at least two sign patterns, $M_k$ stays within $2^{1-n}$ of $I_k := \E[f(p)^{2k}]$; concavity on the half-scaled simplex $p \mapsto (p+p_*)/2$ (of relative volume $2^{1-n}$) forces $I_{2k} \ge 2^{1-n}\gamma_2(\Mcount)^{2k} I_k$, showing that the monotone ratios $R_k = M_k / M_{k-1}$ converge geometrically to $\gamma_2(\Mcount)^2$.

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:forest}.}
To obtain every order of the inverse-logarithmic expansion for both $\gamma_2$ and $\gammaF$, we pass from the weighted nuclear norm to a continuous $2\times 2$ transfer ODE (Figure~\ref{fig:unified-pipeline}). Writing $T(p, q) := D_p^{1/2}\Mcount D_q^{1/2}$ and $D(t) := \det(I + t^2 T(p,q)T(p,q)^\top)$, the elementary integral $\int\limits_0^\infty \log(1 + t^2 s^2)\frac{dt}{t^2} = \pi s$ gives $\pi\|T(p,q)\|_* = \int\limits_0^\infty \log D(t)\frac{dt}{t^2}$. Because every nonzero minor of $\Mcount$ equals $1$ and corresponds to an interlacing index chain $j_1 \le i_1 < j_2 \le i_2 < \dots < j_r \le i_r$, the Cauchy--Binet formula expresses the $n\times n$ determinant $D(t)$ as the $(1,1)$-entry of a product of $2n$ alternating $2\times 2$ distortions:
\begin{equation}
    D(t) \;=\; e_1^\top B_n \cdots B_1 e_1,
    \qquad
    B_i \;:=\; \begin{pmatrix} 1 & t p_i \\ 0 & 1 \end{pmatrix}\begin{pmatrix} 1 & 0 \\ t q_i & 1 \end{pmatrix}.
    \label{eq:overview-distortions}
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\small, scale=0.73, transform shape,
    box/.style={draw, rounded corners=4pt, thick, align=center, inner sep=5.5pt, minimum height=1.42cm}]
    \node[box, fill=blue!7, draw=blue!70!black] (b1)
        {\textbf{1. Cauchy--Binet Shears}\\[1pt]$\pi\|T(p,q)\|_* = \int\limits_0^\infty \log D(t)\frac{dt}{t^2}$\\[1pt]{\scriptsize $D(t) = e_1^\top B_n\cdots B_1 e_1$}};
    \node[box, fill=teal!7, draw=teal!75!black, right=0.90cm of b1] (b2)
        {\textbf{2. Continuous ODE \& Concavity}\\[1pt]$P' = t\binom{0\;\; e^u}{e^{-u}\;\; 0}P,\; u \in W^{1,1}[0,1]$\\[1pt]{\scriptsize low $t\le H$ concave; tail $t>H$ tangent}};
    \node[box, fill=violet!7, draw=violet!75!black, right=0.90cm of b2] (b3)
        {\textbf{3. Unified Variational Quotient}\\[1pt]$R_{d,h}(z) = \operatorname{stat}_u \frac{1 + z(B_h(u) - d E(u))}{M(u)}$\\[1pt]{\scriptsize $d = 0$: $\gamma_2$; \quad $d = 1$: $\gammaF$ (entropy $E$)}};

    \node[box, fill=red!7, draw=red!75!black, anchor=north] (b5) at ($(b2.south) + (0.05, -1.10)$)
        {\textbf{4b. Relative Entropy (Thm.~\ref{thm:gammaF-gap})}\\[1pt]$\frac{X+B_h-E}{M} - (\frac{X+1+B_h}{M}-1) = \frac{M-1-E}{M}$\\[1pt]{\scriptsize $\gamma_2 - \gammaF = \frac{\pi}{8X^2} + \cdots$; shift $n\mapsto\lfloor en\rfloor$}};
    \node[box, fill=orange!10, draw=orange!75!black, left=0.55cm of b5] (b4)
        {\textbf{4a. Forests \& 1D Dirac (Thm.~\ref{thm:forest})}\\[1pt]$q = 2\sinh(u/2) \Rightarrow q = s\nabla\mathcal{B}_h(q)$\\[1pt]{\scriptsize Lagrange inv.\ $\to \Forest_{r+1}$; $L_u \to V(\mathbf{j})$}};
    \node[box, fill=green!8, draw=green!55!black, right=0.55cm of b5] (b6)
        {\textbf{4c. Dirac $\leftrightarrow$ Sine Grid (Thm.~\ref{thm:cumulant})}\\[1pt]$M(u) = 1 + \sum_{i\ge 1} w_i^\infty(1-\cos d_i)$\\[1pt]{\scriptsize $R_{0,h} \equiv S_{\infty,h} \Rightarrow a_j = \lim \frac{r_n^j}{(j+1)!}\kappa_{j+1}(Y)$}};

    \draw[->, very thick] (b1.east) -- (b2.west);
    \draw[->, very thick] (b2.east) -- (b3.west);
    \draw[->, very thick, orange!75!black] (b3.south) -- ++(0,-0.48) -| (b4.north);
    \draw[->, very thick, red!75!black] (b3.south) -- ++(0,-0.48) -| (b5.north);
    \draw[->, very thick, green!55!black] (b3.south) -- ++(0,-0.48) -| (b6.north);
\end{tikzpicture}
\caption{\textbf{Overview of the Variational Reduction for Theorems~\ref{thm:forest}, \ref{thm:gammaF-gap}, and~\ref{thm:cumulant}.} The Cauchy--Binet formula converts weighted nuclear norms into alternating $2\times 2$ distortions, which reduce with error $O(n^{-\eta})$ (smaller than every power of $1/X$) to a smooth variational quotient $R_{d,h}(z)$ on $W^{1,1}[0,1]$. From $R_{d,h}(z)$ we obtain the labeled-forest expansion via the 1D Dirac operator ($d = 0$), the comparison with $\gammaF$ via the relative-entropy term ($d = 1$), and the residue equivalence with the finite sine grid and tilted Gibbs cumulants.}
\label{fig:unified-pipeline}
\end{figure}

Splitting the $t$-integral at an intermediate cutoff $H \asymp n^\eta$ ($0 < \eta < 1/3$), the low-frequency integral $I_H(k)$ of the continuous shear ODE $P' = t(A_0 + k(s) J)P$ ($|k| \le 1$) is globally concave in $k$ (by an explicit $2\times 2$ determinant identity for its Hessian kernel), while the high-frequency tail $t > H$ is governed by the concave function $\arsinh$ and the Lorentzian path speed $C = \int\limits_0^1 \sqrt{1 - v(s)^2}\,ds$. Reparameterizing $[0,1]$ by equal increments of $\sqrt{1 - v^2}\,ds$ and setting $v = \tanh u$ converts the ODE to $P' = t\binom{0\;\; e^u}{e^{-u}\;\; 0} P$ and turns the discrete optimization into the smooth variational quotient
\begin{equation}
    R_{d,h}(z) \;=\; \operatorname{stat}_{u} \frac{1 + z\big(B_h(u) - d\,E(u)\big)}{M(u)},
    \qquad
    B_h(u) := \int\limits_0^h \log\!\left(\frac{D_u(t)}{\cosh t}\right)\frac{dt}{t^2},
    \qquad
    z = \frac{1}{X},
    \label{eq:overview-quotient}
\end{equation}
where $M(u) = \sqrt{\langle e^u\rangle\langle e^{-u}\rangle}$ (reducing to $\langle\cosh u\rangle$ on antisymmetric $u$) and $E(u) = \log\langle e^u\rangle - \langle u\rangle$. Setting $d = 0$ captures $\gamma_2(\Mcount)$ to error $O(n^{-\eta})$, which is smaller than every fixed power of $1/X$.

At $d = 0$, the hyperbolic change of variable $q := 2\sinh(u/2)$ turns the denominator $M(u) = \int\limits_0^1 \cosh u\,dx$ into the quadratic form $1 + \frac{1}{2}\langle q, q\rangle$. Writing $s := z / R_{0,h}(z)$, stationarity becomes the tree-generating fixed-point equation $q = s\nabla\mathcal{B}_h(q)$, so $T(s) = s\mathcal{B}_h(q) - \frac{1}{2}\langle q, q\rangle$ is the exponential generating function of labeled trees, and Lagrange inversion on $s = z(1 - T(s))$ yields the labeled-forest formula equation~\eqref{eq:intro-ar-forest}. Meanwhile, setting $t = i\pi\lambda$ and gauging $y = (-ie^{u/2} P_2, e^{-u/2} P_1)^\top$ turns the transfer ODE into the eigenvalue equation $L_u y = \lambda y$ for the self-adjoint 1D Dirac operator $L_u = \frac{1}{\pi}\binom{0\;\; -\partial_x - u'/2}{\partial_x - u'/2\;\; 0}$ with boundary conditions $y_1(0) = y_2(1) = 0$, whose unperturbed spectrum is the half-integer lattice $\Lambda = \Z + \frac{1}{2}$. By Hadamard factorization, $B_\infty(u) = \frac{1}{2}\sum_{k \in \Lambda}(|\lambda_k(u)|^{-1} - |k|^{-1})$, so expanding the resolvent of $L_u$ in the odd-cosine basis $e_j(x) = \cos(j\pi x)$ produces the half-integer divided-difference vertex weights equation~\eqref{eq:intro-Vj}.

\medskip\noindent\textbf{Proof of Theorem~\ref{thm:gammaF-gap}.}
In the dual of $\gammaF(\Mcount)$, the row weights are fixed at $p_i = 1/n$ while only the column weights $q \in \Delta_{n-1}$ vary. Passing to a continuous column density $\rho$ on $[0,1]$ yields $P' = t\binom{0\;\; 1}{\rho(y)\;\; 0}P$; changing variables to $dx = \sqrt{\rho}\,dy / C$ ($C = \int\limits_0^1 \sqrt{\rho}\,dy$) restores the same reciprocal transfer system $P' = t\binom{0\;\; e^u}{e^{-u}\;\; 0}P$, except that the high-frequency tail $J_H(\rho) = \int\limits_0^1 \sqrt{\rho}(1 + \log\frac{4n}{H\sqrt{\rho}})\,dy$ drops below the adjustable-row value $j_H(C^2)$ by the relative-entropy loss
\[
    j_H(C^2) - J_H(\rho) \;=\; \int\limits_0^1 \sqrt{\rho}\log\!\left(\frac{\sqrt{\rho}}{C}\right)dy \;=\; C\,E(u),
    \qquad
    E(u) \;=\; \log\langle e^u\rangle - \langle u\rangle \;\ge\; 0.
\]
Thus $\gammaF(\Mcount)$ is governed by the same quotient equation~\eqref{eq:overview-quotient} with $d = 1$. Comparing $d = 1$ at $X$ against $d = 0$ at $X + 1$ (minus $1$) gives the algebraic identity
\[
    \frac{X + B_h(u) - E(u)}{M(u)} - \left(\frac{X + 1 + B_h(u)}{M(u)} - 1\right)
    \;=\; \frac{M(u) - 1 - E(u)}{M(u)}.
\]
Because both $M(u) - 1$ and $E(u)$ begin with $\frac{1}{2}\langle u^2\rangle$ and agree through order $u^3$ on antisymmetric functions (where $E(u) = \log M(u)$, so $M - 1 - \log M = \frac{1}{2}(M - 1)^2 + O(u^6)$), evaluating at the leading antisymmetric function $u_0 = f_h / X + O_h(X^{-2})$ makes the discrepancy start at $X^{-4}$ with coefficient $\frac{1}{2}a_1^2 = \frac{\pi^4}{128}$. 
\medskip\noindent\textbf{Proof of Theorem~\ref{thm:cumulant}.}
To see how the cumulant generating function $\mathcal{L}_n(r_n, z)$ of the tilted Gibbs density at $z = 0$ reproduces every labeled-forest coefficient $a_j$, observe that at $z = 0$ the rescaled smallest singular value $h(p) = (2n-1)\sigma_{\min}(A(p))$ attains its strict maximum $1$ uniquely at $p^0$, with quadratic gap $1 - h(p) \ge \|p - p^0\|_2^2 / 6$ certified by Perron--Frobenius on the tridiagonal inverse $(\Hcount[n])^{-1}$. Setting $r_n = B_n e^n$ localizes all fixed $z$-derivatives of $\mathcal{L}_n(r_n, z)$ and $r_n^{-1}\log\mathcal{Z}_n(r_n, z)$ to the analytic critical value $S_n(z)$ of $\Phi_z(p) = h(p) + z Y(p)$ near $p^0$ up to $O_k(n^{C_k}/r_n)$. Parameterizing the singular values $\sigma_i$ of $A(p)$ via sine-grid displacements $x_i = h/\sigma_i = m\sin((\beta_i - d_i)/m)$ ($\beta_i = \pi(i - \frac{1}{2})$), a reversible tridiagonal path identity and Chebyshev Lagrange interpolation rewrite $\Phi_z(p)$ as
\[
    \Phi_z(p) \;=\; \frac{1 + z\pi\sum_{i=1}^n (1/x_i - 1/x_i^0)}{1 + \sum_{i<n} w_i (1 - \cos d_i)},
    \qquad
    w_i \;:=\; \frac{1}{x_i \prod_{j\ne i}|1 - x_i^2/x_j^2|},
\]
whose critical-point Taylor coefficients converge as $n \to \infty$ to those of the infinite-grid quotient $\Phi_z^\infty(d)$.

To connect $\Phi_z^\infty(d)$ directly to our 1D Dirac quotient equation~\eqref{eq:overview-quotient} at $d = 0$, we establish a direct spectral equivalence (Section~\ref{subsec:dirac-sine-bridge}): for every $u \in H^1_{\mathrm{anti}}[0,1]$ near $0$, letting $x_i(u) = \pi\lambda_i(u) = \beta_i - d_i(u)$ denote the positive Dirac eigenvalues of $L_u$ and $F(z) = D_u(iz)$, applying Cauchy's residue theorem to $\frac{\sin z}{z^2 F(z)}$ and $\frac{Q_2(1;iz)}{z^2 F(z)}$ shows that $\sum_{i\ge 1} w_i^\infty \cos d_i = 1$ and $\sum_{i\ge 1} w_i^\infty = M(u)$, hence
\[
    M(u) \;=\; 1 + \sum_{i=1}^\infty w_i^\infty(d(u))\big(1 - \cos d_i(u)\big).
\]
Moreover, a Hilbert--Schmidt resolvent argument shows that $T: u \mapsto (d_i(u))_{i\ge 1}$ is a local biholomorphism from $H^1_{\mathrm{anti}}[0,1]$ onto $\ell^2(\N)$. Truncating the numerator at finite $h \ge 2$ via $\psi_h(a) = \int\limits_0^h \log(1 + t^2/a^2)\frac{dt}{t^2} = \frac{2}{a}\arctan(\frac{h}{a}) - \frac{1}{h}\log(1 + \frac{h^2}{a^2})$ places the stationary displacement inside $\ell^2(\N)$, forcing $R_{0,h}(z) \equiv S_{\infty, h}(z)$ for all $h \ge 2$. Letting $h \to \infty$ gives $\lim_{n\to\infty}[z^{j+1}]S_n(z) = a_j$ for every $j \ge 1$.

\section{Notations and Preliminaries}
\label{sec:prelim}

\noindent\textbf{Notation.}
For $n \in \N$, we write $[n] := \{1, \dots, n\}$. For a matrix $M \in \R^{m\times n}$, we write $M[i,j]$ for its $(i,j)$-entry, $M[i,:] = e_i^\top M$ for its $i$-th row, and $M[:,j] = M e_j$ for its $j$-th column (and occasionally use subscripts $M_{ij}$ in multi-index expressions when unambiguous). We write $\Sym^n$, $\Sym_+^n$, and $\Sym_{++}^n$ for the spaces of real symmetric, positive semidefinite (PSD), and positive definite (PD) $n \times n$ matrices, with L\"owner order $X \preceq Y \iff Y - X \in \Sym_+^n$. For $A \in \Sym^n$, $|A| := (A^2)^{1/2} \in \Sym_+^n$ denotes its symmetric absolute value. We write $\Delta_{n-1} := \{p \in \R_{\ge 0}^n : \sum_{i=1}^n p_i = 1\}$ for the closed probability simplex, $\Delta_{n-1}^\circ := \{p \in \Delta_{n-1} : p_i > 0\;\forall i\}$ for its relative interior, and $D_v := \diag(v_1, \dots, v_n)$ for $v \in \R^n$. We write $\inner{X}{Y}_F := \Tr(X^\top Y)$ for the Frobenius inner product, $\|X\|_* := \Tr((X^\top X)^{1/2})$ for the nuclear (trace) norm, $\|X\|_F$ for the Frobenius norm, $\|X\|_{\op}$ for the spectral operator norm, and $\|X\|_{\HS}$ for the Hilbert--Schmidt norm on $\ell^2$. For functions on $[0,1]$, we write $\langle v \rangle := \int\limits_0^1 v(x)\,dx$ and $\langle u, v\rangle := \int\limits_0^1 u(x) v(x)\,dx$. For a formal power series $F(z)$, $[z^k]F(z)$ denotes the coefficient of $z^k$. We write $A \lesssim B$ when $A \le C B$ for an absolute constant $C$ (with subscripts such as $\lesssim_k$ indicating dependence on $k$), and $A \asymp B$ when both $A \lesssim B$ and $B \lesssim A$ hold.

We first record the dual characterizations of $\gamma_2$ and $\gammaF$, together with the integral log-determinant representation used in our continuous variational analysis.

\begin{lemma}[Dual Characterizations and Log-Determinant Representation~\cite{haagerup1980decomposition,linial2007lower,henzinger2023almost}]
\label{lem:dual}
For every matrix $M \in \R^{n\times n}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{Weighted nuclear-norm duals:}
    \begin{equation}
        \gamma_2(M) \;=\; \max_{p, q \in \Delta_{n-1}} \big\|D_p^{1/2} M D_q^{1/2}\big\|_*,
        \qquad
        \gammaF(M) \;=\; \max_{q \in \Delta_{n-1}} \frac{1}{\sqrt{n}}\big\|M D_q^{1/2}\big\|_*.
        \label{eq:dual-norms}
    \end{equation}
    Moreover, $(p, q) \mapsto \|D_p^{1/2} M D_q^{1/2}\|_*$ is jointly concave on $\Delta_{n-1} \times \Delta_{n-1}$. In particular, for the symmetric Hankel matrix $\Hcount[n] = \Mcount E_n = (\Hcount[n])^\top$,
    \begin{equation}
        \gamma_2(\Mcount) \;=\; \max_{p \in \Delta_{n-1}} \big\|D_p^{1/2} \Hcount[n] D_p^{1/2}\big\|_*,
        \qquad
        \gammaF(\Mcount) \;=\; \max_{q \in \Delta_{n-1}} \frac{1}{\sqrt{n}}\big\|\Hcount[n] D_q^{1/2}\big\|_*.
        \label{eq:dual-Kn}
    \end{equation}
    \item \emph{Log-determinant integral:} For every $Y \in \R^{n\times n}$,
    \begin{equation}
        \pi\|Y\|_* \;=\; \int\limits_0^\infty \log\det\!\big(I_n + t^2 Y Y^\top\big)\,\frac{dt}{t^2}.
        \label{eq:logdet-nuclear}
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), the dual identities equation~\eqref{eq:dual-norms} are standard~\cite{haagerup1980decomposition,linial2007lower,henzinger2023almost,henzinger2026tight}. Joint concavity of $(p, q) \mapsto \|D_p^{1/2} M D_q^{1/2}\|_*$ follows from the variational identity
\[
    \big\|D_p^{1/2} M D_q^{1/2}\big\|_* \;=\; \inf_{M = LR} \frac{1}{2}\sum_{i=1}^n \big(p_i \|L[i,:]\|_2^2 + q_i \|R[:,i]\|_2^2\big)
\]
(which holds for strictly positive $p, q$ by Cauchy--Schwarz and the SVD of $D_p^{1/2} M D_q^{1/2}$, and extends to the boundary by adding $\varepsilon > 0$ to all weights and letting $\varepsilon \downarrow 0$): it is the pointwise infimum of linear functions of $(p, q)$. Since $\Hcount[n] = \Mcount E_n$ is symmetric and column reversal preserves both $\gamma_2$ and $\gammaF$~\cite{matouvsek2020factorization}, swapping $(p, q) \mapsto (q, p)$ leaves $\|D_p^{1/2} \Hcount[n] D_q^{1/2}\|_*$ unchanged, so averaging $(p, q)$ with $(q, p)$ yields the symmetric diagonal maximum equation~\eqref{eq:dual-Kn} by concavity.

For part~(b), if $s_1, \dots, s_n \ge 0$ are the singular values of $Y$, then $\log\det(I_n + t^2 Y Y^\top) = \sum_{i=1}^n \log(1 + t^2 s_i^2)$. For any $s > 0$, integration by parts gives
\[
    \int\limits_0^\infty \log(1 + t^2 s^2)\,\frac{dt}{t^2}
    \;=\; \left[-\frac{\log(1 + t^2 s^2)}{t}\right]_0^\infty + \int\limits_0^\infty \frac{2 s^2}{1 + t^2 s^2}\,dt
    \;=\; 2s\left[\arctan(ts)\right]_0^\infty \;=\; \pi s,
\]
and the identity holds trivially at $s = 0$. Summing over $i \in [n]$ proves equation~\eqref{eq:logdet-nuclear}.
\end{proof}

We next record the explicit singular value decomposition and normalized nuclear norm of $\Mcount[N]$, used both in Section~\ref{sec:third-order} and for the baseline scale $X$ throughout the paper.

\begin{lemma}[SVD of {$\Mcount[N]$}~\cite{strang2014functions,strang2019linear,henzinger2025normalized}]
\label{lem:nuclear-asymp}
For every integer $N \ge 1$, the counting matrix $\Mcount[N]$ has singular value decomposition $\Mcount[N] = U_N \Sigma_N V_N^\top$, where for $1 \le i, j, k \le N$,
\begin{equation}
    U_N[i,k] \;=\; \frac{2\sin(i\theta_k)}{\sqrt{2N+1}},
    \qquad
    \Sigma_N[k,k] \;=\; \frac{1}{2\sin(\theta_k/2)},
    \qquad
    V_N[j,k] \;=\; \frac{2\cos\!\big((j-\tfrac{1}{2})\theta_k\big)}{\sqrt{2N+1}},
    \label{eq:prelim-svd}
\end{equation}
with angles $\theta_k := \frac{(2k-1)\pi}{2N+1}$. Moreover,
\begin{equation}
    \mu_N \;=\; \frac{\|\Mcount[N]\|_*}{N}
    \;=\; \frac{\log N + \gammaE + \log(16/\pi)}{\pi} + O\!\left(\frac{\log N}{N}\right).
    \label{eq:prelim-mun}
\end{equation}
In particular, $\mu_n = \frac{X}{\pi} + O(\frac{\log n}{n})$, and for $N = n + 2m$ with $m = \lceil n/\log^2 n\rceil$ we have $\mu_N - \mu_n = O(\log^{-2} n)$.
\end{lemma}

Both our $O(\log^{-2} n)$ dual upper bound (Section~\ref{subsec:elem-riccati}) and our all-orders variational reduction (Section~\ref{sec:variational}) rewrite the weighted nuclear-norm determinant $\det(I_n + t^2 T(p,q)T(p,q)^\top)$ as a product of $2n$ alternating $2\times 2$ distortions via the Cauchy--Binet formula. We record this identity here so that both sections can invoke it directly.

\begin{lemma}[Cauchy--Binet Alternating-Shear Representation]
\label{lem:cauchy-binet}
Let $p, q \in \Delta_{n-1}$, set $T(p,q) := D_p^{1/2}\Mcount D_q^{1/2}$, and define $D(t) := \det(I_n + t^2 T(p,q) T(p,q)^\top)$ for $t > 0$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $D(t) = e_1^\top B_n \cdots B_1 e_1$, where
    \begin{equation}
        B_i \;:=\; \begin{pmatrix} 1 & t p_i \\ 0 & 1 \end{pmatrix}\begin{pmatrix} 1 & 0 \\ t q_i & 1 \end{pmatrix} \qquad (i \in [n]).
        \label{eq:prelim-distortions}
    \end{equation}
    \item In the symmetric reversal case $q_i = p_{n+1-i}$ (for which $\|T(p,q)\|_* = \|D_p^{1/2} \Hcount[n] D_p^{1/2}\|_*$), write the $2n$ individual shear factors in equation~\eqref{eq:prelim-distortions} from right to left as $B_n \cdots B_1 = S_{2n} \cdots S_1$, where $S_{2i-1} := \binom{1\;\; 0}{t p_{n+1-i}\;\; 1}$ and $S_{2i} := \binom{1\;\; t p_i}{0\;\; 1}$. Then $S_{2n+1-r} = S_r^\top$ for all $1 \le r \le 2n$; letting $U := S_n \cdots S_1$ denote the product of the first $n$ distortions, we have $B_n \cdots B_1 = U^\top U$ and $D(t) = \|U e_1\|_2^2$, and the lengths of the first $n$ shear intervals (assigning length $p_{n+1-i}/2$ to $S_{2i-1}$ and $p_i/2$ to $S_{2i}$) sum to exactly $\frac{1}{2}$ for every $n \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), the Cauchy--Binet formula expands $D(t)$ as
\[
    \det\!\big(I_n + t^2 T(p,q)T(p,q)^\top\big) \;=\; \sum_{r=0}^n t^{2r}\sum_{I, J} \det\!\big(T(p,q)_{I,J}\big)^2,
\]
summed over index subsets $I = \{i_1 < \dots < i_r\}$ and $J = \{j_1 < \dots < j_r\}$ of $[n]$ (including the empty product $1$ at $r = 0$). A minor $\det((\Mcount)_{I,J})$ is nonzero if and only if $j_1 \le i_1 < j_2 \le i_2 < \dots < j_r \le i_r$: consecutive selected rows must gain one newly available column each to avoid linear dependence, while every interlacing submatrix is unit lower-triangular with determinant~$1$. Reading the matrix product $B_n \cdots B_1 e_1$ from right to left, transitioning from coordinate~$1$ to coordinate~$2$ at step $j_a$ picks up factor $t q_{j_a}$, and transitioning back from coordinate~$2$ to coordinate~$1$ at step $i_a \ge j_a$ picks up factor $t p_{i_a}$; summing over all alternating walks from $e_1$ back to $e_1$ produces
\[
    \sum_{r=0}^n t^{2r}\sum_{j_1 \le i_1 < \dots < j_r \le i_r}\prod_{a=1}^r p_{i_a} q_{j_a} \;=\; D(t).
\]

For~(b), when $q_i = p_{n+1-i}$, direct inspection gives $S_{2n+1-(2i-1)} = S_{2(n+1-i)} = \binom{1\;\; t p_{n+1-i}}{0\;\; 1} = S_{2i-1}^\top$ and $S_{2n+1-2i} = S_{2(n+1-i)-1} = \binom{1\;\; 0}{t p_i\;\; 1} = S_{2i}^\top$ for every $i \in [n]$. Hence $S_{2n}\cdots S_{n+1} = S_1^\top \cdots S_n^\top = U^\top$, so $B_n\cdots B_1 = U^\top U$ and $D(t) = e_1^\top U^\top U e_1 = \|U e_1\|_2^2$. Finally, because each pair $\{S_r, S_{2n+1-r}\}$ carries the same weight ($p_{n+1-i}/2$ or $p_i/2$) and every $p_j/2$ appears twice among the $2n$ distortions (once in the first $n$ and once in the last $n$, including the middle index $p_{(n+1)/2}/2$ when $n$ is odd), the lengths of the first $n$ shear intervals sum to $\frac{1}{2}\sum_{j=1}^n p_j = \frac{1}{2}$.
\end{proof}

Finally, we record the defining properties of the matrix geometric mean on $\Sym_{++}^n$ that we will use in Section~\ref{sec:equal-length}.

\begin{lemma}[Matrix Geometric Mean on $\Sym_{++}^n$~\cite{bhatia2007positive}]
\label{lem:geom-mean}
For $X, Y \in \Sym_{++}^n$, define their matrix geometric mean
\[
    X \# Y \;:=\; X^{1/2}\!\left(X^{-1/2} Y X^{-1/2}\right)^{1/2} X^{1/2} \;\in\; \Sym_{++}^n.
\]
Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $Z = X \# Y$ is the unique positive definite solution of the Riccati equation $Z X^{-1} Z = Y$.
    \item \emph{Inversion and congruence invariance:} $(X \# Y)^{-1} = X^{-1} \# Y^{-1}$, and for every invertible $S \in \R^{n\times n}$, $(S X S^\top) \# (S Y S^\top) = S (X \# Y) S^\top$.
    \item \emph{Entrywise diagonal bound:} For every coordinate $i \in [n]$, $(X \# Y)[i,i]^2 \le X[i,i]\,Y[i,i]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), substituting $Z = X^{1/2}(X^{-1/2} Y X^{-1/2})^{1/2} X^{1/2}$ into $Z X^{-1} Z$ gives $Y$. Conversely, if $Z \in \Sym_{++}^n$ solves $Z X^{-1} Z = Y$, then $(X^{-1/2} Z X^{-1/2})^2 = X^{-1/2} Y X^{-1/2}$, so uniqueness of the positive definite square root forces $Z = X \# Y$, proving~(a). Part~(b) follows directly from uniqueness in~(a): taking inverses in $Z X^{-1} Z = Y$ yields $Z^{-1} X Z^{-1} = Y^{-1}$, while conjugating by $S$ gives $(S Z S^\top)(S X S^\top)^{-1}(S Z S^\top) = S Y S^\top$. For~(c), writing $Z = X \# Y$ and applying Cauchy--Schwarz to the inner product $\langle X^{-1/2} Z e_i, X^{1/2} e_i \rangle = e_i^\top Z e_i = Z[i,i]$ yields
\[
    Z[i,i]^2 \;\le\; \big\|X^{-1/2} Z e_i\big\|_2^2\,\big\|X^{1/2} e_i\big\|_2^2
    \;=\; \big(e_i^\top Z X^{-1} Z e_i\big)\big(e_i^\top X e_i\big)
    \;=\; Y[i,i]\,X[i,i],
\]
using $Z X^{-1} Z = Y$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:third-order-tridiag} and~\ref{thm:third-order-riccati}}
\label{sec:third-order}

In this section, we prove Theorems~\ref{thm:third-order-tridiag} and~\ref{thm:third-order-riccati}. Section~\ref{subsec:tridiag-construction} constructs our concurrent truncated normalized spectral factorization with a single rank-$(2K+1)$ symmetric tridiagonal perturbation and explains how it differs structurally from the two-block hyperbolic-rotation method of~\cite{wang2026sharp}. Section~\ref{subsec:tridiag-proof} proves Theorem~\ref{thm:third-order-tridiag} using the positive block-sum row kernel, the arctanh mixed-term integral, and cancellation of the diagonal cosine-squared boundary terms. Finally, Section~\ref{subsec:elem-riccati} proves Theorem~\ref{thm:third-order-riccati}, improving the third-order upper remainder of both Theorem~\ref{thm:third-order-tridiag} and~\cite{wang2026sharp} to $O(\log^{-2} n)$ for both $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ through an elementary weighted-nuclear-norm dual analysis based on Cauchy--Binet distortions and a scalar Riccati angle ODE.

\subsection{Truncated Normalized Spectral Factorization with Tridiagonal Correction}
\label{subsec:tridiag-construction}

For any integer $N \ge 1$, let $\Mcount[N] = U_N \Sigma_N V_N^\top$ be the explicit singular value decomposition of Lemma~\ref{lem:nuclear-asymp}, and set
\[
    S \;:=\; \big((\Mcount[N])^\top \Mcount[N]\big)^{1/2} \;=\; V_N \Sigma_N V_N^\top \;\in\; \Sym_{++}^N.
\]
Splitting the singular values equally between the two factors yields the unnormalized spectral factorization
\[
    \Mcount[N] \;=\; \big(U_N \Sigma_N^{1/2}\big)\big(\Sigma_N^{1/2} V_N^\top\big) \;=\; \big(\Mcount[N] S^{-1/2}\big) S^{1/2}.
\]
Now fix $n \ge 3$ and set the padding width, padded dimension, and frequency cutoff to
\[
    m \;:=\; \left\lceil \frac{n}{\log^2 n} \right\rceil,
    \qquad
    N \;:=\; n + 2m,
    \qquad
    K \;:=\; \lceil \log^4 n \rceil.
\]
Extending the lower-triangular all-ones pattern by $m$ rows and columns on each side embeds $\Mcount$ as the central $n \times n$ block of $\Mcount[N]$: letting $I := \{m + 1, \dots, m + n\}$ and $\Pi_I^\top := (0_{n\times m}\;\; I_n\;\; 0_{n\times m}) \in \R^{n\times N}$, we have $\Pi_I^\top \Mcount[N] \Pi_I = \Mcount$ (i.e., $\Mcount[N][m+i, m+j] = \Mcount[n][i,j]$ for $1 \le i, j \le n$).

\medskip\noindent\textbf{The low-rank tridiagonal correction.}
Define the normalized grid coordinates (used also at fractional indices $t$) and the cotangent function by
\[
    x_t \;:=\; \frac{2t}{2N + 1},
    \qquad
    \phicot(x) \;:=\; \frac{1}{\pi}\log\cot\!\left(\frac{\pi x}{2}\right) \qquad \text{for} \qquad 0 < x < 1.
\]

As we will show in Section~\ref{subsec:tridiag-proof}, without any spectral perturbation the diagonal contribution to the squared row norm $\|L[j-m,:]\|_2^2$ is $\mu_N^2 - \phicot(x_j)^2 + o(1)$, while the off-diagonal summation-by-parts mixed term contributes at most $\frac{1}{4} + \phicot(\frac{1-x_j}{2})^2 + o(1)$. To cancel both nonconstant terms simultaneously across all retained rows $j \in I$, take the $K$-term cosine truncation of $\phicot$ and define the correction trigonometric polynomial
\begin{equation}
    \phi_K(x) \;:=\; \frac{2}{\pi}\sum_{k=1}^K \frac{\cos((2k-1)\pi x)}{2k-1},
    \qquad
    C_K(x) \;:=\; \phi_K(x)^2 - \phi_K\!\left(\frac{1-x}{2}\right)^{\!2} \;=\; \sum_{r=1}^{4K} \lambda_r \cos(r\pi x).
    \label{eq:tridiag-CK}
\end{equation}

Since every product $\cos((2a-1)\pi x)\cos((2b-1)\pi x)$ produces only even frequencies $2(a+b-1)$ and $2|a-b|$, the substitution $x \mapsto (1-x)/2$ maps $\cos(2r\pi x)$ to $(-1)^r \cos(r\pi x)$ and preserves the constant ($r = 0$) term identically; hence $C_K(x)$ has zero constant term and maximum frequency at most $4K - 2$ (setting $\lambda_r := 0$ for $r > 4K$, and noting $\lambda_{4K-1} = \lambda_{4K} = 0$).

We perturb $S$ in the right singular-vector basis $V_N$ by a single symmetric tridiagonal matrix $\mathcal{E} \in \Sym^N$:
\begin{equation}
\begin{aligned}
    \widetilde{S} &\;:=\; S + V_N \mathcal{E} V_N^\top \;=\; V_N(\Sigma_N + \mathcal{E}) V_N^\top, \\
    \mathcal{E}[k,k] &\;:=\; \frac{2N+1}{4\mu_N}\lambda_{2k-1},
    \qquad
    \mathcal{E}[k,k+1] \;=\; \mathcal{E}[k+1,k] \;:=\; \frac{2N+1}{8\mu_N}\lambda_{2k},
\end{aligned}
\label{eq:tridiag-E}
\end{equation}
with all other entries of $\mathcal{E}$ equal to zero. Since $\lambda_r = 0$ for $r > 4K$, the matrix $\mathcal{E}$ is supported strictly within the leading $(2K+1)\times(2K+1)$ principal block. As shown in Proposition~\ref{prop:corrected-diagonal}, for all sufficiently large $n$ we have $2K + 1 \le N$ and $\widetilde{S} \in \Sym_{++}^N$ (for the finitely many $n \ge 3$ where either condition fails, set $L = \Mcount$ and $R = I_n$).

\medskip\noindent\textbf{Interior column normalization and truncation.}
Since $\|\widetilde{S}^{1/2} e_j\|_2^2 = \widetilde{S}[j,j]$, we normalize the middle $n$ columns of $\widetilde{S}^{1/2}$ to exact unit length while clamping the normalization weights flat across the two discarded $m$-strips (following~\cite{henzinger2025normalized,henzinger2026tight}): define $D := \diag(\tilde{s}_1, \dots, \tilde{s}_N)$ by
\begin{equation}
    \tilde{s}_j \;:=\; \begin{cases}
        \widetilde{S}[m+1, m+1], & 1 \le j \le m, \\
        \widetilde{S}[j, j], & m < j \le N - m, \\
        \widetilde{S}[N-m, N-m], & N - m < j \le N.
    \end{cases}
    \label{eq:tridiag-clamped}
\end{equation}
Inserting $D^{1/2} D^{-1/2}$ into $\Mcount[N] = (\Mcount[N]\widetilde{S}^{-1/2})\widetilde{S}^{1/2}$ gives the padded normalized factorization $\Mcount[N] = (\Mcount[N] D^{1/2}\widetilde{S}^{-1/2})(\widetilde{S}^{1/2} D^{-1/2})$. Applying $\Pi_I^\top$ on the left (retaining rows $m+1, \dots, m+n$) and $\Pi_I$ on the right (retaining columns $m+1, \dots, m+n$), as illustrated in Figure~\ref{fig:tridiag-padding}, produces our \emph{truncated normalized spectral factorization}
\begin{equation}
    L \;:=\; \Pi_I^\top \Mcount[N] D^{1/2} \widetilde{S}^{-1/2} \;\in\; \R^{n\times N},
    \qquad
    R \;:=\; \widetilde{S}^{1/2} D^{-1/2} \Pi_I \;\in\; \R^{N\times n}.
    \label{eq:tridiag-LR}
\end{equation}
By construction, $LR = \Pi_I^\top \Mcount[N] \Pi_I = \Mcount$, and for every $1 \le j \le n$ the $j$-th column of $R$ satisfies
\[
    \|R[:,j]\|_2^2 \;=\; \frac{\|\widetilde{S}^{1/2} e_{m+j}\|_2^2}{\tilde{s}_{m+j}} \;=\; \frac{\widetilde{S}[m+j, m+j]}{\widetilde{S}[m+j, m+j]} \;=\; 1 \quad \implies \quad \|R\|_{1\to 2} = 1.
\]

\begin{remark}[Comparison with Wang~\cite{wang2026sharp}]
\label{rem:compare-wang}
Although equation~\eqref{eq:tridiag-LR} and~\cite{wang2026sharp} independently achieve the same asymptotic third-order upper bound $\mu_n + \frac{\pi}{8\log n} + O((\log\log n)^3/\log^2 n)$, their constructions differ in four structural respects (see also Table~\ref{tab:wang-comparison}):
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{Column normalization vs.\ indefinite hyperbolic rotation:} Wang~\cite{wang2026sharp} reverses columns to the symmetric Hankel matrix $\Mcount[N] E_N = U_N \Sigma_N \mathcal{S} U_N^\top$ (with indefinite signature $\mathcal{S} = \diag((-1)^{k-1})$) and forms $Y = U_N \Sigma_N^{1/2} e^{(K_0 + K_1)/2}$ via symmetric generators anticommuting with $\mathcal{S}$. By contrast, equation~\eqref{eq:tridiag-LR} keeps $\Mcount[N]$ unreversed and remains within the column-normalization framework of~\cite{henzinger2025normalized,henzinger2026tight}: column normalization itself performs the macroscopic $\log\cot$ cancellation, and $\mathcal{E}$ only needs to cancel the residual $\phicot(x_j)^2 - \phicot((1-x_j)/2)^2$ arising from the arctanh mixed-term integral.
    \item \emph{Single rank-$O(\log^4 n)$ tridiagonal block vs.\ two blocks touching $\Omega(N)$ modes:} In~\cite{wang2026sharp}, $K_0$ acts on $\{1, \dots, M+1\}$ ($M = \lceil\log^8 n\rceil$) while a second multi-diagonal generator $K_1$ acts across the high-frequency block $\{L, \dots, N\}$ ($L = \lceil\log^{16} n\rceil$). Here $\mathcal{E}$ is tridiagonal ($\le 3$ nonzeros per row), supported solely on the first $2K + 1 = O(\log^4 n)$ modes, and leaves the remaining $N - 2K - 1$ singular values unchanged.
    \item \emph{Tridiagonal square root vs.\ large matrix exponential:} Because $\Sigma_N + \mathcal{E}$ is block-diagonal with one $(2K+1)\times(2K+1)$ symmetric tridiagonal block and an untouched diagonal tail, computing $\widetilde{S}^{\pm 1/2} = V_N(\Sigma_N + \mathcal{E})^{\pm 1/2} V_N^\top$ requires diagonalizing only a single $(2K+1)\times(2K+1)$ symmetric tridiagonal matrix rather than evaluating a matrix exponential across $\Omega(N)$ modes.
    \item \emph{Exact unit columns and optional lower-triangular square form:} Every column of $R$ in equation~\eqref{eq:tridiag-LR} has unit Euclidean norm ($\|R\|_{1\to 2} = 1$). If square lower-triangular $n\times n$ factors are desired for streaming applications, applying reverse QR orthogonalization $R = Q R_{\mathrm{tri}}$ (with $Q^\top Q = I_n$ and $R_{\mathrm{tri}}$ lower-triangular, as in~\cite{wang2026sharp}) yields $L_{\mathrm{tri}} := LQ$, $R_{\mathrm{tri}}$ with $\|R_{\mathrm{tri}}[:,j]\|_2 = 1$ and $\|L_{\mathrm{tri}}\|_{2\to\infty} \le \|L\|_{2\to\infty}$.
\end{enumerate}
\end{remark}

\subsection{Proof of Theorem~\ref{thm:third-order-tridiag}}
\label{subsec:tridiag-proof}

Since $\|R\|_{1\to 2} = 1$ in equation~\eqref{eq:tridiag-LR} and $\mu_N - \mu_n = O(\log^{-2} n)$ by Lemma~\ref{lem:nuclear-asymp}, proving Theorem~\ref{thm:third-order-tridiag} reduces to showing that for all sufficiently large $n$ and all retained interior indices $m < j \le N - m$,
\begin{equation}
    \|L[j - m, :]\|_2^2 \;\le\; \mu_N^2 + \frac{1}{4} + O\!\left(\frac{\log^3 K}{\mu_N}\right),
    \label{eq:tridiag-goal}
\end{equation}
where $\mu_N \sim \frac{\log n}{\pi}$ and $\log K \sim 4\log\log n$. Throughout this subsection, all asymptotic estimates hold for sufficiently large $n$, with implicit constants independent of $j \in \{m+1, \dots, N - m\}$.

Our first step computes the unperturbed row Gram matrix $A := (\Mcount[N] (\Mcount[N])^\top)^{1/2} = U_N \Sigma_N U_N^\top = \Mcount[N] S^{-1} (\Mcount[N])^\top$. Every entry of $A$ is a contiguous sum of positive weights $w_r$, which gives both the complementary diagonal entries of $S$ and $A$ and the convexity-based kernel bound needed later for the mixed term.

\begin{lemma}
\label{lem:block-sum-kernel}
Set $A := \Mcount[N] S^{-1} (\Mcount[N])^\top = U_N \Sigma_N U_N^\top$, and recall $\theta_k = \frac{(2k-1)\pi}{2N+1}$ from Lemma~\ref{lem:nuclear-asymp}. Define the weights
\[
    w_r \;:=\; \frac{1}{(2N+1)\sin\!\big((r + \tfrac{1}{2})\theta_1\big)} \qquad (0 \le r \le 2N).
\]
Then
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item  $A[s,t] = S[N+1-s, N+1-t]$ for all $1 \le s, t \le N$, and for $1 \le s \le t \le N$,
    \begin{equation}
        A[s, t] \;=\; \sum_{r = t - s}^{t + s - 1} w_r,
        \qquad\text{where}\qquad
        w_r \;=\; w_{2N - r}
        \quad\text{and}\quad
        0 \;<\; w_r \;\le\; \frac{1}{2r + 1} \quad (0 \le r \le N).
        \label{eq:block-sum}
    \end{equation}
    \item  For every $1 \le j \le N$,
    \begin{equation}
        A[j, j] \;=\; \sum_{r = 0}^{2j - 1} w_r,
        \qquad
        S[j, j] \;=\; \sum_{r = 2j - 1}^{2N} w_r,
        \qquad
        S[j, j] + A[j, j] \;=\; \frac{4N\mu_N + 1}{2N + 1} + w_{2j - 1}.
        \label{eq:paired-diag}
    \end{equation}
    Moreover, setting $\Delta S_s := S[s, s] - S[s+1, s+1]$ for $1 \le s < N$, we have
    \begin{equation}
        \Delta S_s \;=\; w_{2s - 1} + w_{2s} \;=\; \phicot(x_s) - \phicot(x_{s+1}) + O\!\left(\frac{1}{\min(s, N - s)^2}\right),
        \label{eq:delta-Ss}
    \end{equation}
    and for all retained indices $m < j \le N - m$,
    \begin{equation}
        S[j, j] \;=\; \mu_N + \phicot(x_j) + O\!\left(\frac{1}{m}\right),
        \qquad
        A[j, j] \;=\; \mu_N - \phicot(x_j) + O\!\left(\frac{1}{m}\right),
        \label{eq:SA-diag-asymp}
    \end{equation}
    with $|\phicot(x_j)| = O(\log K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), reversing both rows and columns of $\Mcount[N]$ yields $(\Mcount[N])^\top$ (i.e., $E_N \Mcount[N] E_N = (\Mcount[N])^\top$), so the same similarity sends $S = ((\Mcount[N])^\top \Mcount[N])^{1/2}$ to $A = (\Mcount[N](\Mcount[N])^\top)^{1/2}$, proving $A[s,t] = S[N+1-s, N+1-t]$. For $1 \le s \le t \le N$, Lemma~\ref{lem:nuclear-asymp} gives
\[
    A[s, t] \;=\; \frac{2}{2N+1}\sum_{k=1}^N \frac{\sin(s\theta_k)\sin(t\theta_k)}{\sin(\theta_k/2)}.
\]
Telescoping $\cos(r\theta) - \cos((r+1)\theta) = 2\sin(\theta/2)\sin((r+\frac{1}{2})\theta)$ yields the identity $\frac{\sin(s\theta)\sin(t\theta)}{\sin(\theta/2)} = \sum_{r=t-s}^{t+s-1} \sin((r+\frac{1}{2})\theta)$. For any $0 \le r \le 2N$, summing the arithmetic progression $\theta_k = (2k-1)\theta_1$ gives
\[
    \frac{2}{2N+1}\sum_{k=1}^N \sin\!\big((r+\tfrac{1}{2})\theta_k\big)
    \;=\; \frac{2\sin^2\!\big(N(r+\tfrac{1}{2})\theta_1\big)}{(2N+1)\sin\!\big((r+\tfrac{1}{2})\theta_1\big)}
    \;=\; \frac{1}{(2N+1)\sin\!\big((r+\tfrac{1}{2})\theta_1\big)} - \frac{(-1)^r}{2N+1},
\]
since $2N(r+\frac{1}{2})\theta_1 = (r+\frac{1}{2})\pi - (r+\frac{1}{2})\theta_1$ implies $\cos(2N(r+\frac{1}{2})\theta_1) = (-1)^r \sin((r+\frac{1}{2})\theta_1)$. Because $t + s - 1 - (t - s) + 1 = 2s$ is even, the alternating terms $(-1)^r/(2N+1)$ cancel identically across the $2s$ consecutive indices in $A[s, t]$, establishing $A[s,t] = \sum_{r=t-s}^{t+s-1} w_r$. Symmetry $w_r = w_{2N-r}$ follows from $(2N - r + \frac{1}{2})\theta_1 = \pi - (r + \frac{1}{2})\theta_1$, and for $0 \le r \le N$ the Jordan inequality $\sin u \ge 2u/\pi$ on $[0, \pi/2]$ gives $0 < w_r \le \frac{1}{(2N+1)\cdot (2/\pi)(r+1/2)\pi/(2N+1)} = \frac{1}{2r+1}$, proving equation~\eqref{eq:block-sum}.

For~(b), applying equation~\eqref{eq:block-sum} to $s = t = j$ and $s = t = N + 1 - j$ (and substituting $r \mapsto 2N - r$ in the latter via $S[j,j] = A[N+1-j, N+1-j]$) gives the first two formulas in equation~\eqref{eq:paired-diag}. Together, the two sums cover $r = 0, \dots, 2N$ with $r = 2j - 1$ counted twice; using $w_N = \frac{1}{2N+1}$ and $w_r = w_{2N-r} = \frac{2\Sigma_N[r+1,r+1]}{2N+1}$ for $0 \le r < N$ yields $\sum_{r=0}^{2N} w_r = \frac{4N\mu_N + 1}{2N+1}$, establishing the third identity in equation~\eqref{eq:paired-diag}.

Subtracting $S[s+1,s+1]$ from $S[s,s]$ gives $\Delta S_s = w_{2s-1} + w_{2s}$. Note that $-\phicot'(x) = \frac{1}{\sin(\pi x)}$, and the two weights $w_{2s-1}$ and $w_{2s}$ evaluate $-\frac{1}{2N+1}\phicot'(x)$ at $x_{s-1/4}$ and $x_{s+1/4}$, respectively. Comparing this two-point Riemann sum against $\int\limits_{x_s}^{x_{s+1}} (-\phicot'(u))\,du = \phicot(x_s) - \phicot(x_{s+1})$ via the mean value theorem (using $|\phicot''(u)| \lesssim \min(u, 1-u)^{-2}$ on $[x_{s-1/4}, x_{s+1}]$) yields equation~\eqref{eq:delta-Ss}. Finally, at the midpoint $j_0 := \lfloor N/2 \rfloor + 1$, the two sums in equation~\eqref{eq:paired-diag} differ by $O(1/N)$ and $\phicot(x_{j_0}) = O(1/N)$, so $S[j_0, j_0] = \mu_N + O(\log N / N)$ and $A[j_0, j_0] = \mu_N + O(\log N / N)$. Summing equation~\eqref{eq:delta-Ss} from $j_0$ to any $m < j \le N - m$ and combining with equation~\eqref{eq:paired-diag} gives equation~\eqref{eq:SA-diag-asymp} (noting $\frac{\log N}{N} = O(\frac{1}{m})$ and $|\phicot(x_j)| = O(\log(N/m)) = O(\log K)$ since $N/m = O(\log^2 n) = O(\sqrt{K})$).
\end{proof}

Next, we bound the approximation error, Fourier coefficients, and derivatives of the correction polynomial $C_K(x) = \phi_K(x)^2 - \phi_K(\frac{1-x}{2})^2 = \sum_{r=1}^{4K}\lambda_r\cos(r\pi x)$ in equation~\eqref{eq:tridiag-CK}. These bounds will control both the operator norm of the tridiagonal perturbation $\mathcal{E}$ and the variation of the perturbed column weights $\tilde{s}_j$.

\begin{lemma}[Approximation and Derivative Bounds for the Correction Polynomial]
\label{lem:correction-poly}
For all retained indices $m < j \le N - m$, the correction polynomial $C_K(x) = \sum_{r=1}^{4K} \lambda_r \cos(r\pi x)$ in equation~\eqref{eq:tridiag-CK} satisfies
\begin{equation}
    C_K(x_j) \;=\; \phicot(x_j)^2 - \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2} + O\!\left(\frac{\log K}{\sqrt{K}}\right).
    \label{eq:CK-approx}
\end{equation}
Moreover, its coefficients and derivative obey the global estimates
\begin{equation}
    \max_{1 \le r \le 4K} r |\lambda_r| \;=\; O(\log K),
    \qquad
    \|C_K\|_\infty + \int\limits_0^1 |C_K'(x)|\,dx \;=\; O(\log^2 K),
    \qquad
    \|C_K'\|_\infty \;=\; O(K\log K).
    \label{eq:CK-bounds}
\end{equation}
\end{lemma}

\begin{proof}
Taking real parts in the power series $\log\frac{1+z}{1-z} = 2\sum_{k=1}^\infty \frac{z^{2k-1}}{2k-1}$ as $z \to e^{i\pi x}$ radially (for $0 < x < 1$) gives the exact Fourier cosine series $\phicot(x) = \frac{2}{\pi}\sum_{k=1}^\infty \frac{\cos((2k-1)\pi x)}{2k-1}$. Because the partial sums of $\cos((2k-1)\pi x)$ are bounded by $O(1/\sin(\pi x))$, summation by parts yields
\[
    |\phicot(x) - \phi_K(x)| \;=\; O\!\left(\frac{1}{K\sin(\pi x)}\right) \qquad (0 < x < 1).
\]
For $m < j \le N - m$, both $x_j$ and $(1 - x_j)/2$ stay at distance at least $\frac{m}{2N+1}$ from $0$ and $1$, so $\frac{1}{K\sin(\pi x)} = O(\frac{N}{Km}) = O(\frac{1}{\sqrt{K}})$ since $N/m = O(\log^2 n) = O(\sqrt{K})$. Combined with $\|\phi_K\|_\infty \le \frac{2}{\pi}\sum_{k=1}^K \frac{1}{2k-1} = O(\log K)$, this yields equation~\eqref{eq:CK-approx}.

To prove equation~\eqref{eq:CK-bounds}, expand $\phi_K(x)^2$: each pair of odd frequencies $u, v \in \{1, 3, \dots, 2K-1\}$ contributes $O(\frac{1}{uv})$ to the cosine frequencies $r = u + v$ and $r = |u - v|$. Multiplying by $r$ gives $O(\frac{1}{u} + \frac{1}{v})$, and for each fixed $r$ a given $u$ has at most three partners $v$ (namely $r - u$, $u - r$, and $u + r$). Summing over $u \le 2K$ yields $O(\log K)$; replacing $x$ by $(1-x)/2$ merely halves the frequencies and multiplies coefficients by $\pm 1$, proving $\max_r r|\lambda_r| = O(\log K)$. Finally, summing the geometric progression in $\phi_K'(x) = -2\sum_{k=1}^K \sin((2k-1)\pi x)$ yields $|\phi_K'(x)| = O(\min(K, 1/\sin(\pi x)))$, whose $L^1[0,1]$ norm is $O(\log K)$ and whose $L^\infty$ norm is $O(K)$. Multiplying by $\|\phi_K\|_\infty = O(\log K)$ in $C_K' = 2\phi_K \phi_K' + \phi_K(\frac{1-x}{2})\phi_K'(\frac{1-x}{2})$ proves the remaining two estimates in equation~\eqref{eq:CK-bounds}.
\end{proof}

We now verify that $\widetilde{S} = V_N(\Sigma_N + \mathcal{E}) V_N^\top$ is positive definite, expand the perturbed row Gram matrix $\widetilde{A} := \Mcount[N] \widetilde{S}^{-1} (\Mcount[N])^\top$ to first order in $\mathcal{E}$, and establish the exact cancellation of the $C_K(0)\cos^2(\frac{\pi x_j}{2})$ boundary terms in the diagonal product $\tilde{s}_j \widetilde{A}[j,j]$.

\begin{proposition}[Positive Definiteness, Inverse Expansion, and Diagonal Cancellation]
\label{prop:corrected-diagonal}
For all sufficiently large $n$, $\widetilde{S} \in \Sym_{++}^N$. Letting $\widetilde{A} := \Mcount[N]\widetilde{S}^{-1}(\Mcount[N])^\top$, the following hold for all $1 \le s, t \le N$ and all retained indices $m < j \le N - m$ (with implicit constants independent of $s, t, j$):
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{First-order expansion of $\widetilde{A}$:}
    \begin{equation}
        \widetilde{A}[s, t] \;=\; A[s, t] - (U_N \mathcal{E} U_N^\top)[s, t] + O\!\left(\frac{\log^3 K}{\mu_N^2}\right)
        \;=\; A[s, t] + O\!\left(\frac{\log^2 K}{\mu_N}\right).
        \label{eq:Atilde-expand}
    \end{equation}
    \item \emph{Exact cosine-squared diagonal formulas:}
    \begin{equation}
    \begin{aligned}
        2\mu_N\big(\tilde{s}_j - S[j,j]\big) &\;=\; C_K(0)\cos^2\!\left(\frac{\pi x_{j-1/2}}{2}\right) + C_K(x_{j-1/2}), \\
        2\mu_N\,(U_N \mathcal{E} U_N^\top)[j,j] &\;=\; C_K(0)\cos^2\!\left(\frac{\pi x_j}{2}\right) - C_K(x_j).
    \end{aligned}
    \label{eq:diag-cos2}
    \end{equation}
    \item \emph{Diagonal product cancellation:}
    \begin{equation}
        \tilde{s}_j\,\widetilde{A}[j, j] \;=\; \mu_N^2 - \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2} + O\!\left(\frac{\log^3 K}{\mu_N}\right).
        \label{eq:diag-cancel}
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), by Lemma~\ref{lem:nuclear-asymp} we have $N / \Sigma_N[k,k] = 2N\sin(\frac{(2k-1)\pi}{2(2N+1)}) = O(k)$. Combining this with equation~\eqref{eq:tridiag-E} and $\max_r r|\lambda_r| = O(\log K)$ from Lemma~\ref{lem:correction-poly}, every row of the symmetric tridiagonal matrix $B := \Sigma_N^{-1/2} \mathcal{E} \Sigma_N^{-1/2}$ has at most three nonzero entries, each of magnitude $O(\frac{N}{\mu_N}\cdot\frac{\log K}{k}\cdot\frac{k}{N}) = O(\frac{\log K}{\mu_N})$. Hence $\|B\|_{\op} = O(\frac{\log K}{\mu_N}) = o(1)$, which proves $\Sigma_N + \mathcal{E} = \Sigma_N^{1/2}(I_N + B)\Sigma_N^{1/2} \succ 0$ and $\widetilde{S} \in \Sym_{++}^N$ for large $n$.

Next, write $\widetilde{A} = \Mcount[N]\widetilde{S}^{-1}(\Mcount[N])^\top = U_N \Sigma_N^{1/2}(I_N + B)^{-1}\Sigma_N^{1/2} U_N^\top$. Expanding $(I_N + B)^{-1} = I_N - B + R_B$ where $\|R_B\|_{\op} \le \frac{\|B\|_{\op}^2}{1 - \|B\|_{\op}} = O(\frac{\log^2 K}{\mu_N^2})$, note that both $B$ and $R_B$ are supported strictly on the first $2K + 1$ coordinates. Restricted to these $2K + 1$ coordinates, every row of $U_N \Sigma_N^{1/2}$ has squared Euclidean norm
\[
    \sum_{k=1}^{2K+1} U_N[s,k]^2\,\Sigma_N[k,k]
    \;\lesssim\; \frac{1}{N}\sum_{k=1}^{2K+1} \frac{N}{2k-1}
    \;=\; O(\log K)
\]
by equation~\eqref{eq:prelim-svd}. By Cauchy--Schwarz, $|(U_N \Sigma_N^{1/2} R_B \Sigma_N^{1/2} U_N^\top)[s,t]| \le O(\log K)\cdot\|R_B\|_{\op} = O(\frac{\log^3 K}{\mu_N^2})$, proving the first equality in equation~\eqref{eq:Atilde-expand}; applying the same row-norm bound to the linear term $B$ (with $\|B\|_{\op} = O(\frac{\log K}{\mu_N})$) yields the second equality.

For~(b), note that $\phi_K(1) = -\phi_K(0)$ implies $C_K(1) = \phi_K(1)^2 - \phi_K(0)^2 = 0$. Since $C_K(0) = \sum_{r=1}^{4K}\lambda_r$ and $C_K(1) = \sum_{r=1}^{4K}(-1)^r\lambda_r = 0$, the sums of $\lambda_r$ over odd $r$ and over even $r$ both equal $C_K(0)/2$. In the right singular-vector basis equation~\eqref{eq:prelim-svd}, we have $(j - \frac{1}{2})\theta_k = \frac{(2k-1)\pi}{2} x_{j-1/2}$, so the trigonometric product identities $2\cos^2(\frac{(2k-1)\pi}{2}x) = 1 + \cos((2k-1)\pi x)$ and $2\cos(\frac{(2k-1)\pi}{2}x)\cos(\frac{(2k+1)\pi}{2}x) = \cos(\pi x) + \cos(2k\pi x)$ yield, for $m < j \le N - m$ (where $\tilde{s}_j - S[j,j] = (V_N\mathcal{E}V_N^\top)[j,j]$),
\begin{align*}
    2\mu_N(\tilde{s}_j - S[j,j])
    &\;=\; \sum_{k=1}^{2K} \lambda_{2k-1}\big(1 + \cos((2k-1)\pi x_{j-1/2})\big) \\
    &\qquad + \sum_{k=1}^{2K} \lambda_{2k}\big(\cos(\pi x_{j-1/2}) + \cos(2k\pi x_{j-1/2})\big) \\
    &\;=\; \frac{C_K(0)}{2}\big(1 + \cos(\pi x_{j-1/2})\big) + C_K(x_{j-1/2}) \\
    &\;=\; C_K(0)\cos^2\!\left(\frac{\pi x_{j-1/2}}{2}\right) + C_K(x_{j-1/2}).
\end{align*}
Analogously, in the left singular-vector basis $U_N[j,k] = \frac{2\sin(j\theta_k)}{\sqrt{2N+1}}$ with $j\theta_k = \frac{(2k-1)\pi}{2}x_j$, the identities $2\sin^2(\frac{(2k-1)\pi}{2}x) = 1 - \cos((2k-1)\pi x)$ and $2\sin(\frac{(2k-1)\pi}{2}x)\sin(\frac{(2k+1)\pi}{2}x) = \cos(\pi x) - \cos(2k\pi x)$ give the second line of equation~\eqref{eq:diag-cos2}.

For~(c), replacing $x_{j-1/2}$ by $x_j$ in the first line of equation~\eqref{eq:diag-cos2} changes $C_K(x_{j-1/2})$ by $O(\|C_K'\|_\infty / N) = O(\frac{K\log K}{N})$ and changes $C_K(0)\cos^2(\frac{\pi x_{j-1/2}}{2})$ by $O(\|C_K\|_\infty / N) = O(\frac{\log^2 K}{N})$ (by Lemma~\ref{lem:correction-poly}). Subtracting the two equations in equation~\eqref{eq:diag-cos2} therefore cancels $C_K(0)\cos^2(\frac{\pi x_j}{2})$ identically, leaving
\[
    \mu_N\Big(\tilde{s}_j - S[j,j] - (U_N \mathcal{E} U_N^\top)[j,j]\Big) \;=\; C_K(x_j) + O\!\left(\frac{K\log K}{N}\right).
\]
By Lemma~\ref{lem:block-sum-kernel}(b) and equation~\eqref{eq:diag-cos2}, we have $S[j,j] = \mu_N + \phicot(x_j) + O(1/m)$, $A[j,j] = \mu_N - \phicot(x_j) + O(1/m)$, $|\phicot(x_j)| = O(\log K)$, and $|\tilde{s}_j - S[j,j]| + |(U_N\mathcal{E}U_N^\top)[j,j]| = O(\frac{\log^2 K}{\mu_N})$. Multiplying $\tilde{s}_j = S[j,j] + (\tilde{s}_j - S[j,j])$ by equation~\eqref{eq:Atilde-expand} at $s = t = j$ and absorbing all lower-order cross terms into $O(\frac{\log^3 K}{\mu_N})$ (using $\frac{\mu_N}{m} = O(\frac{\log^3 n}{n}) \ll \frac{\log^3 K}{\mu_N}$, $\frac{\log^4 K}{\mu_N^2} = o(\frac{\log^3 K}{\mu_N})$, and $\frac{K\log K}{N} \ll \frac{\log^3 K}{\mu_N}$) gives
\begin{align*}
    \tilde{s}_j \widetilde{A}[j,j]
    &\;=\; S[j,j] A[j,j] + \mu_N\Big(\tilde{s}_j - S[j,j] - (U_N\mathcal{E}U_N^\top)[j,j]\Big) + O\!\left(\frac{\log^3 K}{\mu_N}\right) \\
    &\;=\; \mu_N^2 - \phicot(x_j)^2 + C_K(x_j) + O\!\left(\frac{\log^3 K}{\mu_N}\right).
\end{align*}
Substituting equation~\eqref{eq:CK-approx} (noting $\frac{\log K}{\sqrt{K}} \sim \frac{4\log\log n}{\log^2 n} = o(\frac{\log^3 K}{\mu_N})$) proves equation~\eqref{eq:diag-cancel}.
\end{proof}

We now expand the squared row norm $\|L[j-m,:]\|_2^2$ via summation by parts, bound the perturbation and double-sum errors, and estimate the remaining unperturbed mixed term $\sum_{s=m+1}^{j-1}\Delta S_s A[s,j]$ by the arctanh integral $\frac{1}{4} + \phicot(\frac{1-x_j}{2})^2$.

\begin{proposition}[Summation-by-Parts Reduction and Arctanh Mixed-Term Bound]
\label{prop:mixed-arctanh}
For all retained indices $m < j \le N - m$ (with implicit constants independent of $j$), the squared row norm of $L$ in equation~\eqref{eq:tridiag-LR} satisfies
\begin{equation}
    \|L[j - m, :]\|_2^2 \;=\; \tilde{s}_j \widetilde{A}[j, j] + \sum_{s = m+1}^{j-1} \Delta S_s\,A[s, j] + O\!\left(\frac{\log^3 K}{\mu_N}\right),
    \label{eq:row-sbp}
\end{equation}
and the unperturbed mixed sum satisfies
\begin{equation}
    \sum_{s = m+1}^{j-1} \Delta S_s\,A[s, j] \;\le\; \frac{1}{4} + \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2} + O\!\left(\frac{\log^2 K}{m}\right).
    \label{eq:mixed-arctanh}
\end{equation}
\end{proposition}

\begin{proof}
Fix $m < j \le N - m$. Because $\tilde{s}_1 = \dots = \tilde{s}_{m+1}$ by equation~\eqref{eq:tridiag-clamped}, before right-multiplying by $\widetilde{S}^{-1/2}$ the row vector $e_j^\top \Mcount[N] D^{1/2}$ has entry $\sqrt{\tilde{s}_i}$ in column $i \le j$ and $0$ for $i > j$. Rewriting this by summation by parts gives
\[
    L[j - m, :] \;=\; \sqrt{\tilde{s}_j}\,\big(\Mcount[N]\widetilde{S}^{-1/2}\big)[j, :]
    + \sum_{s = m+1}^{j-1} \big(\sqrt{\tilde{s}_s} - \sqrt{\tilde{s}_{s+1}}\big)\,\big(\Mcount[N]\widetilde{S}^{-1/2}\big)[s, :].
\]
Write $\Delta \tilde{s}_s := \tilde{s}_s - \tilde{s}_{s+1}$ and $\Delta \sqrt{\tilde{s}_s} := \sqrt{\tilde{s}_s} - \sqrt{\tilde{s}_{s+1}}$. Taking the squared Euclidean norm (using $\langle (\Mcount[N]\widetilde{S}^{-1/2})[s,:], (\Mcount[N]\widetilde{S}^{-1/2})[t,:]\rangle = \widetilde{A}[s,t]$) yields
\begin{equation}
    \|L[j - m, :]\|_2^2 \;=\; \tilde{s}_j \widetilde{A}[j,j]
    + 2\sqrt{\tilde{s}_j}\sum_{s=m+1}^{j-1} \Delta\sqrt{\tilde{s}_s}\,\widetilde{A}[s,j]
    + \sum_{s, t = m+1}^{j-1} \Delta\sqrt{\tilde{s}_s}\,\Delta\sqrt{\tilde{s}_t}\,\widetilde{A}[s,t].
    \label{eq:row-expand-full}
\end{equation}

In sums of differences below, indices $s, t$ range over $m < s, t < N - m$. By Lemma~\ref{lem:block-sum-kernel}(b), the nonnegative differences $\Delta S_s$ satisfy $\sum_s \Delta S_s = S[m+1,m+1] - S[N-m,N-m] = O(\log K)$ and $\Delta S_s = O(1/m)$. Differentiating the first line of equation~\eqref{eq:diag-cos2} and applying the $L^1$ and $L^\infty$ bounds on $C_K'$ in equation~\eqref{eq:CK-bounds} gives
\[
    \sum_s |\Delta\tilde{s}_s - \Delta S_s| \;=\; O\!\left(\frac{\log^2 K}{\mu_N}\right),
    \qquad
    \max_s |\Delta\tilde{s}_s - \Delta S_s| \;=\; O\!\left(\frac{K\log K}{N\mu_N}\right),
\]
and in particular $\sum_s |\Delta\tilde{s}_s| = O(\log K)$. By equation~\eqref{eq:block-sum}, summing reciprocal distances from the two endpoints $0$ and $2N$ gives $A[s,t] = O(\log(\frac{eN}{1 + |s-t|}))$. We claim that for every $t$ (with implicit constants independent of $t$),
\begin{equation}
    \sum_s |\Delta\tilde{s}_s|\,|\widetilde{A}[s,t]| \;=\; O(\log^2 K),
    \qquad
    \sum_s |\Delta\tilde{s}_s - \Delta S_s|\,|\widetilde{A}[s,t]| \;=\; O\!\left(\frac{\log^3 K}{\mu_N}\right).
    \label{eq:weight-Atilde}
\end{equation}
Indeed, split the sum at $|s - t| = N/K^2$. For $|s - t| > N/K^2$, we have $A[s,t] = O(\log K)$ and hence $\widetilde{A}[s,t] = O(\log K)$ by equation~\eqref{eq:Atilde-expand}, contributing $O(\log K)\cdot O(\log K)$ to the first sum and $O(\log K)\cdot O(\frac{\log^2 K}{\mu_N})$ to the second. For the remaining $O(N/K^2)$ indices with $|s - t| \le N/K^2$, we have $|\widetilde{A}[s,t]| = O(\mu_N)$ and $|\Delta\tilde{s}_s| + |\Delta S_s| = O(\frac{K\log K}{N})$ (since $\Delta S_s = O(1/m) = O(\frac{\sqrt{K}}{N}) \ll \frac{K\log K}{N}$), so their combined contribution to either sum is $O(\frac{N}{K^2}\cdot \mu_N \cdot \frac{K\log K}{N}) = O(\frac{\mu_N \log K}{K}) = o(\frac{\log^3 K}{\mu_N})$, proving equation~\eqref{eq:weight-Atilde}.

Since $\tilde{s}_s = \mu_N + O(\log K)$ for all $s \in I$, we have $\Delta\sqrt{\tilde{s}_s} = \frac{\Delta\tilde{s}_s}{\sqrt{\tilde{s}_s} + \sqrt{\tilde{s}_{s+1}}} = O(\frac{|\Delta\tilde{s}_s|}{\sqrt{\mu_N}})$ and $2\sqrt{\tilde{s}_j}\,\Delta\sqrt{\tilde{s}_s} = (1 + O(\frac{\log K}{\mu_N}))\Delta\tilde{s}_s$. Applying equation~\eqref{eq:weight-Atilde}, the double sum in equation~\eqref{eq:row-expand-full} is bounded in absolute value by
\[
    O\!\left(\frac{1}{\mu_N}\sum_{t < j}|\Delta\tilde{s}_t|\sum_{s < j}|\Delta\tilde{s}_s|\,|\widetilde{A}[s,t]|\right)
    \;=\; O\!\left(\frac{\log^3 K}{\mu_N}\right).
\]
In the middle sum of equation~\eqref{eq:row-expand-full}, equation~\eqref{eq:weight-Atilde} likewise allows us to replace $2\sqrt{\tilde{s}_j}\,\Delta\sqrt{\tilde{s}_s}$ first by $\Delta\tilde{s}_s$ and then by $\Delta S_s$, each at error $O(\frac{\log^3 K}{\mu_N})$. Finally, replacing $\widetilde{A}[s,j]$ by $A[s,j]$ via equation~\eqref{eq:Atilde-expand} costs $O(\frac{\log^2 K}{\mu_N})\sum_s \Delta S_s = O(\frac{\log^3 K}{\mu_N})$, establishing equation~\eqref{eq:row-sbp}.

To prove equation~\eqref{eq:mixed-arctanh}, fix $m < j \le N - m$ and put $z := \sin(\frac{\pi x_j}{2}) \in (0, 1)$. For $s < j$, the block sum equation~\eqref{eq:block-sum} is the midpoint Riemann sum of the strictly convex function $u \mapsto \frac{1}{2\sin(\pi u/2)}$ over the interval $[x_{j-s}, x_{j+s}] = [x_j - x_s, x_j + x_s]$ (with step size $\frac{2}{2N+1}$ and midpoints $x_{r+1/2}$). By convexity (Jensen's inequality on each subinterval),
\[
    A[s, j] \;\le\; \int\limits_{x_j - x_s}^{x_j + x_s} \frac{du}{2\sin(\pi u/2)}
    \;=\; \frac{1}{\pi}\log\frac{\tan(\frac{\pi(x_j + x_s)}{4})}{\tan(\frac{\pi(x_j - x_s)}{4})}
    \;=\; \frac{1}{\pi}\log\frac{z + \sin(\pi x_s/2)}{z - \sin(\pi x_s/2)}.
\]
Similarly, the two weights in $\Delta S_s = w_{2s-1} + w_{2s}$ form a two-panel midpoint sum of the convex function $u \mapsto \frac{1}{\sin(\pi u)}$ over $[x_{s-1/2}, x_{s+1/2}]$; since $|\frac{d}{du}\log\frac{1}{\sin(\pi u)}| = \pi|\cot(\pi u)| = O(N/m)$ on $[x_{m+1/2}, x_{N-m}]$, shifting the interval by $\frac{1}{2N+1}$ to $[x_s, x_{s+1}]$ costs at most a factor $1 + O(1/m)$:
\[
    \Delta S_s \;\le\; \int\limits_{x_{s-1/2}}^{x_{s+1/2}} \frac{du}{\sin(\pi u)}
    \;\le\; \left(1 + O\!\left(\frac{1}{m}\right)\right)\int\limits_{x_s}^{x_{s+1}} \frac{du}{\sin(\pi u)}.
\]
Because $u \mapsto \log\frac{z + \sin(\pi u/2)}{z - \sin(\pi u/2)}$ is strictly increasing on $[0, x_j)$, summing over $s = m+1, \dots, j-1$ gives
\begin{equation}
    \sum_{s=m+1}^{j-1} \Delta S_s\,A[s, j]
    \;\le\; \frac{1 + O(1/m)}{\pi}\int\limits_0^{x_j} \log\!\left(\frac{z + \sin(\pi u/2)}{z - \sin(\pi u/2)}\right)\frac{du}{\sin(\pi u)}.
    \label{eq:mixed-int-step}
\end{equation}
Substituting $v := \sin(\frac{\pi u}{2})/z \in (0, 1)$ (so $\frac{du}{\sin(\pi u)} = \frac{dv}{\pi v(1 - z^2 v^2)}$) converts the integral including the prefactor $\frac{1}{\pi}$ into
\begin{equation}
    \frac{1}{\pi^2}\int\limits_0^1 \frac{\log((1 + v)/(1 - v))}{v(1 - z^2 v^2)}\,dv
    \;=\; \frac{1}{4} + \frac{(\artanh z)^2}{\pi^2}
    \;=\; \frac{1}{4} + \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2}.
    \label{eq:exact-arctanh-int}
\end{equation}
Indeed, expanding $\frac{1}{v}\log\frac{1+v}{1-v} = 2\sum_{r=0}^\infty \frac{v^{2r}}{2r+1}$ and $(1 - z^2 v^2)^{-1} = \sum_{k=0}^\infty z^{2k} v^{2k}$ in nonnegative powers and integrating term by term gives constant term $\frac{2}{\pi^2}\sum_{r=0}^\infty \frac{1}{(2r+1)^2} = \frac{1}{4}$, while for every $k \ge 1$ the coefficient of $z^{2k}$ before dividing by $\pi^2$ telescopes via partial fractions to
\[
    2\sum_{r=0}^\infty \frac{1}{(2r+1)(2r+2k+1)}
    \;=\; \frac{1}{k}\sum_{r=0}^{k-1} \frac{1}{2r+1}
    \;=\; \sum_{r=0}^{k-1} \frac{1}{(2r+1)(2k-2r-1)}
    \;=\; [z^{2k}](\artanh z)^2.
\]
The second equality in equation~\eqref{eq:exact-arctanh-int} holds because $z = \sin(\frac{\pi x_j}{2}) = \cos(\frac{\pi(1-x_j)}{2})$ implies $\artanh z = \frac{1}{2}\log\frac{1 + \cos(\pi(1-x_j)/2)}{1 - \cos(\pi(1-x_j)/2)} = \log\cot(\frac{\pi(1-x_j)}{4}) = \pi\phicot(\frac{1-x_j}{2})$. Since equation~\eqref{eq:exact-arctanh-int} is $O(\log^2 K)$ for all $m < j \le N - m$, substituting equation~\eqref{eq:exact-arctanh-int} into equation~\eqref{eq:mixed-int-step} yields equation~\eqref{eq:mixed-arctanh}.
\end{proof}

Combining Propositions~\ref{prop:corrected-diagonal} and~\ref{prop:mixed-arctanh} completes the proof of Theorem~\ref{thm:third-order-tridiag}.

\begin{proof}[Proof of Theorem~\ref{thm:third-order-tridiag}]
Substituting equation~\eqref{eq:diag-cancel} and equation~\eqref{eq:mixed-arctanh} into equation~\eqref{eq:row-sbp} cancels $\phicot(\frac{1-x_j}{2})^2$: for all $m < j \le N - m$,
\begin{align*}
    \|L[j - m, :]\|_2^2
    &\;\le\; \left(\mu_N^2 - \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2}\right)
          + \left(\frac{1}{4} + \phicot\!\left(\frac{1 - x_j}{2}\right)^{\!2}\right)
          + O\!\left(\frac{\log^3 K}{\mu_N}\right) \\
    &\;=\; \mu_N^2 + \frac{1}{4} + O\!\left(\frac{\log^3 K}{\mu_N}\right),
\end{align*}
using $\frac{\log^2 K}{m} = o(\frac{\log^3 K}{\mu_N})$. This proves equation~\eqref{eq:tridiag-goal}. Taking square roots and applying $\mu_N - \mu_n = O(\log^{-2} n)$ (Lemma~\ref{lem:nuclear-asymp}) together with $\mu_N \sim \frac{\log n}{\pi}$ and $\log K \sim 4\log\log n$ yields
\begin{align*}
    \gammaF(\Mcount) \;\le\; \gamma_2(\Mcount) \;\le\; \|L\|_{2\to\infty}
    &\;\le\; \mu_N + \frac{1}{8\mu_N} + O\!\left(\frac{\log^3 K}{\mu_N^2}\right) \\
    &\;=\; \mu_n + \frac{\pi}{8\log n} + O\!\left(\frac{(\log\log n)^3}{\log^2 n}\right),
\end{align*}
completing the proof of Theorem~\ref{thm:third-order-tridiag}.
\end{proof}

We conclude this subsection by analyzing the arithmetic runtime and space complexity of constructing and applying the factorization $(L, R)$ of Theorem~\ref{thm:third-order-tridiag}. Throughout this paper, we measure runtime in the standard real-arithmetic (RAM) model, where scalar arithmetic and elementary trigonometric evaluations take $O(1)$ time, an $M$-point complex FFT takes $O(M\log M)$ operations for arbitrary $M \ge 1$ (via Bluestein's chirp-$z$ algorithm), and a $p\times p$ symmetric eigendecomposition costs $O(p^3)$ operations.

\begin{proposition}[Runtime and Space Complexity of the Tridiagonal Spectral Factorization]
\label{prop:tridiag-runtime}
For every $n \ge 3$ (with $m = \lceil n/\log^2 n\rceil$, $N = n + 2m$, and $K = \lceil\log^4 n\rceil$), the factorization $L = \Pi_I^\top \Mcount[N] D^{1/2}\widetilde{S}^{-1/2}$ and $R = \widetilde{S}^{1/2} D^{-1/2}\Pi_I$ of Theorem~\ref{thm:third-order-tridiag} satisfies the following complexity bounds:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{Preprocessing (implicit operator representation):} Computing the tridiagonal perturbation $\mathcal{E}$, the perturbed spectral square roots on the leading $(2K+1)\times(2K+1)$ block, and the clamped diagonal matrix $D = \diag(\tilde{s}_1, \dots, \tilde{s}_N)$ takes
    \[
        O\!\big(n\log n + K^3\big) \;=\; O\!\big(n\log n + \log^{12} n\big) \;=\; O(n\log n)
    \]
    arithmetic operations and $O(n + K^2) = O(n + \log^8 n) = O(n)$ space.
    \item \emph{Fast matrix--vector multiplication:} Given the preprocessed representation, multiplying any vector by $R$, $R^\top$, $L$, or $L^\top$ takes
    \[
        O\!\big(n\log n + K^2\big) \;=\; O\!\big(n\log n + \log^8 n\big) \;=\; O(n\log n)
    \]
    arithmetic operations and $O(n + \log^8 n) = O(n)$ space.
    \item \emph{Explicit dense materialization and optional square lower-triangular form:} Materializing all entries of $L \in \R^{n\times N}$ and $R \in \R^{N\times n}$ explicitly takes $O(n^2\log n + n\log^8 n) = O(n^2\log n)$ arithmetic operations and $O(n^2)$ space. Converting $(L, R)$ into square lower-triangular $n\times n$ factors $(L_{\mathrm{tri}}, R_{\mathrm{tri}})$ via reverse QR factorization of $R$ (Remark~\ref{rem:compare-wang}(iv)) takes $O(n^3)$ additional arithmetic operations (or $O(n^\omega)$ with fast matrix multiplication, where $\omega < 2.372$).
\end{enumerate}
\end{proposition}

\begin{proof}
We first note that the right singular-vector matrix $V_N$ of Lemma~\ref{lem:nuclear-asymp} admits an exact $O(N\log N)$ transform. Putting $M := 2N + 1$, its entries are
\[
    V_N[j, k] \;=\; \frac{2}{\sqrt{M}}\cos\!\left(\frac{(2j - 1)(2k - 1)\pi}{2M}\right) \qquad (1 \le j, k \le N),
\]
so $V_N = V_N^\top$ is symmetric and orthogonal. For any $x \in \R^N$, define $a \in \R^{4M}$ by $a[2k-1] := x[k]$ for $1 \le k \le N$ and $a[r] := 0$ otherwise. Its $4M$-point DFT $\widehat{a}[s] = \sum_{r=0}^{4M-1} a[r] e^{-2\pi i r s / (4M)}$ satisfies
\[
    \operatorname{Re}\big(\widehat{a}[2j - 1]\big)
    \;=\; \sum_{k=1}^N x[k]\cos\!\left(\frac{2\pi(2j - 1)(2k - 1)}{4M}\right)
    \;=\; \frac{\sqrt{M}}{2}\,(V_N x)[j] \qquad (1 \le j \le N).
\]
Computing $\widehat{a}$ via Bluestein's chirp-$z$ FFT therefore evaluates $V_N x = V_N^\top x$ in $O(M\log M) = O(n\log n)$ operations and $O(n)$ space.

For~(a), we bound the four preprocessing steps:
\begin{enumerate}[label=\roman*),leftmargin=1.8em,itemsep=1pt]
    \item \emph{Coefficients $\lambda_1, \dots, \lambda_{4K}$:} Write $\phi_K(x) = \sum_{u=-(2K-1)}^{2K-1} c_u e^{i u\pi x}$, where $c_u = \frac{1}{\pi |u|}$ for odd $|u| \le 2K - 1$ and $c_u = 0$ otherwise. Squaring $\phi_K(x)$ reduces to a linear convolution $d = c * c$ of length $O(K)$, computable in $O(K\log K) = O(\log^4 n\log\log n)$ operations via one FFT. Extracting $\phi_K(x)^2 = d_0 + \sum_{m=1}^{2K-1}(2d_{2m})\cos(2m\pi x)$ and $\phi_K(\frac{1-x}{2})^2 = d_0 + \sum_{m=1}^{2K-1}(-1)^m(2d_{2m})\cos(m\pi x)$ yields all $\lambda_1, \dots, \lambda_{4K}$ and the tridiagonal entries of $\mathcal{E}$ in $O(K)$ further operations.
    \item \emph{Perturbed leading block:} Set $T_{2K+1} := (\Sigma_N + \mathcal{E})_{[2K+1], [2K+1]} \in \Sym^{2K+1}$. Computing its spectral decomposition $T_{2K+1} = Q\Lambda Q^\top$ verifies positive definiteness ($\min_i \Lambda[i,i] > 0$) and forms $T_{2K+1}^{\pm 1/2} = Q\Lambda^{\pm 1/2} Q^\top$ in $O(K^3) = O(\log^{12} n)$ operations and $O(K^2) = O(\log^8 n)$ space. All remaining $N - 2K - 1$ singular values $\Sigma_N[k,k]^{\pm 1/2}$ ($k > 2K + 1$) are computed directly in $O(N) = O(n)$ operations.
    \item \emph{Unperturbed diagonals $S[j,j]$:} By Lemma~\ref{lem:block-sum-kernel}(b), $S[j,j] = \sum_{r=2j-1}^{2N} w_r$, where each weight $w_r = \big((2N+1)\sin((r+1/2)\theta_1)\big)^{-1}$ takes $O(1)$ time. Evaluating $w_0, \dots, w_{2N}$ and taking suffix sums computes $S[1,1], \dots, S[N,N]$ in $O(N) = O(n)$ operations and $O(n)$ space.
    \item \emph{Perturbation diagonal shifts and clamping:} By equation~\eqref{eq:diag-cos2} (which holds for all $1 \le j \le N$ with $(V_N\mathcal{E}V_N^\top)[j,j]$ on the left-hand side),
    \[
        (V_N \mathcal{E} V_N^\top)[j, j]
        \;=\; \frac{1}{2\mu_N}\left(C_K(0)\cos^2\!\left(\frac{\pi x_{j-1/2}}{2}\right) + \sum_{r=1}^{4K}\lambda_r \cos\!\left(\frac{2\pi r(2j-1)}{2M}\right)\right).
    \]
    Folding $\lambda_1, \dots, \lambda_{4K}$ modulo $2M$ (in $O(K + N)$ time) and computing a single $2M$-point FFT evaluates the cosine sum at all $1 \le j \le N$ simultaneously in $O(M\log M + K) = O(n\log n)$ operations and $O(n)$ space. Adding $S[j,j]$ and clamping outside $I = \{m+1, \dots, m+n\}$ yields $D$ in $O(n)$ time.
\end{enumerate}
Summing these four steps proves~(a) (and for the finitely many small $n$ triggering the fallback $L = \Mcount, R = I_n$, the cost is $O(1)$).

For~(b), because $\Sigma_N + \mathcal{E} = \diag(T_{2K+1},\, \Sigma_N[2K+2,2K+2], \dots, \Sigma_N[N,N])$ is block-diagonal, applying $\widetilde{S}^{\pm 1/2} = V_N(\Sigma_N + \mathcal{E})^{\pm 1/2} V_N^\top$ to any vector $y \in \R^N$ consists of one $V_N^\top$ transform ($O(n\log n)$), one $(2K+1)\times(2K+1)$ matrix--vector product with $T_{2K+1}^{\pm 1/2}$ ($O(K^2) = O(\log^8 n)$), $N - 2K - 1$ scalar multiplications ($O(n)$), and one $V_N$ transform ($O(n\log n)$). Multiplying by $\Pi_I$, $\Pi_I^\top$, $D^{\pm 1/2}$, $\Mcount[N]$ (a prefix sum), or $(\Mcount[N])^\top$ (a suffix sum) takes $O(n)$ operations each. Thus evaluating $Rx$, $R^\top y$, $Ly$, or $L^\top x$ takes $O(n\log n + K^2) = O(n\log n + \log^8 n) = O(n\log n)$ operations and $O(n + K^2) = O(n)$ space.

For~(c), applying part~(b) to the $n$ standard basis vectors $e_1, \dots, e_n \in \R^n$ evaluates every column $R[:,j] = R e_j$ of $R \in \R^{N\times n}$ and every row $L[i,:]^\top = L^\top e_i$ of $L \in \R^{n\times N}$ in $n \cdot O(n\log n + \log^8 n) = O(n^2\log n)$ total operations and $O(nN) = O(n^2)$ space. Finally, computing the reverse QR decomposition of $R \in \R^{N\times n}$ via Householder reflections and forming $L_{\mathrm{tri}} = LQ$ takes $O(Nn^2) = O(n^3)$ additional operations (or $O(n^\omega)$ with fast block QR).
\end{proof}

\subsection{Improved \texorpdfstring{$O(\log^{-2} n)$}{O(1/log\textasciicircum 2 n)} Upper Bound via the Riccati Angle ODE (Proof of Theorem~\ref{thm:third-order-riccati})}
\label{subsec:elem-riccati}

We now prove Theorem~\ref{thm:third-order-riccati}, improving the third-order upper remainder over both Theorem~\ref{thm:third-order-tridiag} and~\cite{wang2026sharp} (from $O((\log\log n)^3/\log^2 n)$ for $\gamma_2(\Mcount)$ and $O((\log\log n)/\log^2 n)$ for $\gammaF(\Mcount)$ down to $O(\log^{-2} n)$ for both norms) via an elementary estimate on the weighted-nuclear-norm dual. In addition to removing all $\log\log n$ factors without spectral cutoffs, this argument introduces the alternating-shear angle dynamics used later in Section~\ref{sec:variational}.

Fix any probability vector $p \in \Delta_{n-1}$, set $q_j := p_{n+1-j}$, and put $T_p := D_p^{1/2}\Mcount D_q^{1/2} = D_p^{1/2} \Hcount[n] D_p^{1/2} E_n$, so that $\|T_p\|_* = \|D_p^{1/2} \Hcount[n] D_p^{1/2}\|_*$. By Lemma~\ref{lem:dual}, $\gamma_2(\Mcount) = \max_{p \in \Delta_{n-1}} \|T_p\|_*$, and letting $D(t) := \det(I_n + t^2 T_p T_p^\top)$ and $D_0(t)$ denote the same determinant at uniform weights $p_i = 1/n$, equation~\eqref{eq:logdet-nuclear} gives
\begin{equation}
    \pi\big(\|T_p\|_* - \mu_n\big) \;=\; \int\limits_0^\infty \log\!\left(\frac{D(t)}{D_0(t)}\right)\frac{dt}{t^2}.
    \label{eq:riccati-master-int}
\end{equation}
By Lemma~\ref{lem:cauchy-binet}(b), reading the $2n$ alternating distortions $B_n\cdots B_1 = S_{2n}\cdots S_1$ in order of application divides $[0, 1]$ into $2n$ consecutive intervals of lengths $p_{n+1-i}/2$ (lower shear, $k(s) = -1$) and $p_i/2$ (upper shear, $k(s) = +1$). The first $n$ distortions occupy exactly $J_0 := [0, \frac{1}{2}]$, and $D(t) = \|U e_1\|_2^2$ is the squared Euclidean length of the vector obtained by applying these first $n$ distortions $U = S_n\cdots S_1$ to $e_1$.

We first compare $D(t)$ against the uniform determinant $D_0(t)$ in the upper frequency regime via diagonal conjugation of each individual shear matrix.

\begin{lemma}[Uniform-Weight Comparison and Diagonal-Conjugation Bound]
\label{lem:unif-and-conj}
Set $\alpha := \frac{t}{2n}$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $D_0(t) \ge \cosh(2n\arsinh\alpha)$ for all $t > 0$, so $\log D_0(t) \ge 2n\arsinh\alpha - \log 2$. Moreover, for $0 < t \le n$,
    \begin{equation}
        \log\!\left(\frac{\cosh t}{D_0(t)}\right) \;\le\; t - 2n\arsinh\alpha \;=\; O\!\left(\frac{t^3}{n^2}\right).
        \label{eq:cosh-D0}
    \end{equation}
    \item For every $0 < t \le n$ and every bounded, nonnegative, non-increasing function $h$ on $J_0 = [0, \frac{1}{2}]$,
    \begin{equation}
        \log\!\left(\frac{D(t)}{D_0(t)}\right)
        \;\le\; 2t\int\limits_{J_0} k(s) h(s)\,ds + t\sqrt{1 + \alpha^2}\int\limits_{J_0} h(s)^2\,ds + O(1 + \|h\|_\infty).
        \label{eq:conj-high}
    \end{equation}
    When $h \equiv 0$, the right-hand side may be replaced by $\log 2$ for every $t > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), at uniform weights $p_i = 1/n$, each matrix $B_i = \binom{1 + 4\alpha^2\;\; 2\alpha}{2\alpha\;\; 1}$ is symmetric with determinant~$1$ and eigenvalues $e^{\pm 2\arsinh\alpha}$. Because $B_1[1,1] > B_1[2,2]$, diagonalizing $B_1$ shows $(B_1^n)[1,1] \ge (B_1^n)[2,2]$, so $D_0(t) = (B_1^n)[1,1] \ge \frac{1}{2}\Tr(B_1^n) = \cosh(2n\arsinh\alpha)$. Thus $\log D_0(t) \ge 2n\arsinh\alpha - \log 2$ for all $t > 0$. Since $\log\cosh t \le t$ and $\arsinh\alpha = \alpha - O(\alpha^3)$ for $0 < \alpha \le \frac{1}{2}$, we obtain equation~\eqref{eq:cosh-D0}.

For~(b), let $I_1, \dots, I_n$ be the $n$ consecutive shear intervals partitioning $J_0 = [0, \frac{1}{2}]$. On each $I_j$, choose $v_j \ge 0$ by
\[
    \sinh v_j \;:=\; \sqrt{1 + \alpha^2}\,\frac{1}{|I_j|}\int\limits_{I_j} h(s)\,ds
\]
(using the point value of $h$ if $|I_j| = 0$). Conjugating the $j$-th shear $S_j$ by $\diag(e^{v_j/2}, e^{-v_j/2})$ transforms its off-diagonal entry $2t|I_j|$ into $2t|I_j| e^{\pm v_j}$, where the sign $\pm$ equals the constant value of $k$ on $I_j$. Since a shear with off-diagonal entry $2z \ge 0$ has singular values $\sqrt{1 + z^2} \pm z$, its log operator norm is $\arsinh z$. Applying the tangent-line inequality for the concave function $\arsinh$ at $\alpha$, the elementary bound $e^{\pm v} \le 1 \pm \sinh v + \frac{1}{2}\sinh^2 v$ (since $\cosh v = \sqrt{1 + \sinh^2 v} \le 1 + \frac{1}{2}\sinh^2 v$), and Jensen's inequality on $I_j$ yields
\[
    \arsinh\!\big(t|I_j| e^{\pm v_j}\big)
    \;\le\; \arsinh\alpha + \frac{t|I_j| - \alpha}{\sqrt{1 + \alpha^2}}
          + t\int\limits_{I_j} k(s) h(s)\,ds + \frac{t\sqrt{1 + \alpha^2}}{2}\int\limits_{I_j} h(s)^2\,ds.
\]
Because $h$ is nonnegative and non-increasing, $v_1 \ge v_2 \ge \dots \ge v_n \ge 0$. Undoing the diagonal conjugations across $U = S_n \cdots S_1$ multiplies $\|U\|_{\op}$ by at most $\exp\!\big(\frac{1}{2}(v_1 + v_n + \sum_{j=1}^{n-1}|v_{j+1} - v_j|)\big) = e^{v_1}$. Summing the displayed inequality over $j = 1, \dots, n$, using $\sum_{j=1}^n t|I_j| = \frac{t}{2} = n\alpha$, doubling for $\log D(t) = 2\log\|U e_1\|_2 \le 2\log\|U\|_{\op}$, and subtracting $\log D_0(t) \ge 2n\arsinh\alpha - \log 2$ gives equation~\eqref{eq:conj-high} with additive error at most $2v_1 + \log 2$. For $0 < t \le n$ we have $v_1 \le \sinh v_1 \le \sqrt{5/4}\,\|h\|_\infty = O(\|h\|_\infty)$, whereas for $h \equiv 0$ we have $v_1 = 0$ for all $t > 0$.
\end{proof}

In the low-frequency regime $0 < t < \sqrt{n}$, diagonal conjugation alone is too crude because the endpoint boundary layer near $s = 0$ determines the leading $\frac{\pi}{8\log n}$ correction. We therefore follow the evolving vector continuously across the first $n$ distortions via its polar angle and prove an exact Lyapunov comparison inequality against the uniform trajectory ($k \equiv 0$).

\begin{lemma}[Scalar Riccati Angle ODE and Low-Frequency Upper Estimate]
\label{lem:riccati-angle}
Follow the vector $v(s)$ continuously through the first $n$ distortions on $J_0 = [0, \frac{1}{2}]$ via $v'(s) = t(A_0 + k(s)J)v(s)$ with $v(0) = e_1$, where $A_0 = \binom{0\;\; 1}{1\;\; 0}$ and $J = \binom{0\;\; 1}{-1\;\; 0}$. Writing its angle with the first coordinate axis as $\frac{\pi}{4} - \theta(s)$, we have
\begin{equation}
\begin{aligned}
    \theta'(s) &\;=\; t\big(k(s) - \sin 2\theta(s)\big),
    \qquad
    \theta(0) \;=\; \frac{\pi}{4}, \\
    \log D(t) &\;=\; 2t\int\limits_{J_0} \cos 2\theta(s)\,ds \;=\; t - 4t\int\limits_{J_0} \sin^2\theta(s)\,ds.
\end{aligned}
\label{eq:riccati-ode}
\end{equation}
Setting $\theta_0(s) := \arctan(e^{-2ts})$ (the $k \equiv 0$ solution, with terminal squared length $\cosh t$), $\eta := \theta - \theta_0$, and $\beta(s, t) := \frac{\sinh((1 - 2s)t)}{\cosh t}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item For every $t > 0$,
    \begin{equation}
        \log\!\left(\frac{D(t)}{\cosh t}\right)
        \;\le\; -2t\int\limits_{J_0} \beta(s,t)\,k(s)\,ds - 4t\int\limits_{J_0} \tanh(ts)\sin^2\eta(s)\,ds.
        \label{eq:riccati-lyap}
    \end{equation}
    \item For every $0 < t \le n$ and every absolutely continuous function $h$ on $J_0$ that vanishes whenever $ts \le 1$ and satisfies $h(\frac{1}{2}) = 0$,
    \begin{equation}
        \log\!\left(\frac{D(t)}{D_0(t)}\right)
        \;\le\; 2t\int\limits_{J_0} k(s)\big(h(s) - \beta(s,t)\big)\,ds
              + t\int\limits_{\{s \in J_0 : ts \ge 1\}} \frac{\big(|h(s)| + \pi |h'(s)|/(4t)\big)^2}{\tanh(ts)}\,ds
              + O\!\left(\frac{t^3}{n^2}\right).
        \label{eq:riccati-low}
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $A_0 \pm J$ are nilpotent off-diagonal matrices of entry $2$, integrating $v'(s) = t(A_0 + k(s)J)v(s)$ across each shear interval reproduces the exact discrete shear $S_j$, so $v(\frac{1}{2}) = U e_1$ and $\|v(\frac{1}{2})\|_2^2 = D(t)$. Writing $v(s) = r(s)(\cos\varphi(s), \sin\varphi(s))^\top$ with $\varphi = \frac{\pi}{4} - \theta$, direct differentiation gives $(\log r^2)' = 2t\sin 2\varphi = 2t\cos 2\theta$ and $\varphi' = t(\cos 2\varphi - k) = t(\sin 2\theta - k)$, establishing equation~\eqref{eq:riccati-ode}. At $k \equiv 0$, $\tan\theta_0 = e^{-2ts}$ satisfies $\theta_0' = -t\sin 2\theta_0$, $\sin 2\theta_0 = \operatorname{sech}(2ts)$, $\cos 2\theta_0 = \tanh(2ts)$, and $2t\int\limits_0^{1/2}\tanh(2ts)\,ds = \log\cosh t$.

For~(a), observe that $\eta'/t = k - \sin 2\theta + \sin 2\theta_0$ and $\partial_s \beta = -2t(\sin 2\theta_0 - \beta\cos 2\theta_0)$ (using $\cosh t = \cosh((1-2s)t)\cosh(2ts) + \sinh((1-2s)t)\sinh(2ts)$). Expanding $\sin^2(\theta_0 + \eta) - \sin^2\theta_0$ and $\partial_s(\beta\eta)/(2t)$ yields the exact algebraic identity
\begin{align*}
    \sin^2\theta - \sin^2\theta_0 - \frac{\beta k}{2} + \frac{\partial_s(\beta\eta)}{2t}
    &\;=\; (\cos 2\theta_0 + \beta\sin 2\theta_0)\sin^2\eta
         + (\sin 2\theta_0 - \beta\cos 2\theta_0)(\sin\eta\cos\eta - \eta).
\end{align*}
Since $0 \le \beta \le e^{-2ts} = \tan\theta_0$, the coefficient $\sin 2\theta_0 - \beta\cos 2\theta_0$ lies in $[0, \sin 2\theta_0]$. If $\eta \le 0$, then $\sin\eta\cos\eta - \eta \ge 0$, so the right-hand side is at least $\cos(2\theta_0)\sin^2\eta = \tanh(2ts)\sin^2\eta \ge \tanh(ts)\sin^2\eta$. If $\eta \ge 0$, because $v(s)$ remains in the nonnegative quadrant ($\varphi \in [0, \frac{\pi}{2}]$) we have $\eta = \theta - \theta_0 \le \frac{\pi}{4} - \theta_0$; moreover, the function $g(\eta) := \tan\eta\sin^2\eta - (\eta - \sin\eta\cos\eta)$ satisfies $g(0) = 0$ and $g'(\eta) = \tan^2\eta \ge 0$ on $[0, \frac{\pi}{2})$, giving
\[
    \eta - \sin\eta\cos\eta \;\le\; \tan\eta\sin^2\eta \;\le\; \tan\!\left(\frac{\pi}{4} - \theta_0\right)\sin^2\eta.
\]
Using $\cos 2\theta_0 - \sin 2\theta_0\tan(\frac{\pi}{4} - \theta_0) = \tan(\frac{\pi}{4} - \theta_0) = \frac{1 - e^{-2ts}}{1 + e^{-2ts}} = \tanh(ts)$ and $\beta \ge 0$, the right-hand side is again at least $\tanh(ts)\sin^2\eta$. Multiplying by $-4t$ and integrating over $J_0 = [0, \frac{1}{2}]$ (where $\eta(0) = \beta(\frac{1}{2}, t) = 0$) proves equation~\eqref{eq:riccati-lyap}.

For~(b), since $\theta \in [-\frac{\pi}{4}, \frac{\pi}{4}]$ and $\theta_0 \in [0, \frac{\pi}{4}]$, we have $\eta \in [-\frac{\pi}{2}, \frac{\pi}{4}]$, so $|\eta| \le \frac{\pi}{2}|\sin\eta|$ and $|\sin 2\theta - \sin 2\theta_0| \le 2|\sin\eta|$ everywhere on $J_0$. Substituting $k = \frac{\eta'}{t} + \sin 2\theta - \sin 2\theta_0$ into $-2\int\limits_{J_0} kh\,ds$ and integrating by parts (using $h(0) = h(\frac{1}{2}) = 0$) gives
\begin{align*}
    -2\int\limits_{J_0} k(s) h(s)\,ds
    &\;=\; \frac{2}{t}\int\limits_{J_0} h'(s)\eta(s)\,ds - 2\int\limits_{J_0} h(s)\big(\sin 2\theta(s) - \sin 2\theta_0(s)\big)\,ds \\
    &\;\le\; 4\int\limits_{J_0} |\sin\eta(s)|\left(|h(s)| + \frac{\pi |h'(s)|}{4t}\right)ds.
\end{align*}
Adding and subtracting $2t\int\limits_{J_0} kh\,ds$ in equation~\eqref{eq:riccati-lyap}, noting that the integrand vanishes for $ts \le 1$, completing the square $4a b - 4c a^2 \le b^2/c$ pointwise in $a = |\sin\eta(s)|$ with $c = \tanh(ts)$ on $\{s \in J_0 : ts \ge 1\}$, and adding equation~\eqref{eq:cosh-D0} proves equation~\eqref{eq:riccati-low}.
\end{proof}

Next, we evaluate the $t$-integral of the kernel $\beta(s, t)$ and the $L^2$-norm of $\phicot$ on $J_0 = [0, \frac{1}{2}]$. The same function $\phicot(s) = \frac{1}{\pi}\log\cot(\frac{\pi s}{2})$ that appeared in the diagonal entries in Lemma~\ref{lem:block-sum-kernel} reappears as the integrated endpoint kernel, and its half-interval $L^2$ norm $\frac{1}{8}$ gives the third-order coefficient $\frac{\pi}{8\log n}$.

\begin{lemma}[Integrated Endpoint Kernel and $L^2$ Norm of $\phicot$]
\label{lem:endpoint-beta}
For every $0 < s \le \frac{1}{2}$,
\begin{equation}
    \int\limits_0^\infty \beta(s, t)\,\frac{dt}{t} \;=\; \log\cot\!\left(\frac{\pi s}{2}\right) \;=\; \pi\phicot(s),
    \qquad
    \int\limits_0^{1/2} \phicot(s)^2\,ds \;=\; \frac{1}{8}.
    \label{eq:beta-int}
\end{equation}
\end{lemma}

\begin{proof}
Differentiating $\int\limits_0^\infty \beta(s, t)\frac{dt}{t}$ in $s \in (0, \frac{1}{2}]$ and substituting $u = e^{2t}$ in the Euler beta integral yields
\[
    -2\int\limits_0^\infty \frac{\cosh((1-2s)t)}{\cosh t}\,dt
    \;=\; -\int\limits_{-\infty}^\infty \frac{e^{(1-2s)t}}{\cosh t}\,dt
    \;=\; -\int\limits_0^\infty \frac{u^{-s}}{1 + u}\,du
    \;=\; -\frac{\pi}{\sin(\pi s)} \;=\; \pi\phicot'(s).
\]
Since both sides vanish at $s = \frac{1}{2}$, integrating back proves the first identity in equation~\eqref{eq:beta-int}. For the second identity, substituting $u = \tan(\frac{\pi s}{2})$ gives, for $|v| < 1$,
\[
    \int\limits_0^1 \cot^v\!\left(\frac{\pi s}{2}\right)ds
    \;=\; \frac{2}{\pi}\int\limits_0^\infty \frac{u^{-v}}{1 + u^2}\,du
    \;=\; \sec\!\left(\frac{\pi v}{2}\right).
\]
Differentiating twice at $v = 0$ gives $\int\limits_0^1 (\pi\phicot(s))^2\,ds = \frac{\pi^2}{4}$, and symmetry $\phicot(1-s)^2 = \phicot(s)^2$ yields $\int\limits_0^{1/2}\phicot(s)^2\,ds = \frac{1}{8}$.
\end{proof}

We now choose an explicit test function $h_t(s)$ that matches $\pi\phicot(s)$ upon integration against $dt/t$, canceling the linear term in $k$ across $(0, \sqrt{n})$ and $[\sqrt{n}, n]$ and completing the proof of Theorem~\ref{thm:third-order-riccati}.

\begin{proof}[Proof of Theorem~\ref{thm:third-order-riccati}]
We apply equation~\eqref{eq:riccati-low} on $0 < t < \sqrt{n}$, equation~\eqref{eq:conj-high} on $\sqrt{n} \le t \le n$, and $\log(D(t)/D_0(t)) \le \log 2$ (Lemma~\ref{lem:unif-and-conj}(b) with $h \equiv 0$) on $t > n$. Define
\begin{equation}
    h(s) \;:=\; \frac{\pi\phicot(s)}{\log(ns) - 1 + \frac{1}{s\sqrt{n}}} \quad (n^{-1/2} \le s \le \tfrac{1}{2}),
    \qquad
    h_t(s) \;:=\; \begin{cases}
        \big(1 - \frac{1}{ts}\big)_+ h(s), & 0 < t < \sqrt{n}, \\
        h(s), & \sqrt{n} \le t \le n,
    \end{cases}
    \label{eq:riccati-test-h}
\end{equation}
extending $h$ constantly by $h(n^{-1/2})$ on $[0, n^{-1/2})$ and taking $(1 - \frac{1}{ts})_+ = 0$ at $s = 0$. For every $s \ge n^{-1/2}$, the denominator $q(s) := \log(ns) - 1 + \frac{1}{s\sqrt{n}}$ equals exactly
\[
    \int\limits_0^{\sqrt{n}} \left(1 - \frac{1}{ts}\right)_+ \frac{dt}{t} + \int\limits_{\sqrt{n}}^n \frac{dt}{t}
    \;=\; \left(\log(s\sqrt{n}) - 1 + \frac{1}{s\sqrt{n}}\right) + \frac{1}{2}\log n
    \;=\; \log(ns) - 1 + \frac{1}{s\sqrt{n}}.
\]
On $[n^{-1/2}, \frac{1}{2}]$, $q(s)$ increases from $q(n^{-1/2}) = \frac{1}{2}\log n$ with derivative $0 \le q'(s) = \frac{1}{s}(1 - \frac{1}{s\sqrt{n}}) \le \frac{1}{s}$. Because $\pi\phicot(s)$ is nonnegative and decreasing (with $\pi\phicot(n^{-1/2}) = \frac{1}{2}\log n + O(1)$ and $|\pi\phicot'(s)| = O(1/s)$), the function $h$ is nonnegative and non-increasing on $J_0$, satisfies $\|h\|_\infty = O(1)$ and $|h'(s)| = O(\frac{1}{s\log n})$ on $[n^{-1/2}, \frac{1}{2}]$, and $h_t$ satisfies all hypotheses of Lemma~\ref{lem:riccati-angle}(b) for every $0 < t < \sqrt{n}$ (indeed $h_t \equiv 0$ for $t < 2$). Moreover, by construction,
\begin{equation}
    \int\limits_0^n h_t(s)\,\frac{dt}{t} \;=\; \pi\phicot\big(\max\{s, n^{-1/2}\}\big) \qquad (\forall s \in J_0).
    \label{eq:ht-integral}
\end{equation}

Since $0 \le h_t \le h$, equation~\eqref{eq:ht-integral} and Lemma~\ref{lem:endpoint-beta} bound the quadratic integral by
\begin{equation}
    \int\limits_0^n \int\limits_{J_0} h_t(s)^2\,ds\,\frac{dt}{t}
    \;\le\; \int\limits_{J_0} h(s)\,\pi\phicot\big(\max\{s, n^{-1/2}\}\big)\,ds
    \;\le\; \frac{\pi^2}{8\log n} + O\!\left(\frac{1}{\log^2 n}\right).
    \label{eq:ht-quad-bound}
\end{equation}
Indeed, on $s \in [n^{-1/2}, \frac{1}{2}]$ we have $|q(s) - \log n| \le 1 + |\log s|$ and $q(s) \ge \frac{1}{2}\log n$, so $|\frac{1}{q(s)} - \frac{1}{\log n}| = O(\frac{1 + |\log s|}{\log^2 n})$; multiplying by $\pi^2\phicot(s)^2$ (which is integrable against $1 + |\log s|$) and applying $\int\limits_{J_0}\phicot(s)^2\,ds = \frac{1}{8}$ gives $\frac{\pi^2}{8\log n} + O(\log^{-2} n)$, while the interval $s < n^{-1/2}$ contributes at most $O(\frac{\log n}{\sqrt{n}})$.

Next, for $2 \le t < \sqrt{n}$ and $ts \ge 1$ (which forces $s \ge 1/t > n^{-1/2}$), we have $\phicot(s) = O(1 + \log t)$ and $\frac{1}{ts^2} \le \frac{1}{s}$, so almost everywhere
\[
    |h_t(s)| + s|\partial_s h_t(s)| \;=\; O\!\left(\frac{1 + \log t}{\log n}\right).
\]
Using $\frac{1}{\tanh(ts)} = 1 + O(e^{-2ts})$ for $ts \ge 1$, the second integral in equation~\eqref{eq:riccati-low} with $h_t$ in place of $h$ is at most
\[
    \int\limits_{J_0} h_t(s)^2\,ds
    + O\!\left(\frac{(1 + \log t)^2}{\log^2 n}\right)\int\limits_{1/t}^{1/2}\left(e^{-2ts} + \frac{1}{ts} + \frac{1}{(ts)^2}\right)ds
    \;=\; \int\limits_{J_0} h_t(s)^2\,ds + O\!\left(\frac{(1 + \log t)^3}{t\log^2 n}\right).
\]
Integrating this error against $dt/t$ over $[2, \sqrt{n}]$ yields $O(\log^{-2} n)$.

We now assemble equation~\eqref{eq:riccati-master-int} over $(0, \sqrt{n})$, $[\sqrt{n}, n]$, and $(n, \infty)$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item \emph{Linear $k$-terms:} Combining equation~\eqref{eq:riccati-low} on $(0, \sqrt{n})$ with equation~\eqref{eq:conj-high} on $[\sqrt{n}, n]$ and applying equation~\eqref{eq:ht-integral} yields
    \[
        2\int\limits_{J_0} k(s)\left(\pi\phicot\big(\max\{s, n^{-1/2}\}\big) - \int\limits_0^{\sqrt{n}}\beta(s,t)\,\frac{dt}{t}\right)ds \;=\; O\!\left(\frac{1}{\sqrt{n}}\right).
    \]
    Indeed, replacing $\phicot(\max\{s, n^{-1/2}\})$ by $\phicot(s)$ costs $\int\limits_0^{n^{-1/2}}|\phicot(s) - \phicot(n^{-1/2})|\,ds = O(n^{-1/2})$ (since $|\phicot'(u)| = O(1/u)$), and by Lemma~\ref{lem:endpoint-beta} and $0 \le \beta(s,t) \le e^{-2ts}$, the remaining tail is bounded by $2\int\limits_{\sqrt{n}}^\infty \int\limits_0^{1/2} e^{-2ts}\,ds\,\frac{dt}{t} \le \frac{1}{\sqrt{n}}$.
    \item \emph{Quadratic terms:} By equation~\eqref{eq:ht-quad-bound} and the derivative error estimate above, the quadratic integrals sum to $\frac{\pi^2}{8\log n} + O(\log^{-2} n)$. The extra factor $\sqrt{1 + \alpha^2} - 1 \le \frac{1}{2}\alpha^2 = \frac{t^2}{8n^2}$ in equation~\eqref{eq:conj-high} contributes at most $O(\int\limits_{J_0} h^2\,ds)\int\limits_{\sqrt{n}}^n (\frac{t}{n})^2\frac{dt}{t} = O(\log^{-2} n)$, since $h(s) \le \frac{2\pi\phicot(s)}{\log n}$.
    \item \emph{Residual errors and tail $t > n$:} Integrating $O(t^3/n^2)$ in equation~\eqref{eq:riccati-low} against $dt/t^2$ over $(0, \sqrt{n})$ contributes $O(1/n)$; integrating $O(1 + \|h\|_\infty) = O(1)$ in equation~\eqref{eq:conj-high} over $[\sqrt{n}, n]$ contributes $O(1/\sqrt{n})$; and on $(n, \infty)$, $\log(D(t)/D_0(t)) \le \log 2$ contributes at most $\frac{\log 2}{n}$.
\end{itemize}
Summing all contributions gives $\pi(\|T_p\|_* - \mu_n) \le \frac{\pi^2}{8\log n} + O(\log^{-2} n)$ for every $p \in \Delta_{n-1}$. Dividing by $\pi$, maximizing over $p \in \Delta_{n-1}$ via Lemma~\ref{lem:dual}(a), recalling $\gammaF(\Mcount) \le \gamma_2(\Mcount)$, and applying Lemma~\ref{lem:nuclear-asymp} proves equation~\eqref{eq:intro-riccati-ub}.
\end{proof}

\section{Proof of Theorem~\ref{thm:equal-length}}
\label{sec:equal-length}

In this section, we prove Theorem~\ref{thm:equal-length}. Section~\ref{subsec:gibbs-equal-length} constructs the equal-length factorization via Gibbs averaging over the probability simplex $\Delta_{n-1}$, showing that boundary-vanishing integration by parts forces all diagonal entries to be equal and gives the scalar log-partition cost formula:
\begin{align}
    c_n(\tau) \;=\; \frac{d}{d\tau}\log\!\left(\tau^{2n-1}\int_{\Delta_{n-1}} e^{\tau f(p)}\prod_{i=1}^n p_i\,dp\right).
    \label{eq:intro-cn-tau}
\end{align}

Section~\ref{subsec:finite-gm} then develops the separate finite-arithmetic $n\times n$ construction using squared-diagonal weight updates and binary-tree matrix geometric means on $\Sym_{++}^n$.

\subsection{Gibbs Simplex Averaging and Equal-Length Factors}
\label{subsec:gibbs-equal-length}

Recall that $E_n$ denotes coordinate reversal, $\Hcount[n] = \Mcount E_n = (\Hcount[n])^\top$, and for any positive weight vector $p \in \R_{>0}^n$ we define
\begin{align*}
    D_p &\;:=\; \diag(p),
    &
    A(p) &\;:=\; D_p^{1/2} \Hcount[n] D_p^{1/2}, \\
    f(p) &\;:=\; \Tr |A(p)| \;=\; \|A(p)\|_*,
    &
    C(p) &\;:=\; D_p^{-1/2} |A(p)| D_p^{-1/2}.
\end{align*}
Because $\Hcount[n]$ is invertible ($\det \Hcount[n] = (-1)^{\lfloor n/2\rfloor} \neq 0$), $A(p)$ is symmetric and invertible on $\R_{>0}^n$, so $|A(p)| = (A(p)^2)^{1/2} \in \Sym_{++}^n$ and $C(p) \in \Sym_{++}^n$.

We first establish two basic properties of the family $\{C(p)\}$: every $C(p)$ gives a valid factorization of $\Mcount$ whose squared row and column lengths are the diagonal entries of $C(p)$, and these diagonal entries are the partial derivatives of the homogeneous concave function $f(p)$.

\begin{lemma}[Valid Completions and Gradient Identity]
\label{lem:grad-f}
For every $p \in \R_{>0}^n$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $C(p) \pm \Hcount[n] \succeq 0$, and $\Hcount[n] C(p)^{-1} \Hcount[n] = C(p)$.
    \item The function $f : \R_{>0}^n \to \R_{>0}$ is positively homogeneous of degree~$1$, smooth, and satisfies
    \begin{equation}
        \partial_i f(p) \;=\; C(p)[i,i] \qquad (\forall i \in [n]).
        \label{eq:grad-f}
    \end{equation}
    Moreover, on the probability simplex $\Delta_{n-1}^\circ$, we have $f(p) \le \gamma_2(\Mcount)$ and $0 < C(p)[i,i] \le p_i^{-1/2}$ for all $i \in [n]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), since $A(p)$ is real symmetric, its spectral decomposition gives $|A(p)| \pm A(p) \succeq 0$. Conjugating by $D_p^{-1/2}$ immediately gives $C(p) \pm \Hcount[n] \succeq 0$. Likewise, since $|A(p)|^2 = A(p)^2$ and $A(p)$ commutes with $|A(p)|^{-1}$, we have $A(p) |A(p)|^{-1} A(p) = |A(p)|$; substituting $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$ yields
\[
    D_p^{1/2} \Hcount[n] D_p^{1/2}\big(D_p^{-1/2} C(p)^{-1} D_p^{-1/2}\big) D_p^{1/2} \Hcount[n] D_p^{1/2}
    \;=\; D_p^{1/2} C(p) D_p^{1/2},
\]
and conjugating both sides by $D_p^{-1/2}$ gives $\Hcount[n] C(p)^{-1} \Hcount[n] = C(p)$.

For~(b), homogeneity $f(\lambda p) = \lambda f(p)$ for $\lambda > 0$ is immediate from $A(\lambda p) = \lambda A(p)$. Because $A(p)$ is symmetric and invertible on $\R_{>0}^n$, $p \mapsto |A(p)| = (A(p)^2)^{1/2}$ is real-analytic on $\R_{>0}^n$, so $f$ is differentiable everywhere on $\R_{>0}^n$. To compute $\nabla f(p)$, fix $p \in \R_{>0}^n$ and consider any $q \in \R_{>0}^n$. For any factorization $\Hcount[n] = UV$, applying the nuclear-norm Cauchy--Schwarz inequality $\|XY\|_* \le \|X\|_F \|Y\|_F$~\cite{bhatia1997matrix} to $D_q^{1/2} \Hcount[n] D_q^{1/2} = (D_q^{1/2} U)(V D_q^{1/2})$ gives
\begin{equation}
    f(q) \;=\; \big\|D_q^{1/2} U V D_q^{1/2}\big\|_*
    \;\le\; \big\|D_q^{1/2} U\big\|_F\,\big\|V D_q^{1/2}\big\|_F.
    \label{eq:fq-frob-bound}
\end{equation}
Choose $U := C(p)^{1/2}$ and $V := C(p)^{-1/2} \Hcount[n]$. Then $U V = \Hcount[n]$, $U U^\top = C(p)$, and by~(a),
\[
    V^\top V \;=\; \Hcount[n] C(p)^{-1} \Hcount[n] \;=\; C(p).
\]
Consequently $\|D_q^{1/2} U\|_F^2 = \Tr(D_q U U^\top) = \sum_{i=1}^n q_i C(p)[i,i]$ and $\|V D_q^{1/2}\|_F^2 = \Tr(D_q V^\top V) = \sum_{i=1}^n q_i C(p)[i,i]$, so equation~\eqref{eq:fq-frob-bound} becomes
\[
    f(q) \;\le\; \sum_{i=1}^n q_i\,C(p)[i,i] \qquad (\forall q \in \R_{>0}^n),
\]
with equality at $q = p$ because $\sum_{i=1}^n p_i C(p)[i,i] = \Tr(D_p C(p)) = \Tr|A(p)| = f(p)$. Since $f$ is differentiable at $p$, the supporting linear functional must equal the gradient, proving equation~\eqref{eq:grad-f}. Taking the infimum over all factorizations $\Hcount[n] = UV$ in equation~\eqref{eq:fq-frob-bound} for $q \in \Delta_{n-1}^\circ$ gives $f(q) \le \gamma_2(\Hcount[n]) = \gamma_2(\Mcount)$ (also immediate from Lemma~\ref{lem:dual}(a)). Finally, on $\Delta_{n-1}^\circ$, since $|A(p)|[i,i]^2 \le (|A(p)|^2)[i,i] = (A(p)^2)[i,i] = p_i \sum_{j=1}^n p_j \Hcount[n][i,j]^2 \le p_i$ (as $\Hcount[n][i,j] \in \{0,1\}$ and $\sum_j p_j = 1$), dividing by $p_i$ yields $C(p)[i,i] = |A(p)|[i,i]/p_i \le p_i^{-1/2}$.
\end{proof}

Using the identity $C(p)[i,i] = \partial_i f(p)$, we now verify that averaging $C(p) + \tau^{-1} D_p^{-1}$ against the boundary-vanishing Gibbs density $w(p) = e^{\tau f(p)}\prod_{i=1}^n p_i$ on $\Delta_{n-1}$ makes all diagonal entries identical and gives their common value.

\begin{proposition}[Equal-Length Averaging and Scalar Cost Identity]
\label{prop:gibbs-equal-diag}
For every $n \ge 2$ and $\tau > 0$, let $M(\tau)$ and $\mu_\tau$ be defined by equation~\eqref{eq:intro-gibbs-M}. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item The integral defining $M(\tau)$ converges absolutely, and $M(\tau) \pm \Hcount[n] \succeq 0$ with $M(\tau) \in \Sym_{++}^n$.
    \item All diagonal entries of $M(\tau)$ are equal to the single number
    \[
        M(\tau)[i,i] \;=\; c_n(\tau) \;:=\; \E_{\mu_\tau}[f] + \frac{2n - 1}{\tau}
        \;=\; \frac{d}{d\tau}\log\!\left(\tau^{2n-1}\int\limits_{\Delta_{n-1}} e^{\tau f(p)}\prod_{i=1}^n p_i\,dp\right)
        \qquad (\forall i \in [n]).
    \]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $w(p) := e^{\tau f(p)}\prod_{i=1}^n p_i$ on $\Delta_{n-1}$ and $Z(\tau) := \int\limits_{\Delta_{n-1}} w(p)\,dp$. Because $f$ is continuous and bounded on $\Delta_{n-1}$ ($0 \le f(p) \le \gamma_2(\Mcount)$), $Z(\tau) \in (0, \infty)$. For every $i, j \in [n]$, Cauchy--Schwarz on $C(p) \in \Sym_{++}^n$ and Lemma~\ref{lem:grad-f}(b) give $|C(p)[i,j]| \le \sqrt{C(p)[i,i]\,C(p)[j,j]} \le p_i^{-1/4} p_j^{-1/4}$, while $(D_p^{-1})[i,i]\,w(p) = e^{\tau f(p)}\prod_{\ell \neq i} p_\ell$ is bounded on $\Delta_{n-1}$. Hence every entry of $(C(p) + \tau^{-1} D_p^{-1})w(p)$ is bounded and integrable on $\Delta_{n-1}$, so $M(\tau)$ is well-defined. Since $C(p) \pm \Hcount[n] \succeq 0$ by Lemma~\ref{lem:grad-f}(a) and $\tau^{-1} D_p^{-1} \succ 0$ on $\Delta_{n-1}^\circ$, averaging against the probability measure $\mu_\tau$ gives $M(\tau) \pm \Hcount[n] \succeq 0$ and $M(\tau) \succ 0$, proving~(a).

For~(b), extend $w(p) = e^{\tau f(p)}\prod_{i=1}^n p_i$ to $\R_{>0}^n$. By Lemma~\ref{lem:grad-f}(b), its logarithmic partial derivatives satisfy
\begin{equation}
    \frac{1}{\tau}\,\partial_i \log w(p) \;=\; \partial_i f(p) + \frac{1}{\tau p_i} \;=\; C(p)[i,i] + \frac{1}{\tau p_i}
    \qquad (\forall i \in [n]),
    \label{eq:log-deriv-w}
\end{equation}
which are the diagonal entries of $C(p) + \tau^{-1} D_p^{-1}$. In particular,
\[
    M(\tau)[i,i] \;=\; \frac{1}{\tau}\,\E_{\mu_\tau}\!\big[\partial_i \log w\big] \;=\; \frac{1}{\tau Z(\tau)}\int\limits_{\Delta_{n-1}} \partial_i w(p)\,dp.
\]
Notice first that $w$ vanishes continuously on every boundary face $\{p \in \Delta_{n-1} : p_\ell = 0\}$ of $\Delta_{n-1}$. For any distinct indices $i, j \in [n]$, the directional derivative $(\partial_i - \partial_j) w$ is tangential to $\Delta_{n-1}$: holding all coordinates $p_\ell$ ($\ell \notin \{i, j\}$) fixed and integrating $(\partial_i - \partial_j) w$ along the one-dimensional segment $\{p_i + p_j = 1 - \sum_{\ell \notin \{i,j\}} p_\ell,\, p_i, p_j \ge 0\}$ evaluates to the difference of $w$ at its two endpoints ($p_i = 0$ and $p_j = 0$), which is $0 - 0 = 0$. By Fubini's theorem (justified since $\partial_i w$ is bounded on $\Delta_{n-1}$),
\[
    \int\limits_{\Delta_{n-1}} (\partial_i - \partial_j) w(p)\,dp \;=\; 0
    \quad\Longrightarrow\quad
    M(\tau)[i,i] \;=\; M(\tau)[j,j] \qquad (\forall i, j \in [n]).
\]

To compute this common value, consider for any fixed $i \in [n]$ the tangential vector field $V(p) := e_i - p$ on the $(n-1)$-dimensional simplex $\Delta_{n-1}$ (indeed $\sum_{\ell=1}^n (e_i - p)_\ell = 1 - 1 = 0$). In the $(n-1)$ free coordinates $(p_1, \dots, p_{n-1})$, the divergence of $V(p)$ is $\sum_{\ell=1}^{n-1} \frac{\partial}{\partial p_\ell}(\delta_{i\ell} - p_\ell) = -(n - 1)$. Since $w$ vanishes on $\partial\Delta_{n-1}$, the divergence theorem (integration by parts on $\Delta_{n-1}$) gives
\[
    \int\limits_{\Delta_{n-1}} (e_i - p) \cdot \nabla w(p)\,dp
    \;=\; -\int\limits_{\Delta_{n-1}} (\operatorname{div}_{\Delta} V)\,w(p)\,dp
    \;=\; (n - 1)\int\limits_{\Delta_{n-1}} w(p)\,dp.
\]
Dividing by $Z(\tau)$ yields $\E_{\mu_\tau}[\partial_i \log w] = (n - 1) + \E_{\mu_\tau}[p \cdot \nabla \log w]$. By equation~\eqref{eq:log-deriv-w} and Euler's theorem for the $1$-homogeneous function $f$ (so $p \cdot \nabla f(p) = f(p)$),
\[
    p \cdot \nabla \log w(p) \;=\; \tau\, p \cdot \nabla f(p) + \sum_{\ell=1}^n p_\ell \frac{1}{p_\ell} \;=\; \tau f(p) + n.
\]
Substituting back gives
\[
    M(\tau)[i,i] \;=\; \frac{1}{\tau}\,\E_{\mu_\tau}[\partial_i \log w]
    \;=\; \frac{(n - 1) + \tau\E_{\mu_\tau}[f] + n}{\tau}
    \;=\; \E_{\mu_\tau}[f] + \frac{2n - 1}{\tau}.
\]
Finally, differentiating $\log(\tau^{2n-1} Z(\tau))$ with respect to $\tau$ yields $\frac{2n-1}{\tau} + \frac{Z'(\tau)}{Z(\tau)} = \frac{2n-1}{\tau} + \E_{\mu_\tau}[f] = c_n(\tau)$ (equivalently, substituting $x = \tau p$ expresses $\tau^{2n-1} Z(\tau)$ as the integral of $e^{f(x)}\prod_{i=1}^n x_i$ over $\{x > 0 : \sum_i x_i = \tau\}$).
\end{proof}

We can now complete the proof of Theorem~\ref{thm:equal-length}(a).

\begin{proof}[Proof of Theorem~\ref{thm:equal-length}(a)]
By Proposition~\ref{prop:gibbs-equal-diag}(a), $M(\tau) \pm \Hcount[n] \succeq 0$, so the positive semidefinite square roots $P_\pm(\tau) = ((M(\tau) \pm \Hcount[n])/2)^{1/2}$ exist. With $L = \begin{bmatrix} P_+(\tau) & P_-(\tau) \end{bmatrix}$ and $R = \begin{bmatrix} P_+(\tau) \\ -P_-(\tau) \end{bmatrix} E_n$, direct block multiplication gives
\[
    LR \;=\; \big(P_+(\tau)^2 - P_-(\tau)^2\big) E_n \;=\; \Hcount[n] E_n \;=\; \Mcount,
\]
and the row and column Gram matrices are
\[
    L L^\top \;=\; P_+(\tau)^2 + P_-(\tau)^2 \;=\; M(\tau),
    \qquad
    R^\top R \;=\; E_n\big(P_+(\tau)^2 + P_-(\tau)^2\big) E_n \;=\; E_n M(\tau) E_n.
\]
By Proposition~\ref{prop:gibbs-equal-diag}(b), every diagonal entry of $M(\tau)$ (and hence every diagonal entry of $E_n M(\tau) E_n$) equals $c_n(\tau) = \E_{\mu_\tau}[f] + \frac{2n-1}{\tau}$. Thus $\|L[i,:]\|_2^2 = \|R[:,j]\|_2^2 = c_n(\tau)$ for all $i, j \in [n]$, establishing equation~\eqref{eq:intro-cn-tau}. Because $(L, R)$ is a valid factorization of $\Mcount$, we obtain $\gamma_2(\Mcount) \le \|L\|_{2\to\infty}\|R\|_{1\to 2} = c_n(\tau)$. Conversely, since $f(p) \le \gamma_2(\Mcount)$ everywhere on $\Delta_{n-1}^\circ$ (Lemma~\ref{lem:grad-f}(b)), we have $\E_{\mu_\tau}[f] \le \gamma_2(\Mcount)$ and hence $c_n(\tau) \le \gamma_2(\Mcount) + \frac{2n-1}{\tau}$, proving equation~\eqref{eq:intro-cn-bound}. Setting $\tau = 2n^2$ yields $\frac{2n-1}{\tau} < \frac{1}{n}$, completing part~(a).
\end{proof}

\begin{example}[Two prefixes, $n = 2$]
\label{ex:gibbs-n2}
For $n = 2$, write $p = (x, 1-x)$ with $x \in (0,1)$. Then $A(p) = \begin{pmatrix} 0 & \sqrt{x(1-x)} \\ \sqrt{x(1-x)} & 1-x \end{pmatrix}$ has eigenvalues $\frac{1-x \pm \sqrt{1+2x-3x^2}}{2}$, so $f(p) = \sqrt{1 + 2x - 3x^2}$. The two diagonal entries of $C(p)$ generally differ, yet averaging $C(p) + \tau^{-1}\diag(x^{-1}, (1-x)^{-1})$ against $x(1-x)e^{\tau f(p)}$ makes them identically equal at every finite $\tau > 0$. As $\tau \to \infty$, the mass concentrates at $x = 1/3$ and the common squared length tends to $f(1/3, 2/3) = 2/\sqrt{3} = \gamma_2(\Mcount[2])$.
\end{example}

\subsection{Finite \texorpdfstring{$n\times n$}{n x n} Matrix-Geometric-Mean Construction}
\label{subsec:finite-gm}

While Theorem~\ref{thm:equal-length}(a) yields equal row and column norms and will be used in Section~\ref{sec:cumulants} to obtain the all-orders coefficients, evaluating the $(n-1)$-dimensional simplex integral equation~\eqref{eq:intro-gibbs-M} numerically is expensive at large $n$. We now prove Theorem~\ref{thm:equal-length}(b), which achieves the same $\gamma_2(\Mcount) + \frac{1}{n}$ guarantee using only finite $n\times n$ matrix operations and $O(\log n)$ matrices in memory.

First, we show that each weight-update step produces a valid lower-bound witness $b_k \le \gamma_2(\Mcount)$ via the polar factor of $A(p^{(k)})$.

\begin{lemma}[Polar Lower-Bound Certificate]
\label{lem:polar-bk}
Let $p \in \Delta_{n-1}^\circ$, set $A := A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$ and $C := C(p) = D_p^{-1/2} |A| D_p^{-1/2}$, and define $e_i := C[i,i] > 0$ and $b := \big(\sum_{i=1}^n p_i e_i^2\big)^{1/2}$. Then $b \le \gamma_2(\Mcount)$.
\end{lemma}

\begin{proof}
Let $U := A |A|^{-1} = \sgn(A)$ be the symmetric orthogonal polar factor of $A$, so $U^\top U = I_n$ and $AU = |A|$. Set $W := \diag(e_1, \dots, e_n)$. Since $C = D_p^{-1/2} |A| D_p^{-1/2}$, the diagonal entries of $|A|$ are $|A|[i,i] = p_i e_i$, and therefore
\[
    b^2 \;=\; \sum_{i=1}^n e_i\,(p_i e_i) \;=\; \Tr(W |A|) \;=\; \Tr(W A U) \;\le\; \|W A\|_*,
\]
using trace duality $\Tr(Y U) \le \|Y\|_* \|U\|_{\op} = \|Y\|_*$. Now apply Lemma~\ref{lem:dual}(a): writing $q_i := p_i e_i^2 / b^2$ gives a valid probability vector $q \in \Delta_{n-1}^\circ$ satisfying $D_q^{1/2} = b^{-1} W D_p^{1/2}$, so
\[
    \|W A\|_* \;=\; \big\|W D_p^{1/2} \Hcount[n] D_p^{1/2}\big\|_*
    \;=\; b\,\big\|D_q^{1/2} \Hcount[n] D_p^{1/2}\big\|_*
    \;\le\; b\,\gamma_2(\Hcount[n]) \;=\; b\,\gamma_2(\Mcount).
\]
Dividing $b^2 \le b\,\gamma_2(\Mcount)$ by $b > 0$ proves $b \le \gamma_2(\Mcount)$.
\end{proof}

Next, we record an elementary recursive splitting upper bound on $\gamma_2(\Mcount)$ that lets us convert the multiplicative factor $n^{1/(2N)}$ in equation~\eqref{eq:intro-gm-bound} into the absolute error $1/n$ at $N = O(n\log^2 n)$.

\begin{lemma}[Dyadic Splitting Bound on $\gamma_2(\Mcount)$]
\label{lem:dyadic-gamma2}
For every integer $n \ge 1$, $\gamma_2(\Mcount) \le 1 + \lceil\log_2 n\rceil$.
\end{lemma}

\begin{proof}
Pad $n$ to $M := 2^r$ with $r := \lceil\log_2 n\rceil$ (so $\Mcount$ is a principal submatrix of $\Mcount[M]$, and thus $\gamma_2(\Mcount) \le \gamma_2(\Mcount[M])$). We prove by induction on $r \ge 0$ that $\Mcount[2^r]$ admits a factorization $L_r R_r = \Mcount[2^r]$ with $\|L_r[i,:]\|_2^2 \le r + 1$ and $\|R_r[:,j]\|_2^2 \le r + 1$ for all $i, j \in [2^r]$. For $r = 0$, $L_0 = R_0 = [1]$ has squared norms $1$. For $r \ge 1$, decompose
\[
    \Mcount[2^r] \;=\; \begin{pmatrix} \Mcount[2^{r-1}] & 0 \\ 0 & \Mcount[2^{r-1}] \end{pmatrix} + \begin{pmatrix} 0 & 0 \\ \one_{2^{r-1}}\one_{2^{r-1}}^\top & 0 \end{pmatrix}.
\]
The block-diagonal term factors as $\diag(L_{r-1}, L_{r-1})\diag(R_{r-1}, R_{r-1})$ with every squared row and column norm at most $r$; the rank-one off-diagonal rectangle factors as $\binom{0}{\one}\begin{pmatrix}\one^\top & 0\end{pmatrix}$ with every squared row and column norm at most $1$. Concatenating the two factorizations in disjoint coordinates adds squared norms at most $1$ to every row and column, completing the induction and proving $\gamma_2(\Mcount) \le r + 1 = 1 + \lceil\log_2 n\rceil$.
\end{proof}

We now assemble Lemmas~\ref{lem:grad-f}, \ref{lem:geom-mean}, \ref{lem:polar-bk}, and~\ref{lem:dyadic-gamma2} to prove Theorem~\ref{thm:equal-length}(b).

\begin{proof}[Proof of Theorem~\ref{thm:equal-length}(b)]
Let $N = 2^m$, initialize $p^{(0)} = (1/n, \dots, 1/n) \in \Delta_{n-1}^\circ$, and run the iteration as follows: for $k = 0, \dots, N-1$, set
    \begin{equation}
        C_k \;:=\; C(p^{(k)}),
        \qquad
        e_i^{(k)} \;:=\; C_k[i,i],
        \qquad
        b_k^2 \;:=\; \sum_{i=1}^n p_i^{(k)} (e_i^{(k)})^2,
        \qquad
        p_i^{(k+1)} \;:=\; \frac{p_i^{(k)} (e_i^{(k)})^2}{b_k^2}.
        \label{eq:intro-gm-iter}
    \end{equation}
    Then pair consecutive matrices in $(C_0, \dots, C_{N-1})$ recursively via $X \# Y$ over $m = \log_2 N$ binary-tree levels to produce $G \in \Sym_{++}^n$. Since each $e_i^{(k)} = C_k[i,i] > 0$, every iterate $p^{(k)}$ lies in $\Delta_{n-1}^\circ$, and by Lemma~\ref{lem:polar-bk} we have $b_k \le \gamma_2(\Mcount)$ for every $k \in \{0, \dots, N-1\}$.

By Lemma~\ref{lem:grad-f}(a), every matrix $C_k \in \Sym_{++}^n$ satisfies the Hankel congruence identity $\Hcount[n] C_k^{-1} \Hcount[n] = C_k$. Suppose $X, Y \in \Sym_{++}^n$ both satisfy $\Hcount[n] X^{-1} \Hcount[n] = X$ and $\Hcount[n] Y^{-1} \Hcount[n] = Y$. By Lemma~\ref{lem:geom-mean}(b) (since $\Hcount[n] = (\Hcount[n])^\top$ is invertible),
\[
    \Hcount[n] (X \# Y)^{-1} \Hcount[n] \;=\; \Hcount[n] (X^{-1} \# Y^{-1}) \Hcount[n] \;=\; (\Hcount[n] X^{-1} \Hcount[n]) \# (\Hcount[n] Y^{-1} \Hcount[n]) \;=\; X \# Y.
\]
Hence the manifold $\{G \in \Sym_{++}^n : \Hcount[n] G^{-1} \Hcount[n] = G\}$ is closed under $X \# Y$. Combining adjacent pairs of $(C_0, \dots, C_{N-1})$ recursively across $m = \log_2 N$ binary-tree levels therefore yields $G \in \Sym_{++}^n$ satisfying $\Hcount[n] G^{-1} \Hcount[n] = G$. (Evaluating the binary tree in depth-first streaming order as each $C_k$ is generated stores at most one pending matrix per tree level, i.e., $O(\log N)$ dense $n\times n$ matrices at any time.)

Setting $L := G^{1/2}$ and $R := G^{-1/2}\Mcount$ immediately gives $LR = \Mcount$, $L L^\top = G$, and
\[
    R^\top R \;=\; (\Mcount)^\top G^{-1} \Mcount \;=\; E_n (\Hcount[n] G^{-1} \Hcount[n]) E_n \;=\; E_n G E_n.
\]
Consequently $\|L\|_{2\to\infty} = \|R\|_{1\to 2} = \max_{i\in[n]} \sqrt{G[i,i]}$, so $\gamma_2(\Mcount) \le \max_{i\in[n]} G[i,i]$.

To upper-bound $G[i,i]$, apply Lemma~\ref{lem:geom-mean}(c) inductively up the $m$ levels of the binary tree: at every coordinate $i \in [n]$,
\[
    G[i,i]^{2N} \;\le\; \prod_{k=0}^{N-1} C_k[i,i]^2 \;=\; \prod_{k=0}^{N-1} \big(e_i^{(k)}\big)^2.
\]
From the weight update equation~\eqref{eq:intro-gm-iter}, we have $(e_i^{(k)})^2 = b_k^2\, p_i^{(k+1)} / p_i^{(k)}$ for every $k$. Taking the product over $k = 0, \dots, N-1$ telescopes:
\[
    G[i,i]^{2N} \;\le\; \frac{p_i^{(N)}}{p_i^{(0)}} \prod_{k=0}^{N-1} b_k^2
    \;=\; n\,p_i^{(N)} \prod_{k=0}^{N-1} b_k^2
    \;\le\; n \prod_{k=0}^{N-1} b_k^2,
\]
since $p_i^{(0)} = 1/n$ and $p_i^{(N)} \le 1$. Taking $(2N)$-th roots and applying $b_k \le \gamma_2(\Mcount)$ proves equation~\eqref{eq:intro-gm-bound}.

Finally, choose $N$ to be the smallest power of two at least $n(1 + \lceil\log_2 n\rceil)^2$. Putting $u := \frac{\log n}{2N}$, note that $u \le \frac{\log n}{2n(1+\lceil\log_2 n\rceil)^2} \le 1$, so $n^{1/(2N)} - 1 = e^u - 1 \le 2u = \frac{\log n}{N}$. Combining this with Lemma~\ref{lem:dyadic-gamma2} gives
\[
    \max_{i \in [n]} G[i,i] - \gamma_2(\Mcount)
    \;\le\; \big(n^{1/(2N)} - 1\big)\gamma_2(\Mcount)
    \;\le\; \frac{\log n}{N}\big(1 + \lceil\log_2 n\rceil\big)
    \;\le\; \frac{\log n}{n(1 + \lceil\log_2 n\rceil)} \;<\; \frac{1}{n},
\]
since $\log n < 1 + \lceil\log_2 n\rceil$ for all $n \ge 2$. Moreover, $O(\log N) = O(\log n)$, completing the proof.
\end{proof}

We now record the arithmetic runtime and working-space complexity of the matrix-geometric-mean algorithm of Theorem~\ref{thm:equal-length}(b), both for arbitrary additive accuracy $\varepsilon \in (0, 1]$ and for its two main regimes ($\varepsilon = 1/n$ and fixed asymptotic order $\varepsilon = \Theta((\log n)^{-r})$).

\begin{proposition}[Runtime and Space Complexity of the Matrix-Geometric-Mean Algorithm]
\label{prop:gm-runtime}
Let $n \ge 2$ and $\varepsilon \in (0, 1]$. Set $N = 2^m$ to be the smallest power of two at least $\frac{(1 + \lceil\log_2 n\rceil)^2}{\varepsilon} = \Theta\!\left(\frac{\log^2 n}{\varepsilon}\right)$. Then the finite-$n$ matrix-geometric-mean algorithm of Theorem~\ref{thm:equal-length}(b) outputs square factors $L, R \in \R^{n\times n}$ with $LR = \Mcount$ and $\|L\|_{2\to\infty}\|R\|_{1\to 2} = \max_{i\in[n]} G[i,i] \le \gamma_2(\Mcount) + \varepsilon$ using:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $O\!\left(\frac{n^3 \log^2 n}{\varepsilon}\right)$ arithmetic operations using standard dense eigendecomposition, or $O\!\left(\frac{n^\omega \log^2 n}{\varepsilon}\right)$ operations using fast matrix arithmetic (with exponent $\omega < 2.372$); and
    \item $O\!\left(n^2 \log\!\left(\frac{\log n}{\varepsilon}\right)\right)$ working space (storing at most $\log_2 N + O(1)$ dense $n\times n$ matrices at any time).
\end{enumerate}
Optional conversion to square lower-triangular factors via reverse QR adds $O(n^3)$ operations (absorbed into~(a)). In particular:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item For all-orders accuracy $\varepsilon = 1/n$ (as in Theorem~\ref{thm:equal-length}(b)), the algorithm runs in $O(n^4 \log^2 n)$ arithmetic operations and $O(n^2 \log n)$ space.
    \item For any fixed asymptotic order $\varepsilon = \Theta((\log n)^{-r})$ ($r \ge 1$, matching Theorem~\ref{thm:forest} through order $X^{-r}$), the algorithm runs in $O(n^3 \log^{r+2} n)$ arithmetic operations and $O(n^2 \log\log n)$ space.
\end{itemize}
\end{proposition}

\begin{proof}
Because $N \ge \frac{(1 + \lceil\log_2 n\rceil)^2}{\varepsilon} > \frac{\log n}{2}$ for all $n \ge 2$ and $\varepsilon \in (0, 1]$, setting $u := \frac{\log n}{2N} \le 1$ gives $n^{1/(2N)} - 1 \le 2u = \frac{\log n}{N}$, so Lemma~\ref{lem:dyadic-gamma2} and equation~\eqref{eq:intro-gm-bound} yield
\[
    \max_{i \in [n]} G[i,i] - \gamma_2(\Mcount)
    \;\le\; \frac{\log n}{N}\big(1 + \lceil\log_2 n\rceil\big)
    \;<\; \frac{(1 + \lceil\log_2 n\rceil)^2}{N}
    \;\le\; \varepsilon.
\]

For~(a), each iteration $k \in \{0, \dots, N-1\}$ of equation~\eqref{eq:intro-gm-iter} scales $\Hcount[n]$ diagonally to form $A_k = D_{p^{(k)}}^{1/2}\Hcount[n] D_{p^{(k)}}^{1/2}$ in $O(n^2)$ operations, computes one symmetric eigendecomposition $A_k = Q_k \Lambda_k Q_k^\top$ to form $|A_k| = Q_k |\Lambda_k| Q_k^\top$ in $O(n^3)$ operations, scales $|A_k|$ to $C_k = D_{p^{(k)}}^{-1/2}|A_k| D_{p^{(k)}}^{-1/2}$ in $O(n^2)$ operations, and updates $p^{(k+1)}$ in $O(n)$ operations. Across the entire depth-$m$ binary tree on $N = 2^m$ leaves, there are exactly $N - 1$ internal merges $Z = X \# Y = X^{1/2}(X^{-1/2} Y X^{-1/2})^{1/2} X^{1/2}$. Each merge executes two $n\times n$ symmetric eigendecompositions (for $X^{\pm 1/2}$ and for $(X^{-1/2} Y X^{-1/2})^{1/2}$) plus dense $n\times n$ matrix multiplications, costing $O(n^3)$ operations. Finally, extracting $L = G^{1/2}$ and $G^{-1/2}$ takes one $O(n^3)$ eigendecomposition, forming $R = G^{-1/2}\Mcount$ takes $O(n^2)$ operations via row-wise suffix sums, and optional reverse QR takes $O(n^3)$ operations. Summing $N$ leaf evaluations and $N - 1$ merges yields $O(N n^3) = O(\frac{n^3 \log^2 n}{\varepsilon})$ arithmetic operations (or $O(N n^\omega)$ with fast matrix arithmetic).

For~(b), evaluate the binary tree depth-first using a carry array of $m = \log_2 N$ matrix slots corresponding to levels $0, 1, \dots, m - 1$: upon generating $C_k$, set $Y \leftarrow C_k$ and loop for $\ell = 0, 1, \dots$ while slot $\ell$ is occupied by a matrix $X$, updating $Y \leftarrow X \# Y$, emptying slot $\ell$, and advancing to $\ell + 1$; once an empty slot $\ell$ is reached, store $Y$ in slot $\ell$. At every step, at most $m = \log_2 N = O(\log(\frac{\log n}{\varepsilon}))$ slots hold pending $n\times n$ matrices, plus $O(1)$ scratch matrices for the active geometric mean and eigendecomposition, giving $O(n^2 \log(\frac{\log n}{\varepsilon}))$ total working space. Substituting $\varepsilon = 1/n$ and $\varepsilon = \Theta((\log n)^{-r})$ immediately yields the two specializations.
\end{proof}

\section{Proof of Theorem~\ref{thm:finite-n}}
\label{sec:finite-n}

We now turn to the finite-$n$ properties stated in Theorem~\ref{thm:finite-n}. In Section~\ref{subsec:strict-sep}, we prove that $\gammaF(\Mcount) < \gamma_2(\Mcount)$ for every $n \ge 2$ using a Schur-complement argument. In Section~\ref{subsec:rational-series}, we establish the weight-free convergent rational series for $\gamma_2(\Mcount)^2$ using Rademacher moments of $\det(\cosh(\Hcount[n] D_x))$.

\subsection{Strict Inequality \texorpdfstring{$\gammaF(\Mcount) < \gamma_2(\Mcount)$}{gammaF < gamma2} for Every \texorpdfstring{$n \ge 2$}{n >= 2}}
\label{subsec:strict-sep}

To see why worst-case and root-mean-square factorization norms never coincide for $n \ge 2$, we work with an optimal symmetrized Gram matrix for $\gamma_2(\Mcount)$. We show below that equality $\gammaF(\Mcount) = \gamma_2(\Mcount)$ would force the optimal Gram block $C$ to equal $|\Hcount[n]|$, contradicting the fact that the diagonal entries of $|\Hcount[n]|$ are not all equal.

\begin{proof}[Proof of Theorem~\ref{thm:finite-n}(a)]
For $n = 1$, $\Mcount[1] = [1]$ clearly satisfies $\gammaF(\Mcount[1]) = \gamma_2(\Mcount[1]) = 1$. Fix $n \ge 2$ and set $g := \gamma_2(\Mcount) = \gamma_2(\Hcount[n])$.

First, we construct a symmetric optimal Gram block $C \in \Sym_{++}^n$ satisfying
\begin{equation}
    \begin{pmatrix} C & \Hcount[n] \\ \Hcount[n] & C \end{pmatrix} \;\succeq\; 0,
    \qquad
    C[i,i] \;\le\; g \quad (\forall i \in [n]).
    \label{eq:sym-gram-block}
\end{equation}
Indeed, for any factorization $\Hcount[n] = L R$, rescaling $(L, R) \mapsto (\alpha L, \alpha^{-1} R)$ shows that $\gamma_2(\Hcount[n])$ is the infimum of $\max\{\|L\|_{2\to\infty}^2, \|R\|_{1\to 2}^2\}$, which is the infimum of $c > 0$ for which there exist $X, Y \in \Sym_+^n$ with $\binom{X\;\; \Hcount[n]}{\Hcount[n]\;\; Y} \succeq 0$ and $X[i,i], Y[i,i] \le c$ for all $i \in [n]$. Because PSD matrices with bounded diagonals lie in a compact subset of $\Sym^{2n}$ (as $|W[i,j]| \le \sqrt{W[i,i] W[j,j]}$), the infimum $g$ is attained by some $\binom{X\;\; \Hcount[n]}{\Hcount[n]\;\; Y} \succeq 0$. Since $\Hcount[n] = (\Hcount[n])^\top$, swapping the two diagonal blocks gives $\binom{Y\;\; \Hcount[n]}{\Hcount[n]\;\; X} \succeq 0$; averaging the two yields equation~\eqref{eq:sym-gram-block} with $C := \frac{1}{2}(X + Y)$. Because $\Hcount[n]$ is invertible, any $v \in \ker(C)$ satisfies $v^\top C v = 0$ and hence $\Hcount[n] v = 0$ by PSD-ness of equation~\eqref{eq:sym-gram-block}, forcing $v = 0$; thus $C \in \Sym_{++}^n$. Taking the Schur complement of the top-left block in equation~\eqref{eq:sym-gram-block} yields
\[
    \Hcount[n] C^{-1} \Hcount[n] \;\preceq\; C,
\]
and taking determinants gives $(\det \Hcount[n])^2 / \det C \le \det C$, so
\begin{equation}
    \det C \;\ge\; |\det \Hcount[n]| \;=\; 1.
    \label{eq:detC-ge-1}
\end{equation}

Suppose for contradiction that $\gammaF(\Mcount) = g$. By Lemma~\ref{lem:dual}(a), there exists $q \in \Delta_{n-1}$ achieving $\frac{1}{\sqrt{n}}\|\Hcount[n] D_q^{1/2}\|_* = g$. Define $U := \frac{1}{\sqrt{n}} C^{1/2}$ and $V := C^{-1/2} \Hcount[n] D_q^{1/2}$, so that $UV = \frac{1}{\sqrt{n}} \Hcount[n] D_q^{1/2}$. Using the nuclear-norm Cauchy--Schwarz inequality $\|UV\|_* \le \|U\|_F \|V\|_F$~\cite{bhatia1997matrix}, we obtain
\begin{align*}
    g \;=\; \|UV\|_* \;\le\; \|U\|_F\,\|V\|_F
    &\;=\; \sqrt{\frac{1}{n}\Tr(C)}\,\sqrt{\Tr\!\big(D_q \Hcount[n] C^{-1} \Hcount[n]\big)} \\
    &\;\le\; \sqrt{\frac{1}{n}\sum_{i=1}^n g}\,\sqrt{\Tr(D_q C)}
    \;\le\; \sqrt{g}\,\sqrt{\sum_{i=1}^n q_i g} \;=\; g,
\end{align*}
where we used $\Hcount[n] C^{-1} \Hcount[n] \preceq C$ and $C[i,i] \le g$. Hence every inequality in this chain must be an equality: $\|U\|_F = \|V\|_F = \sqrt{g}$, $C[i,i] = g$ for all $i \in [n]$, and $\|UV\|_* = \|U\|_F\|V\|_F$.

Let $Q \in O(n)$ be an orthogonal polar factor such that $\|UV\|_* = \Tr(Q^\top U V) = \langle U^\top Q, V\rangle_F$. Equality in Cauchy--Schwarz $\langle U^\top Q, V\rangle_F = \|U^\top Q\|_F \|V\|_F$ together with $\|U^\top Q\|_F = \|U\|_F = \|V\|_F = \sqrt{g}$ forces $V = U^\top Q$, and therefore
\[
    V V^\top \;=\; U^\top Q Q^\top U \;=\; U^\top U \;=\; \frac{1}{n} C.
\]
Substituting $V = C^{-1/2} \Hcount[n] D_q^{1/2}$ gives $C^{-1/2} \Hcount[n] D_q \Hcount[n] C^{-1/2} = \frac{1}{n} C$, or equivalently $\Hcount[n] D_q \Hcount[n] = \frac{1}{n} C^2$. Taking determinants and using equation~\eqref{eq:detC-ge-1} yields
\[
    \prod_{i=1}^n q_i \;=\; \frac{(\det C)^2}{n^n (\det \Hcount[n])^2} \;\ge\; n^{-n}.
\]
By the AM--GM inequality, since $q_i \ge 0$ and $\sum_{i=1}^n q_i = 1$, we must have $\prod_{i=1}^n q_i \le n^{-n}$ with equality if and only if $q_1 = \dots = q_n = \frac{1}{n}$. Thus $D_q = \frac{1}{n} I_n$, so $C^2 = (\Hcount[n])^2$, and uniqueness of the positive definite square root forces $C = |\Hcount[n]|$.

However, $C = |\Hcount[n]|$ cannot have constant diagonal $g$ for any $n \ge 2$. Indeed, at coordinate $i = 1$, Cauchy--Schwarz gives
\[
    |\Hcount[n]|[1,1]^2 \;\le\; \big(|\Hcount[n]|^2\big)[1,1] \;=\; ((\Hcount[n])^2)[1,1] \;=\; \sum_{j=1}^n \Hcount[n][1,j]^2 \;=\; 1,
\]
since row~$1$ of $\Hcount[n]$ has only a single $1$ (at $j = n$). Thus $|\Hcount[n]|[1,1] \le 1$. On the other hand, the average diagonal entry of $|\Hcount[n]|$ is $\frac{1}{n}\Tr|\Hcount[n]| = \frac{1}{n}\|\Mcount\|_* > 1$ for every $n \ge 2$: indeed, $\Tr(\Mcount) = n$, whereas $\|\Mcount\|_* = \Tr(\Mcount)$ would force $\Mcount$ to be symmetric positive semidefinite (impossible for $n \ge 2$, as $\Mcount[n][2,1] = 1 \neq 0 = \Mcount[n][1,2]$). This contradicts $C[i,i] = g$ for all $i$, proving $\gammaF(\Mcount) < \gamma_2(\Mcount)$ for every $n \ge 2$.
\end{proof}

\begin{example}[Exact separation at $n = 2$]
\label{ex:sep-n2}
For $n = 2$ and $q = (x, 1-x) \in \Delta_1$, the singular values $s_1, s_2$ of $\Mcount[2] D_q^{1/2}$ satisfy $s_1^2 + s_2^2 = 1 + x$ and $s_1 s_2 = \sqrt{x(1-x)}$, so $\frac{1}{2}\|\Mcount[2] D_q^{1/2}\|_*^2 = \frac{1}{2}(1 + x + 2\sqrt{x(1-x)})$. Maximizing over $x \in [0,1]$ (attained at $x = \frac{1}{2} + \frac{1}{2\sqrt{5}}$) yields $\gammaF(\Mcount[2]) = \frac{\sqrt{3 + \sqrt{5}}}{2} = \frac{1+\sqrt{5}}{2\sqrt{2}} \approx 1.14412$. Meanwhile, for $\gamma_2(\Mcount[2])$, taking $p = q = (1/3, 2/3)$ in equation~\eqref{eq:dual-Kn} and $C = \frac{1}{\sqrt{3}}\binom{2\;\; 1}{1\;\; 2}$ in equation~\eqref{eq:sym-gram-block} certifies $\gamma_2(\Mcount[2]) = \frac{2}{\sqrt{3}} \approx 1.15470 > \gammaF(\Mcount[2])$.
\end{example}

\subsection{Exact Convergent Rational Series via Rademacher Moments}
\label{subsec:rational-series}

We now prove Theorem~\ref{thm:finite-n}(b). By Lemma~\ref{lem:dual}(a), $\gamma_2(\Mcount) = \max_{p \in \Delta_{n-1}} f(p)$ where $f(p) = \|D_p^{1/2} \Hcount[n] D_p^{1/2}\|_*$ is nonnegative and concave on $\Delta_{n-1}$. The proof has two short steps: first we identify the rational numbers $M_k$ in equation~\eqref{eq:intro-Mk} as the even moments of a Rademacher-signed eigenvalue sum $Z$, and second we exploit concavity of $f$ on $\Delta_{n-1}$ to bound the convergence rate of $R_k = M_k / M_{k-1}$ to $\gamma_2(\Mcount)^2$.

\begin{lemma}[Rademacher Moment Identity]
\label{lem:rademacher-moment}
Let $p \sim \operatorname{Unif}(\Delta_{n-1})$ be uniformly distributed on the probability simplex, and independently let $\epsilon_1, \dots, \epsilon_n \in \{-1, 1\}$ be i.i.d.\ uniform Rademacher signs. Denote the real eigenvalues of $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$ by $\lambda_1(p), \dots, \lambda_n(p)$, and define $Z := \sum_{i=1}^n \epsilon_i \lambda_i(p)$. Then for every integer $k \ge 0$,
\[
    \E[Z^{2k}] \;=\; M_k,
\]
where $M_k$ is defined in equation~\eqref{eq:intro-Mk}. In particular, $M_k > 0$, $M_{k+1} M_{k-1} \ge M_k^2$ for all $k \ge 1$, and
\[
    M_1 \;=\; \frac{1}{2} + \frac{\lceil n/2\rceil}{n(n+1)}.
\]
\end{lemma}

\begin{proof}
For $k = 0$, $\E[Z^0] = 1 = M_0$. Fix $p \in \Delta_{n-1}^\circ$ and $t \in \R$. Conditional on $p$, independence of $\epsilon_1, \dots, \epsilon_n$ gives the moment-generating function
\[
    \E\big[e^{tZ} \mid p\big]
    \;=\; \prod_{i=1}^n \E\big[e^{t\epsilon_i \lambda_i(p)}\big]
    \;=\; \prod_{i=1}^n \cosh\!\big(t\lambda_i(p)\big)
    \;=\; \det\cosh\!\big(t A(p)\big).
\]
Because $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2} = D_p^{-1/2}(D_p \Hcount[n]) D_p^{1/2}$ is similar to $D_p \Hcount[n]$ (and hence to its transpose $\Hcount[n] D_p$), we have $\det\cosh(t A(p)) = \det\cosh(t \Hcount[n] D_p) = \mathcal{D}_n(tp)$ for all $p \in \Delta_{n-1}^\circ$ (and by continuity on all of $\Delta_{n-1}$). Comparing coefficients of $t^{2k}/(2k)!$ yields
\[
    \E[Z^{2k} \mid p] \;=\; (2k)!\,\sum_{|\alpha| = 2k} \big([x^\alpha]\mathcal{D}_n(x)\big)\,p^\alpha.
\]
Now take the expectation over $p \sim \operatorname{Unif}(\Delta_{n-1})$. By the standard Dirichlet simplex integral, for every multi-index $\alpha \in \Z_{\ge 0}^n$,
\[
    \E[p^\alpha] \;=\; \frac{(n-1)!\,\alpha!}{(n + |\alpha| - 1)!}.
\]
For $|\alpha| = 2k$, $(2k)!\,\frac{(n-1)!}{(n+2k-1)!} = \binom{n+2k-1}{2k}^{-1}$, which yields $\E[Z^{2k}] = M_k$. Since $\Hcount[n] \neq 0$, $Z$ is not identically zero, so $M_k = \E[Z^{2k}] > 0$, and Cauchy--Schwarz gives $M_k^2 = (\E[Z^{k+1} Z^{k-1}])^2 \le \E[Z^{2k+2}]\E[Z^{2k-2}] = M_{k+1} M_{k-1}$.

Finally, to compute $M_1$, note that $\E[Z^2 \mid p] = \sum_{i=1}^n \lambda_i(p)^2 = \Tr(A(p)^2) = \Tr(\Hcount[n] D_p \Hcount[n] D_p) = \sum_{i+j \ge n+1} p_i p_j$. Since $\E[p_i p_j] = \frac{1 + \one[i=j]}{n(n+1)}$ for $p \sim \operatorname{Unif}(\Delta_{n-1})$, counting the $\frac{n(n+1)}{2}$ pairs $(i,j) \in [n]^2$ with $i + j \ge n + 1$ and the $\lceil n/2\rceil$ diagonal pairs $i = j$ with $2i \ge n + 1$ gives
\[
    M_1 \;=\; \sum_{i+j \ge n+1} \frac{1 + \one[i=j]}{n(n+1)}
    \;=\; \frac{n(n+1)/2 + \lceil n/2\rceil}{n(n+1)}
    \;=\; \frac{1}{2} + \frac{\lceil n/2\rceil}{n(n+1)}. \qedhere
\]
\end{proof}

With $\E[Z^{2k}] = M_k$ in hand, we relate $M_k$ to the moments of $f(p) = \sum_{i=1}^n |\lambda_i(p)|$ and use concavity of $f$ on $\Delta_{n-1}$ to complete the proof of Theorem~\ref{thm:finite-n}(b).

\begin{proof}[Proof of Theorem~\ref{thm:finite-n}(b)]
Write $\gamma_n := \gamma_2(\Mcount)$ and $I_k := \E[f(p)^{2k}]$ for $p \sim \operatorname{Unif}(\Delta_{n-1})$. Pointwise for every $p \in \Delta_{n-1}$ and every sign vector $\epsilon \in \{-1, 1\}^n$, we have $|Z| = \big|\sum_{i=1}^n \epsilon_i \lambda_i(p)\big| \le \sum_{i=1}^n |\lambda_i(p)| = f(p) \le \gamma_n$, and at least two sign vectors (namely $\epsilon_i = \pm\sgn(\lambda_i(p))$) attain $|Z| = f(p)$. Taking conditional $2k$-th moments and then expectations over $p$ gives
\begin{equation}
    2^{1-n} I_k \;\le\; M_k \;\le\; I_k \qquad (\forall k \ge 0).
    \label{eq:Mk-Ik-sandwich}
\end{equation}

Let $p_* \in \Delta_{n-1}$ be a maximizer of $f$ (so $f(p_*) = \gamma_n$). The affine contraction $\Phi(p) := \frac{1}{2}(p + p_*)$ maps $\Delta_{n-1}$ into $\Delta_{n-1}$ with Jacobian $2^{-(n-1)} = 2^{1-n}$. By concavity of $f$ (Lemma~\ref{lem:dual}(a)) and AM--GM,
\[
    f\!\left(\frac{p + p_*}{2}\right) \;\ge\; \frac{f(p) + f(p_*)}{2} \;=\; \frac{f(p) + \gamma_n}{2} \;\ge\; \sqrt{\gamma_n\,f(p)}
    \qquad (\forall p \in \Delta_{n-1}).
\]
Integrating the $(4k)$-th power over $\Phi(\Delta_{n-1}) \subseteq \Delta_{n-1}$ yields
\[
    I_{2k} \;=\; \E\big[f(q)^{4k}\big]
    \;\ge\; 2^{1-n}\,\E\big[f(\Phi(p))^{4k}\big]
    \;\ge\; 2^{1-n}\,\gamma_n^{2k}\,\E\big[f(p)^{2k}\big]
    \;=\; 2^{1-n}\,\gamma_n^{2k}\,I_k.
\]
By Lemma~\ref{lem:rademacher-moment}, the ratios $R_k := M_k / M_{k-1}$ are non-decreasing ($R_{k+1} - R_k = \frac{M_{k+1} M_{k-1} - M_k^2}{M_k M_{k-1}} \ge 0$), and $R_k \le \gamma_n^2$ because $Z^2 \le \gamma_n^2$ everywhere implies $M_k = \E[Z^{2k}] \le \gamma_n^2 \E[Z^{2k-2}] = \gamma_n^2 M_{k-1}$. Combining monotonicity of $R_j$ with equation~\eqref{eq:Mk-Ik-sandwich} and the concavity inequality above gives, for every $k \ge 1$,
\[
    R_{2k}^k \;\ge\; \prod_{j=k+1}^{2k} R_j \;=\; \frac{M_{2k}}{M_k}
    \;\ge\; \frac{2^{1-n} I_{2k}}{I_k} \;\ge\; 2^{2-2n} \gamma_n^{2k}.
\]
Taking $k$-th roots establishes $R_{2k} \le \gamma_n^2 \le 2^{2(n-1)/k} R_{2k}$ for all $k \ge 1$. In particular, $R_k \to \gamma_n^2$ as $k \to \infty$, and telescoping $R_1 + \sum_{k=1}^\infty (R_{k+1} - R_k) = \lim_{k\to\infty} R_k = \gamma_n^2$ (with $R_1 = M_1 = \frac{1}{2} + \frac{\lceil n/2\rceil}{n(n+1)}$) proves equation~\eqref{eq:intro-rational-series} and equation~\eqref{eq:intro-rational-geom}.
\end{proof}

\begin{example}[Two prefixes, $n = 2$]
\label{ex:series-n2}
For $n = 2$ and $p = (1-x, x)$, the eigenvalues of $A(p)$ are $\frac{x \pm \sqrt{4x - 3x^2}}{2}$, so conditional on $p$, $Z^2$ takes the values $x^2$ and $4x - 3x^2$ with probability $1/2$ each. Integrating over $x \in [0,1]$ yields
\[
    M_k \;=\; \frac{1}{2}\left(\frac{1}{2k+1} + \sum_{r=0}^k \binom{k}{r}\frac{4^{k-r}(-3)^r}{k + r + 1}\right),
\]
giving $M_0, M_1, \dots, M_4 = 1, \frac{2}{3}, \frac{2}{3}, \frac{26}{35}, \frac{274}{315}$ and converging monotonically to $\gamma_2(\Mcount[2])^2 = \frac{4}{3}$, the maximum of $4x - 3x^2$ on $[0,1]$.
\end{example}

\begin{remark}[Arithmetic complexity of the rational moments $M_k$]
\label{rem:rational-series-runtime}
For fixed dimension $n$, truncating $\cosh(\Hcount[n] D_x)$ to $\sum_{r=0}^k (\Hcount[n] D_x)^{2r}/(2r)!$ and evaluating the determinant in the truncated multivariate polynomial ring $\mathbb{Q}[x_1, \dots, x_n] / \langle x^\alpha : |\alpha| > 2k\rangle$ (which has $\binom{n+2k}{2k}$ monomials) via a division-free determinant algorithm such as Berkowitz's algorithm ($O(n^4)$ ring operations) computes $M_k$ in $O\!\left(n^4 \binom{n+2k}{2k}^2\right)$ exact rational operations. Reaching multiplicative accuracy $2^{2(n-1)/k} \le 1 + \varepsilon$ via equation~\eqref{eq:intro-rational-geom} requires $k = \Theta(n/\varepsilon)$; thus Theorem~\ref{thm:finite-n}(b) is polynomial in $1/\varepsilon$ for fixed small $n$ (and exact in rational arithmetic), while scaling exponentially in $n$ as $n$ grows (complementing the polynomial-time factorization algorithms of Propositions~\ref{prop:tridiag-runtime} and~\ref{prop:gm-runtime}).
\end{remark}

\section{Unified Discrete-to-Continuous Variational Reduction}
\label{sec:variational}

In this section, we prove the variational reduction used in Theorems~\ref{thm:forest}, \ref{thm:gammaF-gap}, and~\ref{thm:cumulant}. Rather than analyzing $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ separately, we reduce both discrete nuclear-norm maximizations (up to an error of $O(n^{-\eta})$, which is smaller than every fixed power of $1/X$) to the critical value of a single smooth variational quotient on the Banach algebra $W^{1,1}[0,1]$, parameterized by $d \in \{0, 1\}$.

Recall $\langle v \rangle := \int\limits_0^1 v(x)\,dx$. For a function $u \in W^{1,1}[0,1]$ (working throughout with its continuous representative and norm $\|u\|_E := \|u\|_\infty + \|u'\|_1$) and $t \in \C$, define the $2\times 2$ linear transfer system
\begin{equation}
    P'(x) \;=\; t\,A(u(x))\,P(x),
    \qquad
    A(u) \;:=\; \begin{pmatrix} 0 & e^u \\ e^{-u} & 0 \end{pmatrix},
    \qquad
    P(0) \;=\; e_1 \;=\; \begin{pmatrix} 1 \\ 0 \end{pmatrix},
    \label{eq:var-ode}
\end{equation}
and set $D_u(t) := P_1(1)$. For any cutoff $h \ge 2$, define the three shift-invariant functionals
\begin{equation}
    B_h(u) \;:=\; \int\limits_0^h \log\!\left(\frac{D_u(t)}{\cosh t}\right)\frac{dt}{t^2},
    \qquad
    M(u) \;:=\; \sqrt{\langle e^u \rangle\langle e^{-u} \rangle},
    \qquad
    E(u) \;:=\; \log\langle e^u \rangle - \langle u \rangle,
    \label{eq:var-BME}
\end{equation}
where the branch of the logarithm in $B_h(u)$ is continued analytically from $u = 0$ (at which $D_0(t) = \cosh t$). Adding any constant $c$ to $u$ leaves $M(u)$ and $E(u)$ unchanged directly, and leaves $D_u(t)$ (hence $B_h(u)$) unchanged because conjugating $A(u + c)$ by $\diag(e^{c/2}, e^{-c/2})$ recovers $A(u)$ without altering the $(1,1)$-entry of the propagator. We therefore restrict $u$ to the closed mean-zero subspace
\[
    E_0 \;:=\; \big\{u \in W^{1,1}[0,1] : \langle u \rangle = 0\big\}.
\]
For $d \in \{0, 1\}$, we study the stationary value $R_{d,h}(z)$ near $u = 0$ of the unified variational quotient
\begin{equation}
    \mathcal{Q}_{d,h}(u; z) \;:=\; \frac{1 + z\big(B_h(u) - d\,E(u)\big)}{M(u)}.
    \label{eq:var-quotient}
\end{equation}
Notice that for $d = 0$, reflection and transposition of equation~\eqref{eq:var-ode} give $D_{-u(1-\cdot)}(t) = D_u(t)$, so the quotient $\mathcal{Q}_{0,h}$ is invariant under $u(x) \mapsto -u(1-x)$; uniqueness of the critical point therefore forces $u(1-x) = -u(x)$, on which $\langle e^u \rangle = \langle e^{-u} \rangle = \langle \cosh u \rangle$ and $M(u) = \langle \cosh u \rangle$.

The main result of this section is the following variational reduction.

\begin{theorem}[All-Orders Variational Reduction]
\label{thm:variational-master}
There exist absolute constants $\delta_0 > 0$ and $\eta_0 \in (0, 1/3)$ such that for every $d \in \{0, 1\}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{Holomorphic stationary branch and cutoff removal:} For every $h \ge 2$ and $|z| \le \delta_0/(1 + \log h)$, $\mathcal{Q}_{d,h}(\cdot; z)$ has a unique stationary point $u_{d,h}(z)$ in a fixed small ball about $0$ in $E_0$, depending holomorphically on $z$ with $u_{d,h}(0) = 0$. Writing $R_{d,h}(z) := \mathcal{Q}_{d,h}(u_{d,h}(z); z)$, the limits
    \[
        c_{d,r} \;:=\; \lim_{h\to\infty} [z^{r+1}]\,R_{d,h}(z) \qquad (r \ge 1)
    \]
    exist and satisfy $|c_{d,r} - [z^{r+1}]R_{d,h}(z)| \lesssim_r (1 + \log h)^r / h$ and $|c_{d,r}| \le K^{r+1} r!$ for an absolute constant $K$. Setting $h = n^\eta$ for any fixed $0 < \eta \le \eta_0$ yields, for every fixed $N \ge 1$,
    \begin{equation}
        X R_{d,h}(1/X) \;=\; X + \sum_{r=1}^N c_{d,r} X^{-r} + O_N\!\left(X^{-N-1}\right).
        \label{eq:var-master-asymp}
    \end{equation}
    \item \emph{Exact matching with the discrete norms:} With $h = n^\eta$ ($0 < \eta \le \eta_0$),
    \begin{equation}
        \pi\gamma_2(\Mcount) \;=\; X R_{0,h}(1/X) + O(n^{-\eta}),
        \qquad
        \pi\gammaF(\Mcount) \;=\; X R_{1,h}(1/X) + O(n^{-\eta} + n^{\eta - 1/2}).
        \label{eq:var-master-match}
    \end{equation}
    In particular, both $\pi\gamma_2(\Mcount)$ and $\pi\gammaF(\Mcount)$ admit all-orders asymptotic expansions equation~\eqref{eq:intro-all-orders} with coefficients $a_r = c_{0,r}$ and $a_r^{(\mathrm{F})} = c_{1,r}$.
\end{enumerate}
\end{theorem}

The proof proceeds in three subsections: Section~\ref{subsec:var-ode-estimates} establishes uniform Banach-algebra estimates on the transfer system equation~\eqref{eq:var-ode} and proves part~(a); Section~\ref{subsec:var-d0} matches $d = 0$ to $\pi\gamma_2(\Mcount)$; and Section~\ref{subsec:var-d1} matches $d = 1$ to $\pi\gammaF(\Mcount)$.

\subsection{Uniform Transfer-ODE Estimates and Cutoff Removal}
\label{subsec:var-ode-estimates}

To construct the stationary branch $u_{d,h}(z)$ and pass to $h \to \infty$, we first compute the Fr\'echet gradient $G_h(u) := \nabla B_h(u)$ (with respect to the integral pairing $\langle u, v\rangle = \int\limits_0^1 u(x)v(x)\,dx$) and prove uniform holomorphy bounds on a small ball in the complexified Banach algebra $E = W^{1,1}[0,1]$. Let $U_t(x, y)$ denote the fundamental propagator of equation~\eqref{eq:var-ode}, and put $P(x) := U_t(x, 0) e_1$ and $Q(x) := U_t(1, x)^\top e_1$. Varying $u$ in equation~\eqref{eq:var-ode} inserts $t A'(u(x))\,\delta u(x)$ into the propagator, giving
\begin{equation}
    G_h(u)(x) \;=\; \nabla B_h(u)(x) \;=\; \int\limits_0^h \frac{Q(x)^\top A'(u(x)) P(x)}{D_u(t)}\,\frac{dt}{t}.
    \label{eq:var-Gh}
\end{equation}

Our first lemma proves that $B_h$ and $G_h$ are bounded on a fixed small ball in $E = W^{1,1}[0,1]$, independent of $t > 0$, by passing to the eigenbasis of $A(0)$ where the Riccati ratio equation contracts.

\begin{lemma}[Uniform Transfer-Equation Bounds on {$W^{1,1}[0,1]$}]
\label{lem:transfer-bounds}
There exists an absolute constant $\rho_0 > 0$ such that on the complex ball $\{u \in W^{1,1}[0,1] : \|u\|_E \le \rho_0\}$, the maps $B_h$ and $G_h$ are holomorphic for every $h \ge 2$ and satisfy the uniform bounds
\begin{equation}
    |B_h(u)| \;\lesssim\; 1,
    \qquad
    \|G_h(u)\|_E \;\lesssim\; 1 + \log h,
    \qquad
    |B_{h'}(u) - B_h(u)| \;\lesssim\; h^{-1} \quad (h' \ge h \ge 2),
    \label{eq:transfer-bounds}
\end{equation}
as well as the uniform large-$t$ determinant estimate $\log D_u(t) = t + O(1)$ for all $t \ge 1$.
\end{lemma}

\begin{proof}
Pass to the orthonormal eigenbasis $v_+ = (1, 1)^\top/\sqrt{2}$, $v_- = (1, -1)^\top/\sqrt{2}$ of $A(0) = \binom{0\;\; 1}{1\;\; 0}$, writing $P = P_+ v_+ + P_- v_-$ and $Q = Q_+ v_+ + Q_- v_-$. Define the Riccati ratios $\rho := P_- / P_+$ and $\sigma := Q_- / Q_+$, and set $a := \cosh u$, $b := \sinh u$. Because $A(u) = a\binom{0\;\; 1}{1\;\; 0} + b\binom{0\;\; 1}{-1\;\; 0}$ acts in the $(v_+, v_-)$ basis as $\binom{a\;\; -b}{b\;\; -a}$, system equation~\eqref{eq:var-ode} reads $P_+' = t(a P_+ - b P_-)$ and $P_-' = t(b P_+ - a P_-)$ with $P_+(0) = P_-(0) = 1/\sqrt{2}$, yielding
\begin{equation}
    \rho' \;=\; t\big(b(1 + \rho^2) - 2a\rho\big),
    \qquad
    \rho(0) \;=\; 1,
    \qquad
    (\log P_+)' \;=\; t(a - b\rho).
    \label{eq:riccati-rho}
\end{equation}
The backward equation for $Q(x)$ transforms to the same system with $-u(1-x)$ in place of $u(x)$, giving the analogous equation for $\sigma(x)$ with $\sigma(1) = 1$.

Moving $-2t\rho$ to the left in equation~\eqref{eq:riccati-rho} and integrating with integrating factor $e^{2tx}$ gives the fixed-point equation
\[
    \rho(x) \;=\; e^{-2tx} + t\int\limits_0^x e^{-2t(x-y)}\big[b(1 + \rho^2) - 2(a - 1)\rho\big](y)\,dy.
\]
For every $t \ge 0$, the integral kernel satisfies $t\int\limits_0^x e^{-2t(x-y)}\,dy \le \frac{1}{2}$. Since $\|b\|_\infty, \|a - 1\|_\infty = O(\|u\|_\infty)$, for $\rho_0 > 0$ sufficiently small this integral operator is a strict contraction on the ball $\{\|\rho\|_\infty \le 2\}$ for all $t \ge 0$ (with contraction factor independent of $t$). Reconstructing $P_+$ by integrating $(\log P_+)' = t(a - b\rho)$ recovers the unique solution of equation~\eqref{eq:var-ode}, and the contraction yields $\rho(x) = e^{-2tx} + O(\|u\|_\infty)$ and $\sigma(x) = e^{-2t(1-x)} + O(\|u\|_\infty)$ for all $x \in [0,1]$ and $t \ge 0$. In particular, $1 + \rho(1)$ and $1 + \rho\sigma$ stay bounded away from zero on $\|u\|_E \le \rho_0$.

To control $\|\rho'\|_1$ and the large-$t$ behavior of $D_u(t)$, introduce the local equilibrium $r := \tanh(u/2)$ (which satisfies $b(1 + r^2) - 2ar = 0$ and $a - br = 1$) and put $d := \rho - r$. Subtracting $r'$ from equation~\eqref{eq:riccati-rho} gives
\[
    d' \;=\; -t\big(2a - b(\rho + r)\big) d - r'.
\]
For $\rho_0$ small, $\operatorname{Re}(2a - b(\rho + r)) \ge 1$ everywhere on $[0,1]$. Variation of constants yields
\[
    t\|d\|_1 \;\le\; |d(0)| + \|r'\|_1 \;=\; O(1),
\]
so $\|\rho'\|_1 \le \|d'\|_1 + \|r'\|_1 = O(1)$ for all $t \ge 0$, and the same bound holds for $\|\sigma'\|_1$. Because $P_1(1) = \frac{1}{\sqrt{2}}(P_+(1) + P_-(1)) = \frac{1}{\sqrt{2}} P_+(1)(1 + \rho(1))$ and $a - b\rho = 1 - bd$, integrating $(\log P_+)'$ yields
\begin{equation}
    \log D_u(t) \;=\; t\int\limits_0^1 (a - b\rho)\,dx + \log\!\left(\frac{1 + \rho(1)}{2}\right)
    \;=\; t - t\int\limits_0^1 b d\,dx + \log\!\left(\frac{1 + \rho(1)}{2}\right)
    \;=\; t + O(1),
    \label{eq:logDu-large-t}
\end{equation}
for all $t \ge 0$. For $0 \le t \le 1$, iterating the off-diagonal generator $t A(u)$ shows $D_u(t) = 1 + O(t^2)$, so $\log(D_u(t)/\cosh t) = O(t^2)$. Integrating equation~\eqref{eq:logDu-large-t} against $dt/t^2$ over $[0, h]$ and $[h, h']$ proves $|B_h(u)| \lesssim 1$ and $|B_{h'}(u) - B_h(u)| \lesssim h^{-1}$.

Finally, since $D_u(t) = Q(x)^\top P(x) = Q_+(x) P_+(x)(1 + \rho(x)\sigma(x))$ for every $x \in [0,1]$, writing $A'(u) = \binom{0\;\; e^u}{-e^{-u}\;\; 0}$ in the $(v_+, v_-)$ basis expresses the integrand numerator-over-denominator in equation~\eqref{eq:var-Gh} explicitly as
\begin{equation}
    \frac{Q(x)^\top A'(u(x)) P(x)}{D_u(t)}
    \;=\; \frac{b(1 - \rho\sigma) + a(\sigma - \rho)}{1 + \rho\sigma}.
    \label{eq:Gh-integrand}
\end{equation}
Because $E = W^{1,1}[0,1]$ is a Banach algebra and $\|\rho\|_E, \|\sigma\|_E = O(1)$ with $|1 + \rho\sigma| \gtrsim 1$, the $E$-norm of equation~\eqref{eq:Gh-integrand} is $O(1)$ for $t \ge 1$. For $0 \le t \le 1$, equation~\eqref{eq:riccati-rho} implies $\rho, \sigma = 1 + O_E(t)$, so the numerator of equation~\eqref{eq:Gh-integrand} is $O_E(t)$. Integrating equation~\eqref{eq:var-Gh} against $dt/t$ over $[0, 1]$ and $[1, h]$ proves $\|G_h(u)\|_E \lesssim 1 + \log h$. Holomorphy of $B_h$ and $G_h$ follows from holomorphy of the contracting fixed point $\rho$ in $u$ and dominated convergence in $t$; by Cauchy's integral formula on a slightly smaller ball, the same bounds hold for all first Fr\'echet derivatives in $u$.
\end{proof}

Using the holomorphy bounds of Lemma~\ref{lem:transfer-bounds}, we now solve the stationarity equation for $\mathcal{Q}_{d,h}(\cdot; z)$ on the mean-zero subspace $E_0$ by contraction mapping and remove the cutoff $h \to \infty$ via dyadic interpolation, proving Theorem~\ref{thm:variational-master}(a).

\begin{proof}[Proof of Theorem~\ref{thm:variational-master}(a)]
Let $\Pi_0 v := v - \langle v \rangle$ denote the bounded projection onto the mean-zero subspace $E_0 \subset E$. On $E_0$, the gradients of $M(u) = \sqrt{\langle e^u\rangle\langle e^{-u}\rangle}$ and $E(u) = \log\langle e^u\rangle - \langle u\rangle$ with respect to the integral pairing are
\[
    \nabla M(u) \;=\; \frac{M(u)}{2}\left(\frac{e^u}{\langle e^u\rangle} - \frac{e^{-u}}{\langle e^{-u}\rangle}\right) \;=\; u + O_E(\|u\|_E^2),
    \qquad
    \nabla E(u) \;=\; \frac{e^u}{\langle e^u\rangle} - 1 \;=\; u + O_E(\|u\|_E^2),
\]
both automatically lying in $E_0$. Since $B_h$ is invariant under adding constants to $u$, $\langle G_h(u) \rangle = 0$ identically, so $G_h(u) \in E_0$ as well. Differentiating $\mathcal{Q}_{d,h}(u; z) = \frac{1 + z(B_h(u) - d E(u))}{M(u)}$ shows that $u \in E_0$ is stationary if and only if
\begin{equation}
    \nabla M(u) \;=\; \frac{z M(u)}{1 + z\big(B_h(u) - d E(u)\big)}\,\big(G_h(u) - d\nabla E(u)\big).
    \label{eq:var-stat-eq}
\end{equation}
Equivalently, rewriting equation~\eqref{eq:var-stat-eq} as $u = \Psi_{d,h,z}(u) := (u - \nabla M(u)) + \frac{z M(u)}{1 + z(B_h(u) - d E(u))}(G_h(u) - d\nabla E(u))$, note that $u - \nabla M(u) = O_E(\|u\|_E^2)$ has Fr\'echet derivative $O(\|u\|_E)$ at $u$. By Lemma~\ref{lem:transfer-bounds} and Cauchy's derivative estimates, there exist absolute constants $\rho_1 \in (0, \rho_0/2)$ and $\delta_0 > 0$ such that for every $h \ge 2$ and every complex $|z| \le \delta_0 / (1 + \log h)$, $\Psi_{d,h,z}$ maps the ball $\{\|u\|_E \le \rho_1\} \subset E_0$ into itself with Lipschitz constant at most $1/2$. By the Banach fixed-point theorem, there is a unique holomorphic fixed point $u_{d,h}(z) \in E_0$ with $u_{d,h}(0) = 0$. Note also that for real $z$, $u_{d,h}(z)$ is real and $C^1$ on $[0,1]$: indeed, \eqref{eq:Gh-integrand} expresses $G_h(u) = \alpha(x)\sinh u + \beta(x)\cosh u$ with $C^1$ coefficients $\alpha = (1-\rho\sigma)/(1+\rho\sigma)$ and $\beta = (\sigma-\rho)/(1+\rho\sigma)$ of size $O(1+\log h)$, so equation~\eqref{eq:var-stat-eq} determines $u(x)$ pointwise by the implicit function theorem because the local derivative of $\nabla M(u)$ in $u$ is near $1$ while the right-hand side has derivative $O(|z|(1+\log h))$.

To remove the cutoff $h$, fix $2 \le h \le h' \le 2h$ and interpolate linearly via $B_\theta := (1 - \theta) B_h + \theta B_{h'}$ for $\theta \in [0, 1]$. The same contraction applies throughout $\theta \in [0,1]$ on the disk $|z| \le \delta_0 / (1 + \log h')$, giving a branch $u_\theta(z)$ differentiable in $\theta$ (since $I - D\Psi$ is invertible) and stationary value $R_\theta(z)$. Setting $S_\theta(z) := (R_\theta(z) - 1)/z$ (holomorphic at $z = 0$ with $S_\theta(0) = 0$ since $B_h(0) = E(0) = 0$), stationarity in $u$ causes all $\partial_\theta u_\theta$ terms to vanish, leaving only the explicit $\theta$-derivative:
\[
    \frac{d S_\theta}{d\theta} \;=\; \frac{B_{h'}(u_\theta) - B_h(u_\theta)}{M(u_\theta)}.
\]
By Lemma~\ref{lem:transfer-bounds}, $\sup_{|z| \le \delta_0/(1 + \log h')} |S_{h'}(z) - S_h(z)| \lesssim h^{-1}$. Taking dyadic steps $h_k = 2^k$, Cauchy's integral formula on $|z| = \delta_0/(1 + \log 2^{k+1})$ bounds each $r$-th coefficient of the increment by
\[
    \big|[z^r]\big(S_{2^{k+1}} - S_{2^k}\big)\big| \;\le\; C\,2^{-k}\big[C(1 + k)\big]^r \qquad (\forall k, r \ge 1).
\]
Summing over $k$ proves that $c_{d,r} := \lim_{h\to\infty} [z^r] S_h(z) = \lim_{h\to\infty} [z^{r+1}] R_{d,h}(z)$ exists, satisfies $|c_{d,r} - [z^r]S_h(z)| \lesssim_r (1 + \log h)^r / h$ (using the same interpolation on any final partial interval), and obeys the Gevrey-1 bound $|c_{d,r}| \le C\sum_{k\ge 1} 2^{-k}[C(1+k)]^r \le K^{r+1} r!$ by comparison with the gamma integral.

Finally, choose $\eta_0 > 0$ small enough that $1/X \le \frac{1}{2}\delta_0 / (1 + \log(2 n^{\eta_0}))$ for all large $n$. Taking $z = 1/X$ and $h = n^\eta$ ($0 < \eta \le \eta_0$), $z$ lies inside half of every dyadic disk up to $h$. For every fixed $N \ge 1$, the Taylor remainder past degree $N$ of each dyadic increment $S_{2^{k+1}}(z) - S_{2^k}(z)$ is bounded by $C 2^{-k}[C(1+k)|z|]^{N+1}$ via a geometric series, and the initial function $S_2(z)$ has remainder $O_N(|z|^{N+1})$. Summing over $k$ and replacing $[z^r]S_h$ by $c_{d,r}$ for $1 \le r \le N$ (at total cost $O_N((\log n)^N / n^\eta) = O_N(X^{-N-1})$) yields equation~\eqref{eq:var-master-asymp}.
\end{proof}

\subsection{Discrete-to-Continuous Matching for Adjustable Row Weights (\texorpdfstring{$d = 0$}{d=0}, \texorpdfstring{$\gamma_2$}{gamma2})}
\label{subsec:var-d0}

We now prove the first half of equation~\eqref{eq:var-master-match}: $\pi\gamma_2(\Mcount) = X R_{0,h}(1/X) + O(n^{-\eta})$. By Lemma~\ref{lem:dual}, for any probability vectors $p, q \in \Delta_{n-1}$, writing $T(p,q) := D_p^{1/2}\Mcount D_q^{1/2}$ and $D(t) := \det(I_n + t^2 T(p,q) T(p,q)^\top)$, we have
\[
    \pi\gamma_2(\Mcount) \;=\; \max_{p,q \in \Delta_{n-1}} \int\limits_0^\infty \log D(t)\,\frac{dt}{t^2}.
\]
To pass from this $n\times n$ determinant to continuous paths on $[0,1]$, we start from the Cauchy--Binet alternating-shear representation $D(t) = e_1^\top B_n \cdots B_1 e_1$ in Lemma~\ref{lem:cauchy-binet}(a), which embeds every discrete weight pair $(p, q)$ as a piecewise-constant velocity path $k \in \{\pm 1\}$ whose low-frequency integral is globally concave.

\begin{lemma}[Continuous Shear ODE and Global Concavity of the Low-Frequency Integral]
\label{lem:distortions-concave}
Let $p, q \in \Delta_{n-1}$, and divide $[0,1]$ into $2n$ consecutive intervals of lengths $q_1/2, p_1/2, \dots, q_n/2, p_n/2$, setting $k(s) = -1$ on lower-shear intervals ($q_i/2$) and $k(s) = +1$ on upper-shear intervals ($p_i/2$). Extending to arbitrary measurable $k : [0,1] \to [-1, 1]$, let $V_t(r, s)$ be the propagator of
\[
    P'(s) \;=\; t\big(A_0 + k(s) J\big)P(s),
    \qquad
    A_0 := \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix},
    \qquad
    J := \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix},
\]
and put $E_k(t) := e_1^\top V_t(1, 0) e_1$. Then $E_k(t) = D(t)$ for the discrete path $k$, and for every cutoff $H > 0$, the low-frequency functional $I_H(k) := \int\limits_0^H \log E_k(t)\frac{dt}{t^2}$ is globally concave on $\{k \in L^\infty[0,1] : |k| \le 1\}$, with gradient density $\nabla I_H(k)(s) = \int\limits_0^H \frac{Q(s)^\top J P(s)}{E_k(t)}\frac{dt}{t}$ (where $P(s) = V_t(s,0)e_1$, $Q(s) = V_t(1,s)^\top e_1$).
\end{lemma}

\begin{proof}
On a lower-shear interval of length $q_i/2$, $A_0 - J = \binom{0\;\; 0}{2\;\; 0}$ is nilpotent, so $\exp(\frac{t q_i}{2}(A_0 - J)) = \binom{1\;\; 0}{t q_i\;\; 1}$; similarly on an upper-shear interval of length $p_i/2$, $\exp(\frac{t p_i}{2}(A_0 + J)) = \binom{1\;\; t p_i}{0\;\; 1}$. Hence $V_t(1,0) = B_n \cdots B_1$ and $E_k(t) = D(t)$ by Lemma~\ref{lem:cauchy-binet}(a). For arbitrary measurable $|k| \le 1$, since $A_0 + k(s) J$ has nonnegative off-diagonal entries $1 \pm k(s) \ge 0$, $P(s) = V_t(s,0)e_1$ and $Q(s) = V_t(1,s)^\top e_1$ stay componentwise nonnegative (and nonzero since $\det V_t = 1$). Varying $k \mapsto k + \delta k$ inserts $t J\,\delta k(s)$ into the propagator, giving first variation $\delta \log E_k(t) = \int\limits_0^1 \frac{t Q(s)^\top J P(s)}{E_k(t)}\,\delta k(s)\,ds$. Differentiating a second time at $0 \le s < r \le 1$ by the quotient rule gives the symmetric Hessian kernel
\[
    \frac{\delta^2 \log E_k(t)}{\delta k(s)\,\delta k(r)}
    \;=\; \frac{t^2}{E_k(t)^2}\Big(E_k(t)\,Q(r)^\top J V_t(r, s) J P(s) - \big(Q(r)^\top J P(r)\big)\big(Q(s)^\top J P(s)\big)\Big).
\]
Using $E_k(t) = Q(r)^\top V_t(r, s) P(s)$, $Q(s)^\top = Q(r)^\top V_t(r, s)$, and $P(r) = V_t(r, s) P(s)$, this expression is $t^2 / E_k(t)^2$ times the determinant of the $2\times 2$ matrix product
\[
    \begin{pmatrix} Q(r)^\top \\ Q(r)^\top J \end{pmatrix} V_t(r, s) \begin{pmatrix} P(s) & J P(s) \end{pmatrix}.
\]
The three determinants are $\det\binom{Q(r)^\top}{Q(r)^\top J} = \|Q(r)\|_2^2$, $\det V_t(r, s) = 1$ (since $A_0 + k J$ is traceless), and $\det(P(s)\;\; J P(s)) = -\|P(s)\|_2^2$. Thus for $s < r$,
\begin{equation}
    \frac{\delta^2 \log E_k(t)}{\delta k(s)\,\delta k(r)} \;=\; -t^2\,\frac{\|P(s)\|_2^2\,\|Q(r)\|_2^2}{E_k(t)^2}.
    \label{eq:hessian-kernel}
\end{equation}
After removing the minus sign, the symmetric kernel equals $\frac{t^2}{E_k(t)^2}\|Q(s)\|_2^2 \|Q(r)\|_2^2 \cdot w(\min(s, r))$ where $w(s) := \|P(s)\|_2^2 / \|Q(s)\|_2^2$. Because $P$ is entrywise non-decreasing and $Q$ is entrywise non-increasing along $[0,1]$, $w(s)$ is positive and non-decreasing, so $w(\min(s, r)) = w(0) + \int\limits_0^1 \one[s \ge y]\one[r \ge y]\,dw(y)$ is a positive semidefinite kernel. Hence $\log E_k(t)$ is concave in $k$ for every $t > 0$. Since both variations are $O(t^2)$ as $t \to 0$, integrating against $dt/t^2$ over $(0, H]$ proves global concavity of $I_H(k)$ and justifies the gradient formula.
\end{proof}

Now fix $0 < \eta \le \eta_0 < 1/3$, set $h := n^\eta$, and let $u := u_{0,h}(1/X) \in E_0$ be the real antisymmetric stationary function from Theorem~\ref{thm:variational-master}(a). To connect $I_H$ to $B_h(u)$ and the high-frequency tail $T_H(k) := \int\limits_H^\infty \log E_k(t)\frac{dt}{t^2}$, define the speed reparameterization
\begin{equation}
    C \;:=\; \frac{1}{M(u)},
    \qquad
    s(x) \;:=\; C\int\limits_0^x \cosh u(y)\,dy,
    \qquad
    v(s(x)) \;:=\; \tanh u(x),
    \qquad
    H \;:=\; \frac{h}{C}.
    \label{eq:speed-reparam}
\end{equation}
Since $ds = C\cosh u(x)\,dx$ and $\sqrt{1 - v(s(x))^2} = \operatorname{sech} u(x)$, we have $C = C(v) := \int\limits_0^1 \sqrt{1 - v(s)^2}\,ds$, and substituting $s = s(x)$ into $P'(s) = t(A_0 + v(s) J)P(s)$ yields $dP/dx = (Ct)\binom{0\;\; e^{u(x)}}{e^{-u(x)}\;\; 0}P$, hence $E_v(t) = D_u(Ct)$.

We next relate the high-frequency tail to the uniform-weight determinant and transfer stationarity from $u$ to the continuous velocity path $v$.

\begin{lemma}[Tail Reference and Transferred Stationarity]
\label{lem:tail-stationarity}
Put $F(y) := \arsinh y$, and define
\begin{align*}
    J_H(C) &\;:=\; \int\limits_H^\infty 2n F\!\left(\frac{Ct}{2n}\right)\frac{dt}{t^2},
    \qquad
    W \;:=\; J_H'(C) \;=\; \arsinh\!\left(\frac{2n}{CH}\right), \\
    K_n(h) &\;:=\; \int\limits_0^h \log\cosh t\,\frac{dt}{t^2} + J_h(1).
\end{align*}
Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $K_n(h) = X + O(h^{-1})$ and $h K_n'(h) = O(h^{-1})$.
    \item For any $C^1$ path $\tilde{v}$ with $|\tilde{v}| < 1$ and corresponding $\tilde{u}, \tilde{C} = C(\tilde{v})$, holding $H$ fixed,
    \[
        I_H(\tilde{v}) + J_H(\tilde{C}) \;=\; \tilde{C}\big(B_{\tilde{C} H}(\tilde{u}) + K_n(\tilde{C} H)\big).
    \]
    At the stationary path $v$ in equation~\eqref{eq:speed-reparam}, this equals $X R_{0,h}(1/X) + O(h^{-1})$, and setting $w(s) := -v(s)/\sqrt{1 - v(s)^2} = \nabla C(v)(s)$ gives the gradient identity
    \begin{equation}
        \nabla I_H(v) + W w \;=\; O(h^{-1})\,w.
        \label{eq:grad-IH-stationarity}
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), integration by parts gives $J_H'(C) = \int\limits_H^\infty \frac{2n}{\sqrt{(2n)^2 + (Ct)^2}}\frac{dt}{t} = \arsinh\frac{2n}{CH} = W$. Differentiating $K_n(h)$ gives $h K_n'(h) = \frac{\log\cosh h - 2n F(h/(2n))}{h} = \frac{h + O(1) - (h + O(h^3/n^2))}{h} = O(h^{-1})$ since $h = n^\eta \ll n^{1/3}$. For the value of $K_n(h)$, take uniform weights $p_i = q_i = 1/n$ in Lemma~\ref{lem:cauchy-binet}(a). With $\alpha := t/(2n)$, each matrix $B_i$ is symmetric with eigenvalues $e^{\pm 2F(\alpha)}$ and $(1,1)$-entry dominating $(2,2)$, giving
\[
    D_{\mathrm{unif}}(t) \;=\; \cosh(2n F(\alpha)) + \frac{\alpha}{\sqrt{1+\alpha^2}}\sinh(2n F(\alpha)).
\]
For $0 < t \le h$, $\log D_{\mathrm{unif}}(t) - \log\cosh t = O(t^3/n^2 + (t/n)\min(t, 1))$, while for $t > h$, $|\log D_{\mathrm{unif}}(t) - 2n F(\alpha)| \le \log 2$. Integrating against $dt/t^2$ yields $K_n(h) = \pi\mu_n + O(h^{-1}) = X + O(h^{-1})$ by Lemma~\ref{lem:nuclear-asymp}.

For~(b), substituting $\tau = \tilde{C} t$ into $I_H(\tilde{v}) + J_H(\tilde{C})$ gives
\begin{align*}
    I_H(\tilde{v}) + J_H(\tilde{C})
    &\;=\; \tilde{C}\int\limits_0^{\tilde{C} H}\log\frac{D_{\tilde{u}}(\tau)}{\cosh\tau}\,\frac{d\tau}{\tau^2}
    + \tilde{C}\left(\int\limits_0^{\tilde{C} H}\log\cosh\tau\,\frac{d\tau}{\tau^2} + J_{\tilde{C} H}(1)\right) \\
    &\;=\; \tilde{C}\big(B_{\tilde{C} H}(\tilde{u}) + K_n(\tilde{C} H)\big).
\end{align*}
At $v$ in equation~\eqref{eq:speed-reparam} ($\tilde{C} H = h$), this equals $C(B_h(u) + X + O(h^{-1})) = X R_{0,h}(1/X) + O(h^{-1})$. Varying $\tilde{v}$ smoothly around $v$ while holding $H$ fixed induces smooth variations in $\tilde{u}$ via $x(s) = \tilde{C}^{-1}\int\limits_0^s\sqrt{1-\tilde{v}^2}$ and $\tilde{u}(x(s)) = \artanh\tilde{v}(s)$. By stationarity equation~\eqref{eq:var-stat-eq} at $d = 0$, the variation of $\tilde{C}(B_h(\tilde{u}) + X)$ at fixed $h$ vanishes; the only surviving terms arise from the moving cutoff $\tilde{C} H$ and $K_n(h) - X$, giving
\[
    \delta\big(I_H(v) + J_H(C)\big) \;=\; \big(K_n(h) - X + h K_n'(h) + h\partial_h B_h(u)\big)\,\delta C \;=\; O(h^{-1})\,\delta C,
\]
since $h\partial_h B_h(u) = h^{-1}\log(D_u(h)/\cosh h) = O(h^{-1})$ by Lemma~\ref{lem:transfer-bounds}. Since $\delta C = \langle w, \delta v\rangle$ and smooth test directions are dense, this proves equation~\eqref{eq:grad-IH-stationarity}.
\end{proof}

We now complete the matching for $d = 0$ by proving an upper bound valid for all discrete weights $(p,q)$ (combining concavity of $I_H$ with a diagonal-conjugation tangent bound on $T_H$) and exhibiting explicit weights $(p,q)$ that match it up to $O(h^{-1})$.

\begin{proof}[Proof of Theorem~\ref{thm:variational-master}(b) for $d = 0$]
\emph{Step 1: Upper bound for all discrete weights $(p, q) \in \Delta_{n-1}^2$.}
Let $k \in \{\pm 1\}$ be the piecewise-constant shear path associated to $(p, q)$ in Lemma~\ref{lem:distortions-concave}, with $2n$ shear intervals of lengths $l_i$ and signs $\epsilon_i \in \{\pm 1\}$. On the $i$-th shear interval, let $w_i$ be the average of $w = -v/\sqrt{1-v^2}$ from Lemma~\ref{lem:tail-stationarity}(b) (taking the point value if $l_i = 0$), and set $b_i := \arsinh w_i$. Conjugate the $i$-th shear matrix (whose off-diagonal entry is $2 t l_i$) by $\diag(e^{b_i/2}, e^{-b_i/2})$; its off-diagonal entry becomes $2 t l_i e^{\epsilon_i b_i}$. Because a shear $\binom{1\;\; 2y}{0\;\; 1}$ ($y \ge 0$) has singular values $\sqrt{1 + y^2} \pm y = e^{\pm F(y)}$, the logarithm of the operator norm of the $i$-th conjugated shear is $F(t l_i e^{\epsilon_i b_i})$. Undoing the $2n$ conjugations across the product adds at most $\frac{1}{2}(|b_1| + |b_{2n}| + \sum_{i=2}^{2n}|b_i - b_{i-1}|) = O(1)$ to the log operator norm (since $\|w\|_\infty + \TV(w) = O(1)$ by equation~\eqref{eq:speed-reparam} and $\|u\|_E \le \rho_1$).

Setting $\alpha := t/(2n)$, since $F$ is concave on $[0,\infty)$, its tangent line at $C\alpha$ gives $F(t l_i e^{\epsilon_i b_i}) \le F(C\alpha) + F'(C\alpha)(t l_i e^{\epsilon_i b_i} - C\alpha)$. Summing over $i = 1, \dots, 2n$ and using $e^{\epsilon_i b_i} = \sqrt{1 + w_i^2} + \epsilon_i w_i$, convexity of $y \mapsto \sqrt{1 + y^2}$ (Jensen's inequality on each interval), and $\sqrt{1 + w^2} + v w = \sqrt{1 - v^2}$ (whose integral is $C$), we obtain
\begin{align*}
    \log E_k(t) &\;\le\; 2n F(C\alpha) + t F'(C\alpha)\left(\sum_{i=1}^{2n} l_i\big(\sqrt{1 + w_i^2} + \epsilon_i w_i\big) - C\right) + O(1) \\
    &\;\le\; 2n F(C\alpha) + t F'(C\alpha)\,\langle k - v, w \rangle + O(1).
\end{align*}
Integrating against $dt/t^2$ over $[H, \infty)$ yields $T_H(k) \le J_H(C) + W\langle k - v, w\rangle + O(1/H)$. Adding the concavity inequality $I_H(k) \le I_H(v) + \langle \nabla I_H(v), k - v\rangle$ from Lemma~\ref{lem:distortions-concave} and applying equation~\eqref{eq:grad-IH-stationarity} cancels the linear term in $k - v$ up to $O(h^{-1})$:
\begin{equation}
    I_H(k) + T_H(k) \;\le\; I_H(v) + J_H(C) + O(h^{-1}) \;=\; X R_{0,h}(1/X) + O(h^{-1}).
    \label{eq:d0-upper}
\end{equation}

\emph{Step 2: Explicit attaining weights.}
Partition $[0,1]$ into cells $I_i := [(i-1)/n, i/n]$ ($i \in [n]$) and define
\[
    p_i \;:=\; C\int\limits_{I_i} e^{u(x)}\,dx,
    \qquad
    q_i \;:=\; C\int\limits_{I_i} e^{-u(x)}\,dx.
\]
Since $u$ is antisymmetric about $1/2$, $\sum_i p_i = \sum_i q_i = C\langle \cosh u\rangle = 1$, so $p, q \in \Delta_{n-1}$. On each mapped cell $s(I_i)$ (of length $(p_i + q_i)/2 = O(1/n)$), the discrete shear path $k$ and the smooth velocity $v$ have the same integral $\int\limits_{s(I_i)} k = (p_i - q_i)/2 = C\int\limits_{I_i}\sinh u = \int\limits_{s(I_i)} v$, so $\|\int\limits_0^s (k - v)\|_\infty = O(1/n)$. Along the straight line of paths between $k$ and $v$, differentiating $Q(s)^\top J P(s) / E(t)$ in $s$ produces $O(t)$ (as $J A_0 - A_0 J = \diag(2, -2)$ and $P, Q \ge 0$). Integrating by parts in $s$ and along the segment yields $|I_H(k) - I_H(v)| = O(H/n) = O(n^{\eta - 1})$.

For the tail $t \ge H$, put $d_i := \frac{1}{2}\log(p_i/q_i)$ and $L_i := \diag(e^{d_i/2}, e^{-d_i/2})$, so that
\[
    B_i \;=\; L_i \begin{pmatrix} 1 + 4 y_i^2 & 2 y_i \\ 2 y_i & 1 \end{pmatrix} L_i^{-1},
    \qquad
    y_i \;:=\; \frac{t}{2}\sqrt{p_i q_i} \;\ge\; C\alpha
\]
by Cauchy--Schwarz ($\sqrt{p_i q_i} = C(\int\limits_{I_i} e^u)^{1/2}(\int\limits_{I_i} e^{-u})^{1/2} \ge C/n$). Because each $d_i$ lies between the extreme values of $u$ on $I_i$, $\sum_{i=2}^n |d_i - d_{i-1}| \le \TV(u) = O(1)$, and every transition $L_i^{-1} L_{i-1}$ dominates $e^{-|d_i - d_{i-1}|/2} I_2$ entrywise. Since all matrices in the product are entrywise nonnegative, replacing every $y_i$ by $C\alpha$ gives a lower bound up to a constant factor, and the uniform-product formula in Lemma~\ref{lem:tail-stationarity}(a) yields $\log E_k(t) \ge 2n F(C\alpha) - O(1)$. Integrating over $[H, \infty)$ gives $T_H(k) \ge J_H(C) - O(h^{-1})$. Combining this with equation~\eqref{eq:d0-upper} and Lemma~\ref{lem:tail-stationarity}(b) proves $\pi\gamma_2(\Mcount) = X R_{0,h}(1/X) + O(n^{-\eta})$.
\end{proof}

\subsection{Discrete-to-Continuous Matching for Fixed Row Weights (\texorpdfstring{$d = 1$}{d=1}, \texorpdfstring{$\gammaF$}{gammaF})}
\label{subsec:var-d1}

We now establish the second half of equation~\eqref{eq:var-master-match}: $\pi\gammaF(\Mcount) = X R_{1,h}(1/X) + O(n^{-\eta} + n^{\eta - 1/2})$. By Lemma~\ref{lem:dual}(a) (reversing $q$ so $\Mcount$ replaces $\Hcount[n]$), $\gammaF(\Mcount) = \max_{q \in \Delta_{n-1}} \frac{1}{\sqrt{n}}\|\Mcount D_q^{1/2}\|_*$. To treat discrete column weights $q$ and continuous column densities $\rho$ on $[0,1]$ on equal footing, associate to any Borel probability measure $\nu$ on $[0,1]$ the positive trace-class operator on $L^2[0,1]$ given by
\[
    K_\nu \;:=\; \int\limits_0^1 (v_y \otimes v_y)\,d\nu(y),
    \qquad
    v_y \;:=\; \one_{[y, 1]} \in L^2[0,1],
\]
and set $D_\nu(t) := \det(I + t^2 K_\nu)$ and $I_H(\nu) := \int\limits_0^H \log D_\nu(t)\frac{dt}{t^2}$. For the discrete grid measure $\nu_q := \sum_{i=1}^n q_i \delta_{(i-1)/n}$, the matrix of $K_{\nu_q}$ in the orthonormal step basis $\{\sqrt{n}\,\one_{[(i-1)/n, i/n]}\}_{i=1}^n$ is $\frac{1}{n}\Mcount D_q (\Mcount)^\top$, so Lemma~\ref{lem:dual}(b) gives $\pi\gammaF(\Mcount) = \max_{q \in \Delta_{n-1}} I_\infty(\nu_q)$.

Our next lemma shows how a positive continuous column density $\rho$ transforms into the same reciprocal transfer ODE equation~\eqref{eq:var-ode}, while isolating the relative-entropy penalty $C E(u)$ that distinguishes $\gammaF$ from $\gamma_2$.

\begin{lemma}[Reciprocal Reparameterization and the Exact Entropy Loss]
\label{lem:entropy-reparam}
Let $\rho$ be a positive continuous probability density on $[0,1]$, and put $C := \int\limits_0^1 \sqrt{\rho(y)}\,dy$, $dx := \frac{\sqrt{\rho(y)}}{C}\,dy$, $w(x) := -\frac{1}{2}\log\rho(y(x))$, and $u(x) := w(x) - \langle w \rangle \in E_0$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $D_\rho(t) = P_1(1)$ for the system $P'(y) = t\binom{0\;\; 1}{\rho(y)\;\; 0}P(y)$, $P(0) = e_1$; under the coordinate change $y \mapsto x$, we have $M(u) = 1/C$ and $D_\rho(t) = D_u(Ct)$. Conversely, every $u \in E_0$ arises from a unique density $\rho(y(x)) = e^{-2w(x)}$ with $w = u - \frac{1}{2}\log(\langle e^u\rangle / \langle e^{-u}\rangle)$ and $y'(x) = C e^{w(x)}$.
    \item Setting $j_H(s) := \sqrt{s}\big(1 + \log\frac{4n}{H\sqrt{s}}\big)$ and $J_H(\rho) := \int\limits_0^1 j_H(\rho(y))\,dy$, the exact tail loss relative to adjustable row weights is
    \begin{equation}
        j_H(C^2) - J_H(\rho) \;=\; \int\limits_0^1 \sqrt{\rho(y)}\log\!\left(\frac{\sqrt{\rho(y)}}{C}\right)dy \;=\; C\,E(u).
        \label{eq:exact-entropy-loss}
    \end{equation}
    Consequently, with $\widetilde{K}_n(h) := \int\limits_0^h \log\cosh t\frac{dt}{t^2} + 1 + \log(4n/h)$,
    \begin{equation}
        I_H(\rho) + J_H(\rho) \;=\; C\big(B_{CH}(u) + \widetilde{K}_n(CH) - E(u)\big).
        \label{eq:d1-combined-id}
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), approximate $\rho\,dy$ by the grid measure $\nu_q$ with $q_i = \int\limits_{(i-1)/n}^{i/n} \rho(y)\,dy$. By Lemma~\ref{lem:cauchy-binet}(a) with $p_i = 1/n$, cell~$i$ propagates by $\binom{1\;\; t/n}{0\;\; 1}\binom{1\;\; 0}{t q_i\;\; 1} = I + \frac{t}{n}\binom{0\;\; 1}{\rho((i-1)/n)\;\; 0} + o_t(1/n)$ (with error independent of $i$), so Euler approximation gives convergence of the shear products to $P'(y) = t\binom{0\;\; 1}{\rho(y)\;\; 0}P(y)$. Simultaneously, $D_{\nu_q}(t) \to D_\rho(t)$ because $y \mapsto v_y \otimes v_y$ is continuous in trace norm. Changing variables via $dy = C e^{w(x)}\,dx$ (since $\rho(y(x)) = e^{-2w(x)}$) transforms $P'(y) = t\binom{0\;\; 1}{e^{-2w}\;\; 0}P$ into $dP/dx = (Ct)\binom{0\;\; e^{w(x)}}{e^{-w(x)}\;\; 0}P$, so $D_\rho(t) = D_w(Ct) = D_u(Ct)$ by constant-shift invariance. Moreover, $\langle e^w \rangle = \int\limits_0^1 \frac{dy}{C} = \frac{1}{C}$ and $\langle e^{-w} \rangle = \int\limits_0^1 \frac{\rho(y)}{C}\,dy = \frac{1}{C}$; writing $w = u + c$ with $c = \langle w\rangle$ therefore gives $e^c \langle e^u\rangle = \frac{1}{C} = e^{-c}\langle e^{-u}\rangle$, forcing $c = -\frac{1}{2}\log(\langle e^u\rangle/\langle e^{-u}\rangle)$ and $M(u) = \sqrt{\langle e^u\rangle\langle e^{-u}\rangle} = \frac{1}{C}$.

For~(b), substituting $y \mapsto x$ ($dy = C e^w dx$, $\sqrt{\rho} = e^{-w}$, $\sqrt{\rho}\,dy = C\,dx$) yields
\begin{align*}
    \int\limits_0^1 \sqrt{\rho(y)}\log\!\left(\frac{\sqrt{\rho(y)}}{C}\right)dy
    &\;=\; C\int\limits_0^1 (-w(x) - \log C)\,dx
    \;=\; C(-\langle w\rangle + \log\langle e^w\rangle) \\
    &\;=\; C\big(\log\langle e^u\rangle - \langle u\rangle\big)
    \;=\; C\,E(u),
\end{align*}
using $\langle e^w\rangle = 1/C$ and shift invariance of $E$. Directly comparing $j_H(C^2) = C(1 + \log\frac{4n}{HC})$ against $J_H(\rho) = \int\limits_0^1 \sqrt{\rho}(1 + \log\frac{4n}{H\sqrt{\rho}})\,dy$ proves equation~\eqref{eq:exact-entropy-loss}. Finally, substituting $\tau = Ct$ in $I_H(\rho)$ and adding $J_H(\rho) = j_H(C^2) - C E(u) = C(1 + \log\frac{4n}{CH} - E(u))$ gives equation~\eqref{eq:d1-combined-id}.
\end{proof}

We can now finish the proof of Theorem~\ref{thm:variational-master}(b) for $d = 1$ by matching the stationary density $\rho$ against all discrete column weightings $q \in \Delta_{n-1}$.

\begin{proof}[Proof of Theorem~\ref{thm:variational-master}(b) for $d = 1$]
Fix $0 < \eta \le \eta_0 < 1/3$, set $h := n^\eta$, and let $u := u_{1,h}(1/X) \in E_0$ be the real $C^1$ stationary function from Theorem~\ref{thm:variational-master}(a), with associated density $\rho$, constant $C = 1/M(u)$, and $H := h/C$ from Lemma~\ref{lem:entropy-reparam}. Both $\rho$ and $C$ are bounded above and away from zero with $\TV(\log\rho) = O(1)$. Notice that replacing the integrated $\arsinh$ tail $J_h(1)$ in $K_n(h)$ by $1 + \log(4n/h)$ in $\widetilde{K}_n(h)$ changes both the value and scaled derivative by $O(h^2/n^2)$, so Lemma~\ref{lem:tail-stationarity}(a) gives $\widetilde{K}_n(h) = X + O(h^{-1})$ and $h\widetilde{K}_n'(h) = O(h^{-1})$.

Holding $H$ fixed during variations of $\rho$ over probability densities, equation~\eqref{eq:d1-combined-id} gives $I_H(\rho) + J_H(\rho) = X R_{1,h}(1/X) + O(h^{-1})$ and (by stationarity of $C(X + B_h - E)$ at fixed $h$)
\[
    \delta\big(I_H(\rho) + J_H(\rho)\big) \;=\; \big(\widetilde{K}_n(h) - X + h\widetilde{K}_n'(h) + h\partial_h B_h(u)\big)\,\delta C \;=\; O(h^{-1})\,\delta C.
\]
Now $I_H(\nu) = \int\limits_0^H \log\det(I + t^2 K_\nu)\frac{dt}{t^2}$ is concave in the measure $\nu$ (by concavity of $\log\det$ on the positive cone), with continuous first-variation density $g(y) := \int\limits_0^H \langle v_y, (I + t^2 K_\rho)^{-1} v_y\rangle\,dt$ (verified in finite dimensions and passed to the limit via $\|(I + t^2 K_\rho)^{-1}\|_{\op} \le 1$). Since $\delta C / \delta\rho = 1/(2\sqrt{\rho})$ is bounded, the stationarity bound above reads
\begin{equation}
    g(y) + j_H'(\rho(y)) \;=\; \mathrm{const} + O(h^{-1}) \qquad (\text{for all } y \in [0,1]).
    \label{eq:d1-stationarity}
\end{equation}

\emph{Step 1: Upper bound for every $q \in \Delta_{n-1}$.}
Write $y_i := (i-1)/n$, $s_i := \rho(y_i)$, and $F(v) := \arsinh v$. In the shear product for $D_{\nu_q}(t)$ (Lemma~\ref{lem:cauchy-binet}(a) with $p_i = 1/n$), conjugate the $i$-th pair $\binom{1\;\; t/n}{0\;\; 1}\binom{1\;\; 0}{t q_i\;\; 1}$ by $\diag(s_i^{1/4}, s_i^{-1/4})$, changing its off-diagonal entries to $t\sqrt{s_i}/n$ and $t q_i / \sqrt{s_i}$. Undoing the conjugations costs $O(1)$ in log operator norm since $\TV(\log\rho) = O(1)$. Applying the tangent bound to $F$ at $t\sqrt{s_i}/(2n)$ on the second shear and integrating against $dt/t^2$ over $[H, \infty)$ bounds the tail by
\[
    \int\limits_H^\infty \log D_{\nu_q}(t)\,\frac{dt}{t^2}
    \;\le\; \frac{1}{n}\sum_{i=1}^n \Big(\widehat{j}(s_i) + \widehat{j}'(s_i)(n q_i - s_i)\Big) + O(H^{-1}),
    \qquad
    \widehat{j}(s) \;:=\; \int\limits_H^\infty 2n F\!\left(\frac{t\sqrt{s}}{2n}\right)\frac{dt}{t^2}.
\]
Integration by parts gives $\widehat{j}(s) = \frac{2n}{H} F(\frac{H\sqrt{s}}{2n}) + \sqrt{s}\,F(\frac{2n}{H\sqrt{s}})$, so $\widehat{j} - j_H$ and $\widehat{j}' - j_H'$ are $O(H^2/n^2)$ on the range of $\rho$. By bounded variation of $\rho$, the Riemann sum for $j_H(\rho) - \rho j_H'(\rho)$ has error $O(X/n) = O(h^{-1})$, yielding
\[
    \int\limits_H^\infty \log D_{\nu_q}(t)\,\frac{dt}{t^2}
    \;\le\; J_H(\rho) + \int\limits_0^1 j_H'(\rho)\,d(\nu_q - \rho\,dy) + O(h^{-1}).
\]
Adding the supporting-plane inequality $I_H(\nu_q) \le I_H(\rho) + \int\limits_0^1 g\,d(\nu_q - \rho\,dy)$ cancels the integral up to $O(h^{-1})$ by equation~\eqref{eq:d1-stationarity}, giving $I_\infty(\nu_q) \le X R_{1,h}(1/X) + O(h^{-1})$ for all $q \in \Delta_{n-1}$.

\emph{Step 2: Attaining column weights.}
Set $q_i := \int\limits_{(i-1)/n}^{i/n} \rho(y)\,dy$. Moving mass from $[(i-1)/n, i/n]$ to its left endpoint $y_i$ perturbs $K_\rho$ in trace norm by at most $\max_{|y-x|\le 1/n}\|v_y \otimes v_y - v_x \otimes v_x\|_* \le 2/\sqrt{n}$. Since $t^{-2}\log\det(I + t^2 K)$ is $1$-Lipschitz in trace norm on the positive cone (as $\frac{d}{d\theta}\log\det(I + t^2(K + \theta\Delta)) = t^2\Tr((I + t^2 K_\theta)^{-1}\Delta) \le t^2\|\Delta\|_*$), integrating over $[0, H]$ gives $|I_H(\nu_q) - I_H(\rho)| \le 2H/\sqrt{n} = O(n^{\eta - 1/2})$.

For the tail $t \ge H$, repeat the conjugations using $s_i := n q_i$, producing the conjugated pairs
\[
    S_i \;=\; \begin{pmatrix} 1 + 4 v_i^2 & 2 v_i \\ 2 v_i & 1 \end{pmatrix},
    \qquad
    v_i \;:=\; \frac{t\sqrt{s_i}}{2n},
    \qquad
    a_i \;:=\; F(v_i).
\]
Intermediate diagonal transitions dominate positive multiples of $I_2$ entrywise whose product is bounded below independently of $t, n$ by $\TV(\log\rho) = O(1)$. Each $S_i$ has left eigenvector $w_i^\top := (1, e^{-a_i})$ with eigenvalue $e^{2a_i}$ and preserves the cone $\{x_1 \ge x_2 \ge 0\}$. Since $w_i^\top$ and $w_{i-1}^\top$ dominate each other entrywise up to $e^{-|a_i - a_{i-1}|}$ and $\sum_i |a_i - a_{i-1}| \le \frac{1}{2}\TV(\log\rho) = O(1)$, propagating $w_n^\top$ backward through $S_n \cdots S_1 e_1$ (noting $w_n^\top x \le 2 x_1$ on $x_1 \ge x_2 \ge 0$) gives $\log D_{\nu_q}(t) \ge 2\sum_{i=1}^n a_i - O(1)$. Integrating over $[H, \infty)$ yields a tail of at least $J_H(\rho) - O(h^{-1})$. Combining Steps~1 and~2 proves $\pi\gammaF(\Mcount) = X R_{1,h}(1/X) + O(n^{-\eta} + n^{\eta - 1/2})$.
\end{proof}

\section{Labeled Forests, the 1D Dirac Operator, and Explicit Coefficients (Proof of Theorem~\ref{thm:forest})}
\label{sec:forests}

With Theorem~\ref{thm:variational-master} reducing $\pi\gamma_2(\Mcount)$ to the $h \to \infty$ coefficients $a_r = \lim_{h\to\infty} [z^{r+1}] R_{0,h}(z)$, we now prove Theorem~\ref{thm:forest} in four steps: (i)~hyperbolic reparameterization and Lagrange inversion yield the labeled-forest expansion; (ii)~a gauge transformation turns the transfer ODE into a self-adjoint 1D Dirac operator whose resolvent produces the half-integer divided-difference vertex weights $V(\mathbf{j})$; (iii)~translation phase estimates prove vertex decay, absolute summability, and Fej\'er passage from finite dimensions; and (iv)~evaluating the first three orders via Gauss's hypergeometric formula gives $a_1, a_2, a_3$ explicitly.

\subsection{Hyperbolic Substitution, Labeled Trees, and Lagrange Inversion}
\label{subsec:forest-algebra}

At $d = 0$, the stationary function $u_{0,h}(z)$ is antisymmetric about $1/2$, so $M(u) = \int\limits_0^1 \cosh u(x)\,dx$. Make the hyperbolic change of variable
\[
    q \;:=\; 2\sinh\!\left(\frac{u}{2}\right),
    \qquad
    u \;=\; \mathcal{U}(q) \;:=\; 2\arsinh\!\left(\frac{q}{2}\right),
    \qquad
    \mathcal{B}_h(q) \;:=\; B_h(\mathcal{U}(q)).
\]
Because $\cosh u = 1 + 2\sinh^2(u/2) = 1 + \frac{1}{2} q^2$, the denominator $M(\mathcal{U}(q)) = 1 + \frac{1}{2}\langle q, q\rangle$ becomes quadratic. The next proposition shows how this turns the stationary quotient into a labeled-forest generating function in any finite-dimensional orthonormal coordinate system.

\begin{proposition}[Finite-Dimensional Tree and Forest Expansion]
\label{prop:tree-forest-algebra}
Let $\mathcal{B} : \R^M \to \R$ be analytic near $0$ with $\mathcal{B}(0) = 0$, and let $R(z)$ be the stationary value near $q = 0$ of $(1 + z\mathcal{B}(q)) / (1 + \frac{1}{2}\|q\|_2^2)$. Put $s := z / R(z)$ and $T(s) := s\mathcal{B}(q) - \frac{1}{2}\|q\|_2^2$. For any graph $G$ with no isolated vertices, define its tensor contraction $W_{\mathcal{B}}(G)$ by placing the $d$-tensor $D^d \mathcal{B}(0)$ at every vertex of degree $d$, assigning a coordinate index in $[M]$ to each edge, and summing the product of tensor entries over all edge labelings. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $q = s\nabla\mathcal{B}(q)$, $1/R = 1 - T(s)$, $s = z(1 - T(s))$, and as a formal power series in $s$,
    \begin{equation}
        T(s) \;=\; \sum_{m \ge 2} \frac{s^m}{m!}\sum_{\substack{\tau \text{ labeled tree}\\\text{on } [m]}} W_{\mathcal{B}}(\tau).
        \label{eq:tree-egf}
    \end{equation}
    \item For every integer $r \ge 1$,
    \begin{equation}
        [z^{r+1}] R(z) \;=\; \frac{1}{(r+1)!}\sum_{F \in \Forest_{r+1}} \frac{(-1)^{c(F)-1}(r-1)!}{(r - c(F))!}\,W_{\mathcal{B}}(F),
        \label{eq:forest-finite}
    \end{equation}
    where $W_{\mathcal{B}}(F) := \prod_{\tau \in \mathrm{comp}(F)} W_{\mathcal{B}}(\tau)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Differentiating $(1 + z\mathcal{B}(q))/(1 + \frac{1}{2}\|q\|_2^2) = R$ with respect to $q$ gives $z\nabla\mathcal{B}(q) = R q$, i.e., $q = s\nabla\mathcal{B}(q)$ with $s = z/R$. Dividing $1 + z\mathcal{B}(q) = R(1 + \frac{1}{2}\|q\|_2^2)$ by $R$ gives $1/R + s\mathcal{B}(q) = 1 + \frac{1}{2}\|q\|_2^2$, so $1/R = 1 - T(s)$ and $s = z/R = z(1 - T(s))$. Differentiating $T(s)$ in $s$ yields $T'(s) = \mathcal{B}(q) + \langle s\nabla\mathcal{B}(q) - q, \partial_s q\rangle = \mathcal{B}(q)$, with $T(0) = 0$.

Expanding $q = s\nabla\mathcal{B}(q)$ via the multivariate Taylor series of $\nabla\mathcal{B}$ at $0$ shows that each coordinate of $q(s)$ is the exponential generating function of rooted labeled trees with one free coordinate index at the root: the factor $1/l!$ in the $l$-th derivative term removes the ordering of the $l$ subtrees, while multiplying exponential generating functions distributes vertex labels across subtrees. Substituting $q(s)$ into $\mathcal{B}(q)$ therefore generates trees on $m \ge 2$ vertices with one distinguished unlabeled vertex, which is the $s$-derivative of equation~\eqref{eq:tree-egf}. Since $T'(s) = \mathcal{B}(q)$ and $T(0) = 0$, integrating in $s$ proves equation~\eqref{eq:tree-egf}.

Finally, since $R/z = 1/s$ and $z = s/(1 - T(s))$, the Laurent form of Lagrange inversion gives, for every $r \ge 1$,
\[
    [z^{r+1}] R \;=\; [z^r]\frac{1}{s} \;=\; \frac{1}{2\pi i}\oint \frac{1}{s}\,\frac{dz}{z^{r+1}}
    \;=\; -\frac{1}{r}\cdot\frac{1}{2\pi i}\oint \frac{ds}{s^2 z^r}
    \;=\; -\frac{1}{r}[y^{r+1}]\big(1 - T(y)\big)^r.
\]
Expanding $(1 - T(y))^r = \sum_{c=0}^r (-1)^c\binom{r}{c} T(y)^c$, the term with $c \ge 1$ copies of $T(y)$ generates ordered $c$-tuples of labeled trees whose vertex sets partition $[r+1]$ into $c$ components of sizes at least $2$; hence each forest $F \in \Forest_{r+1}$ with $c(F) = c$ is counted $c!$ times, divided by $(r+1)!$. Multiplying by $-\frac{1}{r}(-1)^c\binom{r}{c} c! = (-1)^{c-1}(r-1)!/(r-c)!$ proves equation~\eqref{eq:forest-finite}.
\end{proof}

\subsection{From the Transfer Equation to a 1D Dirac Operator and Half-Integer Divided Differences}
\label{subsec:dirac-operator}

On the antisymmetric subspace of $L^2[0,1]$, an orthogonal basis consists of the odd cosines $e_j(x) := \cos(j\pi x)$ for $j \in \Odd = \{1, 3, 5, \dots\}$, each having squared $L^2$-norm $\langle e_j, e_j\rangle = \frac{1}{2}$ (so orthonormal basis vectors are $\sqrt{2}\,e_j$, contributing the factor $2^{|E(F)|}$ in equation~\eqref{eq:intro-ar-forest}). For $\mathbf{j} = (j_1, \dots, j_d) \in \Odd^d$, define the finite-cutoff vertex weight
\[
    V_h(\mathbf{j}) \;:=\; D^d \mathcal{B}_h(0)[e_{j_1}, \dots, e_{j_d}].
\]
To identify $\lim_{h\to\infty} V_h(\mathbf{j})$ with the arithmetic divided-difference formula $V(\mathbf{j})$ in equation~\eqref{eq:intro-Vj}, we transform the transfer ODE equation~\eqref{eq:var-ode} at $t = i\pi\lambda$ into the eigenvalue problem for the self-adjoint 1D Dirac operator on $H^1([0,1]; \C^2)$:
\begin{equation}
    L_u \;:=\; \frac{1}{\pi}\begin{pmatrix} 0 & -\partial_x - u'/2 \\ \partial_x - u'/2 & 0 \end{pmatrix},
    \qquad
    y_1(0) \;=\; y_2(1) \;=\; 0.
    \label{eq:dirac-Lu}
\end{equation}
At $u = 0$, the vector functions $\varphi_k(x) := (\sin(\pi k x), \cos(\pi k x))^\top$ for $k \in \Lambda = \Z + \frac{1}{2}$ form an orthonormal eigenbasis of $L_0$ with simple eigenvalues $\lambda_k(0) = k$ (completeness follows from the standard half-integer sine and cosine bases on $[0,1]$). For smooth real $u$, the perturbation $L_u - L_0$ is bounded and symmetric, and conjugation by $\diag(1, -1)$ maps $L_u$ to $-L_u$, so the spectrum of $L_u$ is symmetric about $0$.

The next proposition identifies $B_\infty(u)$ as the inverse spectral trace of $L_u$ and expands its derivatives into the half-integer divided-difference formula equation~\eqref{eq:intro-Vj}.

\begin{proposition}[Inverse Spectral Trace and Half-Integer Vertex Formula]
\label{prop:dirac-vertex}
For every smooth real $u$ on $[0,1]$ with $\|u'\|_\infty$ sufficiently small:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item The zeros of $D_u(t)$ are simple and equal $i\pi\lambda_k(u)$ for the eigenvalues $\lambda_k(u)$ of $L_u$ ($k \in \Lambda$), and
    \begin{equation}
        B_\infty(u) \;:=\; \lim_{h\to\infty} B_h(u) \;=\; \frac{1}{2}\sum_{k \in \Lambda} \big(\phi(\lambda_k(u)) - \phi(k)\big),
        \qquad
        \phi(x) \;:=\; \frac{1}{|x|}.
        \label{eq:dirac-Binf}
    \end{equation}
    \item For every $d \ge 1$ and $\mathbf{j} = (j_1, \dots, j_d) \in \Odd^d$, the sum defining $V(\mathbf{j})$ in equation~\eqref{eq:intro-Vj} converges absolutely, and $\lim_{h\to\infty} V_h(\mathbf{j}) = V(\mathbf{j})$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), substituting $t = i\pi\lambda$ and $y := (-i e^{u/2} P_2, e^{-u/2} P_1)^\top$ converts equation~\eqref{eq:var-ode} directly into $L_u y = \lambda y$ with $y_1(0) = 0$, while $D_u(i\pi\lambda) = P_1(1) = e^{u(1)/2} y_2(1)$. Thus $D_u(i\pi\lambda) = 0$ if and only if $\lambda$ is an eigenvalue of $L_u$. For a real solution with $y_1(0) = 0$ and fixed nonzero $y_2(0)$, differentiating the Wronskian gives $\partial_x \det(y, \partial_\lambda y) = -\pi\|y\|_2^2 < 0$, so $\partial_\lambda y_2(1) \neq 0$ at every eigenvalue; hence all zeros of $D_u$ are simple. Because $D_u$ is even, entire of exponential type, and satisfies $D_u(0) = 1$, its paired Hadamard product is
\begin{equation}
    D_u(t) \;=\; \prod_{\lambda_k(u) > 0} \left(1 + \frac{t^2}{\pi^2 \lambda_k(u)^2}\right).
    \label{eq:dirac-hadamard}
\end{equation}
Label eigenvalues by continuation from $k \in \Lambda$ at $u = 0$. For small $\|u'\|_\infty$, the shifts $|\lambda_k(u) - k|$ are bounded independently of $k$, so integrating each paired log-difference against $dt/t^2$ yields $\big|\lambda_k(u)^{-1} - k^{-1}\big| = O((1 + |k|)^{-2})$, which is summable over $k \in \Lambda$. Integrating term by term proves equation~\eqref{eq:dirac-Binf}, and Lemma~\ref{lem:transfer-bounds} gives local uniform convergence $B_h \to B_\infty$ on small complex parameter disks.

For~(b), take $q = \sum_{i=1}^d z_i e_{j_i}$ and $u = \mathcal{U}(q)$. In the eigenbasis $\{\varphi_k\}_{k\in\Lambda}$, integration by parts (using $\sin(\pi(a+b)x) = 0$ at $x = 0, 1$ since $a + b \in \Z$) gives the perturbation matrix entries
\begin{equation}
    (L_u - L_0)_{a,b} \;=\; -\frac{1}{2\pi}\int\limits_0^1 u'(x)\sin(\pi(a+b)x)\,dx
    \;=\; \frac{a + b}{2}\int\limits_0^1 u(x)\cos(\pi(a+b)x)\,dx.
    \label{eq:dirac-pert-matrix}
\end{equation}
Expand $u = \mathcal{U}(q) = 2\arsinh(q/2)$ at $0$: its even derivatives vanish, while $\mathcal{U}^{(2m+1)}(0) = (-1)^m ((2m-1)!!)^2 / 4^m$. By the cosine product identity $\prod_{i\in B}\cos(j_i\pi x) = 2^{-|B|}\sum_{\epsilon\in\{\pm 1\}^B} \cos(\pi x\sum_{i\in B}\epsilon_i j_i)$ and $\int\limits_0^1 \cos(r\pi x)\cos(s\pi x)\,dx = \frac{1}{2}\delta_{|r|,|s|}$ (for $s \neq 0$; note that $a+b \neq 0$ when $s = a+b$ is odd), the coefficient of $\prod_{i\in B} z_i$ in $(L_u - L_0)_{a,b}$ for any odd-sized block $B \subseteq [d]$ is exactly $C_B(a+b)$ from equation~\eqref{eq:intro-CB}.

Now restrict first to the finite mode truncation $|k| \le N$. On a small complex polydisk independent of $N$, $\|L_u - L_0\|_{\op} < 1/4$, so circles of radius $1/3$ centered at each $k \in \Lambda$ isolate one eigenvalue each by the convergent resolvent expansion (valid both on the finite section and for the full operator). Using $\phi(\xi) = \sgn(k)/\xi$ on the disk about $k$, each trace-difference summand in equation~\eqref{eq:dirac-Binf} is holomorphic in $(z_1, \dots, z_d)$ and bounded by $C/(1+|k|)^2$. Expanding the resolvent of $L_0 + (L_u - L_0)$ in the contour integral for $\Tr\phi(L_u)$ yields cyclic products with $l$ perturbations and denominator $(\xi - k_1)^2 \prod_{i=2}^l (\xi - k_i)$ under the contour integral, whose residues are $\Delta(k_1, \dots, k_l, k_1)$. Extracting the coefficient of $z_1\cdots z_d$ distributes $[d]$ over all ordered partitions $(B_1, \dots, B_l)$ into odd-sized blocks, yielding equation~\eqref{eq:intro-Vj} (with factor $1/2$ from equation~\eqref{eq:dirac-Binf}). Because at fixed degree and fixed $k$ every walk step $a+b$ is bounded by $\sum_i j_i$, the eigenvalue coefficients stabilize in finite sections; by Cauchy's estimate and the summable bound $C/(1+|k|)^2$, the finite-section sum converges to the full operator coefficient. Moreover, for fixed step values $s_i = k_i + k_{i+1}$ and large $|k_1|$, all $k_i$ lie within bounded distance of $k_1$ or $-k_1$, so integrating around circles of radius $|k_1|/2$ around $\pm k_1$ yields $\Delta = O(|k_1|^{-l-1})$, proving absolute convergence of equation~\eqref{eq:intro-Vj} and $\lim_{h\to\infty} V_h(\mathbf{j}) = V(\mathbf{j})$.
\end{proof}

Before proving absolute summability of the outer forest sums over $\Odd^{E(F)}$, we record the explicit residue formula for $\Delta(x_0, \dots, x_l)$ covering coincident arguments (such as the repeated $k_1$ in equation~\eqref{eq:intro-Vj}).

\begin{proposition}[Residue Formula for Divided Differences]
\label{prop:divdiff-residue}
For any nonzero real numbers $x_0, \dots, x_l$, let $m_b$ denote the multiplicity of each distinct value $b$ among $\{x_0, \dots, x_l\}$. Then
\[
    \Delta(x_0, \dots, x_l) \;=\; \sum_{b} \sgn(b)\,[z^{m_b - 1}]\frac{1}{(b + z)\prod_{a \neq b} (b + z - a)^{m_a}}.
\]
In particular, $\Delta$ takes rational values on rational inputs; in equation~\eqref{eq:intro-Vj}, odd degree $d$ produces only finitely many nonzero summands, while even degree $d$ reduces to finite sums and absolutely convergent one-dimensional rational sums.
\end{proposition}

\begin{proof}
Integrating $\frac{\phi(\xi)}{\prod_{i=0}^l (\xi - x_i)}$ around small positively oriented circles encircling each distinct pole $b$ (with $\phi(\xi) = \sgn(b)/\xi$ on the disk about $b$) produces the residue $[z^{m_b-1}]\frac{\sgn(b)}{(b+z)\prod_{a\neq b}(b+z-a)^{m_a}}$ at $\xi = b + z$. When all $x_i$ are distinct, this matches equation~\eqref{eq:intro-divdiff}, and by continuity it extends to all multiplicities. In equation~\eqref{eq:intro-Vj}, each $s_i = k_i + k_{i+1}$ lies in a finite set of signed sums of $\mathbf{j}$, so $k_{i+1} = s_i - k_i$ alternates between $k_1$ and $-k_1$ up to integer shifts. For odd $l$ (in particular always when $d$ is odd), the closing condition $k_{l+1} = k_1$ determines $k_1$ uniquely; for even $l$, it requires $\sum_{i=1}^l (-1)^i s_i = 0$, leaving a single free half-integer $k_1 \in \Lambda$ whose tails are rational in $k_1$ of order $O(|k_1|^{-l-1})$.
\end{proof}

\subsection{Uniform Vertex Decay, Absolute Summability, and Fej\'er Passage}
\label{subsec:forest-convergence}

To sum the vertex weights over all odd edge labelings $\mathbf{j} \in \Odd^{E(F)}$ and pass from the finite-dimensional formula equation~\eqref{eq:forest-finite} to the infinite-dimensional stationary problem on $E_0$, we need a sharp decay bound on $V_h(\mathbf{j})$ uniform in $h \ge 2$. The next lemma obtains this bound via a translation-phase trick on $D_u(t)$ and proves uniform absolute summability for every forest $F \in \Forest_m$.

\begin{lemma}[Uniform Vertex Decay and Forest Absolute Summability]
\label{lem:forest-summable}
The finite-cutoff and limiting vertex weights satisfy the following bounds:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item For every $d \ge 1$, there exists a constant $C_d$ such that for all $h \ge 2$ and $\mathbf{j} = (j_1, \dots, j_d) \in \Odd^d$, writing $J := \max_i j_i$,
    \begin{equation}
        |V_h(\mathbf{j})| \;\le\; C_d \log(2 + J)\sum_{\epsilon_1, \dots, \epsilon_d = \pm 1} \frac{1}{1 + \big|\sum_{i=1}^d \epsilon_i j_i\big|}.
        \label{eq:vertex-decay}
    \end{equation}
    The same bound holds for $V(\mathbf{j})$ by taking $h \to \infty$.
    \item For every forest $F \in \Forest_m$, the sum $\sum_{\mathbf{j} \in \Odd^{E(F)}} \prod_{v \in F} |V_h(\mathbf{j}_v)|$ is bounded independently of $h \ge 2$, and the forest weight $W(F)$ in equation~\eqref{eq:intro-ar-forest} converges absolutely with
    \[
        W(F) \;=\; \lim_{h\to\infty} 2^{|E(F)|}\sum_{\mathbf{j} \in \Odd^{E(F)}} \prod_{v\in F} V_h(\mathbf{j}_v).
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), expand each cosine $e_{j_i}(x) = \frac{1}{2}(e^{i\pi j_i x} + e^{-i\pi j_i x})$. Fix a sign choice $\epsilon \in \{\pm 1\}^d$, set $q(x) := \sum_{i=1}^d z_i e^{i\pi\epsilon_i j_i x}$ and $u := \mathcal{U}(q)$, and let $q_\delta(x) := q(x + \delta)$ be its translate by $\delta$. Translating $x$ by $\delta$ multiplies the coefficient of $z_1\cdots z_d$ in $\log D_u(t)$ by $e^{i\pi\delta\sum_i \epsilon_i j_i}$. Differentiating $\log(e_1^\top U_t(1+\delta, \delta) e_1)$ at $\delta = 0$ moves only the two endpoints of the propagator, yielding
\[
    \partial_\delta\big|_{\delta = 0}\log D_{u_\delta}(t)
    \;=\; t\left(e^{u(1)}\frac{P_2(1)}{P_1(1)} - e^{-u(0)}\frac{Q_2(0)}{Q_1(0)}\right).
\]
In Lemma~\ref{lem:transfer-bounds}, the ratio bounds for $\rho, \sigma$ (and hence for $P_2/P_1 = (1-\rho)/(1+\rho)$ and $Q_2/Q_1 = (1-\sigma)/(1+\sigma)$) require only small $\|u\|_\infty$; thus on a polydisk $|z_i| \le c_d$ of fixed radius, the right-hand side is $O(t)$ for $t \ge 1$ and $O(t^2)$ for $t \le 1$, and the same holds for $\log D_u(t)$ itself. By Cauchy's estimate on this polydisk, the $z_1\cdots z_d$ coefficient of $\log D_u(t)$ is $O_d\big(\min(t, t^2)/(1 + |\sum_i \epsilon_i j_i|)\big)$. Integrating against $dt/t^2$ from $0$ to $\min(h, (1 + J)^{d+1})$ gives $O_d\big(\log(2+J)/(1 + |\sum_i \epsilon_i j_i|)\big)$. For any remaining tail $t \in [(1+J)^{d+1}, h]$, restrict to the smaller polydisk $|z_i| \le c_d/(1 + J)$, on which $\|u\|_E$ is small so Lemma~\ref{lem:transfer-bounds} gives $\log D_u(t) - t = O(1)$; Cauchy's estimate loses $(1+J)^d$ while integrating $dt/t^2$ over $[(1+J)^{d+1}, h]$ gains $(1+J)^{-d-1}$, contributing $O_d((1+J)^{-1})$. Summing over $\epsilon \in \{\pm 1\}^d$ proves equation~\eqref{eq:vertex-decay}.

For~(b), define $w_a(k) := \frac{\log^a(2 + |k|)}{1 + |k|}$ on $\Z$ for integers $a \ge 0$. We claim the convolution inequality
\[
    \sum_{l \in \Z} w_a(l)\,w_b(k - l) \;\le\; C_{a,b}\,w_{a+b+1}(k) \qquad (\forall k \in \Z).
\]
Indeed, split the sum into $|l| \le |k|/2$ (where $w_b(k-l) \lesssim w_b(k)$ and $\sum_{|l|\le |k|/2} w_a(l) \lesssim \log^{a+1}(2+|k|)$), $|k - l| \le |k|/2$ (symmetric), $|l| \le 2|k|$ outside those regions (where both denominators are comparable to $1+|k|$ and the sum has $O(1+|k|)$ terms), and $|l| > 2|k|$ (where the summand is $\lesssim \log^{a+b}(2+|l|)/(1+|l|)^2$, whose tail is $\lesssim \log^{a+b}(2+|k|)/(1+|k|)$). Now take any tree component of $F$ and root it at an arbitrary vertex. In equation~\eqref{eq:vertex-decay}, bound $\log(2+J) \le \prod_{e\ni v} \log(2 + j_e)$. Each leaf $v$ contributes a bound $C w_a(j_e)$ on its parent edge. Moving upward toward the root, at every internal vertex we extend the signed labels $\epsilon_i j_i$ to all integers and apply the convolution inequality repeatedly over its child edges, obtaining again a $C w_{b}$ bound on its edge to its parent. At the root we evaluate a finite convolution at $0$, which is finite. Taking the product over components proves uniform absolute summability, and dominated convergence yields $W(F) = \lim_{h\to\infty} 2^{|E(F)|}\sum_{\mathbf{j}\in\Odd^{E(F)}}\prod_{v\in F} V_h(\mathbf{j}_v)$.
\end{proof}

We now pass from the finite-dimensional forest formula equation~\eqref{eq:forest-finite} to $a_r = \lim_{h\to\infty}[z^{r+1}]R_{0,h}(z)$ via cosine Fej\'er means, completing the proof of the forest identity equation~\eqref{eq:intro-ar-forest}.

\begin{proof}[Proof of Theorem~\ref{thm:forest} (Forest Formula)]
Fix $h \ge 2$ and let $\Pi_N$ denote the cosine Fej\'er mean operator on continuous antisymmetric functions on $[0,1]$, with weights $\omega_j := (1 - j/(N+1))_+$. By even extension to the circle, $\|\Pi_N\|_{\infty \to \infty} \le 1$ and $\Pi_N \to I$ strongly on continuous antisymmetric functions. Parameterize the finite-dimensional subspace by $q(x) = \sum_{j \in \Odd,\, j \le N} \sqrt{2\omega_j}\,y_j \cos(j\pi x)$ and apply Proposition~\ref{prop:tree-forest-algebra} to $\mathcal{B}_h(q(y))$ with the ordinary Euclidean quadratic term $\frac{1}{2}\|y\|_2^2$. Viewed in $q$, the stationary equation reads $q = s\Pi_N\nabla\mathcal{B}_h(q)$ with $T_N(s) = s\mathcal{B}_h(q) - \frac{s}{2}\langle q, \nabla\mathcal{B}_h(q)\rangle$. Because at fixed $h$ the map $q \mapsto \nabla\mathcal{B}_h(q)$ is analytic in the sup norm on a small ball of continuous antisymmetric functions (by equation~\eqref{eq:var-ode} on $[0,1]$) and preserves antisymmetry, induction on each fixed power of $s$ gives uniform convergence of the coefficients of $q_N(s)$ to those of $q(s) = s\nabla\mathcal{B}_h(q(s))$, and hence $[z^{r+1}]R_{0,h}^{(N)}(z) \to [z^{r+1}]R_{0,h}(z)$ as $N \to \infty$.

In the finite-dimensional forest contraction equation~\eqref{eq:forest-finite}, every edge labeled $j \in \Odd$ contributes $2\omega_j$ through its two ends and every vertex contributes $V_h(\mathbf{j}_v)$. By Lemma~\ref{lem:forest-summable}(b), dominated convergence allows sending first $N \to \infty$ (where $\omega_j \to 1$) and then $h \to \infty$ (where $V_h \to V$), proving equation~\eqref{eq:intro-ar-forest}. Combining this with Theorem~\ref{thm:variational-master} establishes equation~\eqref{eq:intro-all-orders}.
\end{proof}

\subsection{Reading the Forest Formula and Exact First Three Orders}
\label{subsec:forest-first-three}

We conclude the proof of Theorem~\ref{thm:forest} by evaluating vertices of degree~$1$ and~$2$ (which gives the universal path contribution $S_{r-1}$ at every order) and computing $a_1, a_2, a_3$ explicitly via Gauss's hypergeometric formula.

\begin{proposition}[Degree-$1$ and Degree-$2$ Vertices and Path Contribution]
\label{prop:deg12-paths}
For all $j, k \in \Odd$,
\begin{equation}
    V(j) \;=\; -\frac{1}{j},
    \qquad
    V(j, k) \;=\; \frac{\one[j = k]}{2}\big(H_{(j-1)/2} + \log 4\big).
    \label{eq:V1-V2}
\end{equation}
Consequently, for every $r \ge 1$, every labeled path on $r+1$ vertices has weight $W(\text{path}) = 2 S_{r-1}$, and the $(r+1)!/2$ labeled paths in $\Forest_{r+1}$ contribute exactly $S_{r-1} = \sum_{m=0}^\infty \frac{(H_m + \log 4)^{r-1}}{(2m+1)^2}$ to $a_r$.
\end{proposition}

\begin{proof}
For $d = 1$, the only odd partition is $B_1 = \{1\}$, $C_{\{1\}}(s) = \frac{s}{4}(\one[s=j] + \one[s=-j])$, and $2k_1 = s = \pm j$ fixes $k_1 = \pm j/2 \in \Lambda$. Since $\Delta(k_1, k_1) = \frac{d}{dx}(1/|x|)\big|_{x=k_1} = -\sgn(k_1)/k_1^2$, equation~\eqref{eq:intro-Vj} gives
\[
    V(j) \;=\; \frac{1}{2}\left(\frac{-1}{(j/2)^2}\cdot\frac{j}{4} + \frac{+1}{(-j/2)^2}\cdot\frac{-j}{4}\right) \;=\; -\frac{1}{j}.
\]

For $d = 2$, since $\mathcal{U}'(0) = 1$ and $\mathcal{U}''(0) = 0$, $V(j, k)$ equals $\lim_{h\to\infty} D^2 B_h(0)[e_j, e_k]$. By Lemma~\ref{lem:distortions-concave} (since $A''(0) = A(0)$ supplies the local diagonal term $\frac{\tanh t}{t} I$ while $A'(0) = J$ supplies the negative Hessian kernel equation~\eqref{eq:hessian-kernel} at $u = 0$), the integrand of $D^2 B_h(0)$ at $0 \le x \le y \le 1$ is
\[
    \frac{\tanh t}{t}\,\delta(x - y) - \frac{\cosh(2tx)\cosh(2t(1-y))}{\cosh^2 t}.
\]
The second kernel satisfies Neumann boundary conditions at $x = 0, 1$ and has first-derivative jump $-4t\tanh t$ at $x = y$, so it is the Green's kernel of $(-\partial_x^2 + 4t^2)^{-1}$ multiplied by $4t\tanh t$. On the eigenfunction $e_j(x) = \cos(j\pi x)$ (with $-\partial_x^2 e_j = \pi^2 j^2 e_j$), the combined multiplier is $\frac{\tanh t}{t}\big(1 - \frac{4t^2}{4t^2 + \pi^2 j^2}\big) = \frac{\tanh t}{t}\cdot\frac{\pi^2 j^2}{4t^2 + \pi^2 j^2}$. Using the partial-fraction expansion $\frac{\tanh t}{t} = 2\sum_{m \in \Odd}(t^2 + \pi^2 m^2/4)^{-1}$ and integrating over $t \in (0, \infty)$ yields
\[
    \int\limits_0^\infty \frac{\tanh t}{t}\,\frac{\pi^2 j^2}{4t^2 + \pi^2 j^2}\,dt
    \;=\; \sum_{m \in \Odd} \frac{2j}{m(m + j)}
    \;=\; 2\sum_{m \in \Odd}\left(\frac{1}{m} - \frac{1}{m + j}\right)
    \;=\; H_{(j-1)/2} + \log 4,
\]
where the last equality follows by comparing odd-index partial harmonic sums with $\log 4 = 2\sum_{r\ge 1}(\frac{1}{2r-1} - \frac{1}{2r})$. Multiplying by $\langle e_j, e_k\rangle = \frac{1}{2}\one[j=k]$ proves equation~\eqref{eq:V1-V2}.

Now let $P \in \Forest_{r+1}$ be any labeled path on $r+1$ vertices ($r$ edges, $2$ leaves, $r-1$ internal vertices of degree~$2$, $c(P) = 1$). Because $V(j, k)$ vanishes unless $j = k$, all $r$ edges of $P$ must carry the same odd label $j = 2m + 1 \in \Odd$. Thus
\[
    W(P) \;=\; 2^r \sum_{m=0}^\infty \left(-\frac{1}{2m+1}\right)^2 \left(\frac{H_m + \log 4}{2}\right)^{r-1}
    \;=\; 2 S_{r-1}.
\]
There are $(r+1)!/2$ labeled paths on $[r+1]$, each carrying prefactor $\frac{1}{(r+1)!}\cdot\frac{(-1)^0(r-1)!}{(r-1)!} = \frac{1}{(r+1)!}$ in equation~\eqref{eq:intro-ar-forest}, so together they contribute $\frac{(r+1)!}{2}\cdot\frac{2 S_{r-1}}{(r+1)!} = S_{r-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forest}(b)]
For $r = 1$, $\Forest_2$ consists solely of the single edge ($1$ path), so $a_1 = S_0 = \sum_{m=0}^\infty (2m+1)^{-2} = \frac{\pi^2}{8}$. For $r = 2$, $\Forest_3$ consists solely of the $3$ labeled paths on $[3]$, so $a_2 = S_1$. For $r = 3$, $\Forest_4$ consists of $12$ labeled paths ($c = 1$, contributing $S_2$), $4$ four-vertex stars ($c = 1$, each with weight $W_\star := -8\sum_{i,j,k\in\Odd} \frac{V(i,j,k)}{ijk}$), and $3$ matchings of two disjoint edges ($c = 2$, each with weight $(2 S_0)^2 = 4 S_0^2$ and prefactor $\frac{(-1)^1\cdot 2!}{24\cdot 1!} = -\frac{1}{12}$). Thus
\[
    a_3 \;=\; S_2 + \frac{4}{24} W_\star - \frac{3}{12}(4 S_0^2) \;=\; S_2 + \frac{W_\star}{6} - S_0^2.
\]

To evaluate both $S_1$ and $W_\star$ in closed form, set $f(x) := \log\tan(\frac{\pi x}{2}) = -2\sum_{j\in\Odd} \frac{\cos(j\pi x)}{j}$. By Proposition~\ref{prop:deg12-paths}, $f = \sum_{j\in\Odd} 2V(j) e_j$ (multiplying each leaf weight $V(j) = -1/j$ by the edge factor $2$), so $S_1 = \frac{1}{2} D^2\mathcal{B}_\infty(0)[f, f]$ and $W_\star = D^3\mathcal{B}_\infty(0)[f, f, f]$. Since $\mathcal{U}(b f) = b f - \frac{1}{24} b^3 f^3 + O(b^5)$ (as $\mathcal{U}'''(0) = -1/4$), differentiating $\mathcal{B}_h(b f) = B_h(\mathcal{U}(bf))$ at $b = 0$ gives
\begin{equation}
    S_1 \;=\; \lim_{h\to\infty} [b^2] B_h(b f),
    \qquad
    W_\star \;=\; \lim_{h\to\infty} \left(6[b^3] B_h(b f) - \frac{1}{4} B_h'(0)[f^3]\right).
    \label{eq:S1-Wstar-bf}
\end{equation}
The formulas hold first for finite cosine means of $f$, and pass to $f$ by continuity of variations through order~$3$ on $L^3$ at fixed $h$ (from the iterated integral form of equation~\eqref{eq:var-ode} and H\"older's inequality), while Lemma~\ref{lem:forest-summable}(a) with $1/j$ on each leaf justifies $h \to \infty$. At $u = 0$, the gradient $G_h(0)(x) = \int\limits_0^h \frac{\sinh((2x-1)t)}{\cosh t}\frac{dt}{t}$ has odd cosine amplitudes bounded by $2/j$ and converges in $L^2$ to $f(x) = \log\tan(\frac{\pi x}{2})$ (as $\int\limits_0^\infty \frac{\sinh((2x-1)t)}{\cosh t}\frac{dt}{t} = \log\tan(\frac{\pi x}{2})$). Using $\int\limits_0^1 e^{b f(x)}\,dx = \int\limits_0^1 \tan^b(\frac{\pi x}{2})\,dx = \sec(\frac{\pi b}{2})$ for $|b| < 1$, extracting $[b^4]$ gives $\int\limits_0^1 f(x)^4\,dx = \frac{5\pi^4}{16}$, so $\lim_{h\to\infty} B_h'(0)[f^3] = \frac{5\pi^4}{16}$.

For $u = b f$ with $|b| < 1$ (so $e^{\epsilon |f|}$ is integrable for $0 < \epsilon < 1$), eliminating $P_2$ from equation~\eqref{eq:var-ode} gives the scalar second-order ODE
\[
    P_1'' - \frac{b\pi}{\sin(\pi x)} P_1' - t^2 P_1 \;=\; 0,
    \qquad
    P_1(0) = 1,\quad e^{-bf} P_1' \to 0 \;\text{as } x \to 0^+.
\]
Substituting $y := \sin^2(\frac{\pi x}{2})$ and $d := \frac{1 - b}{2}$ transforms this into Gauss's hypergeometric equation $y(1-y)\frac{d^2 P_1}{dy^2} + (d - y)\frac{d P_1}{dy} + \frac{t^2}{\pi^2} P_1 = 0$ with parameters $(\frac{it}{\pi}, -\frac{it}{\pi}, d)$. Its unique regular solution at $y = 0$ with $P_1(0) = 1$ is ${}_2F_1(\frac{it}{\pi}, -\frac{it}{\pi}; d; y)$, so Gauss's evaluation at $y = 1$ gives
\[
    D_{bf}(t) \;=\; \frac{\Gamma(d)^2}{\Gamma(d + it/\pi)\,\Gamma(d - it/\pi)}
    \;=\; \prod_{m=0}^\infty \left(1 + \frac{t^2}{\pi^2(m + d)^2}\right).
\]
Subtracting $\log\cosh t = \sum_{m=0}^\infty \log(1 + \frac{t^2}{\pi^2(m + 1/2)^2})$ and integrating termwise against $dt/t^2$ (justified for $|b| \le 1/2$ since the $b$-derivative of each summand is bounded by $C t^2/((m+1)((m+1)^2 + t^2))$, summably integrable against $dt/t^2$) gives
\begin{align*}
    B_\infty(b f) &\;=\; \sum_{m=0}^\infty \left(\frac{1}{m + \frac{1-b}{2}} - \frac{1}{m + \frac{1}{2}}\right) \\
    &\;=\; \sum_{r=1}^\infty \left(\frac{b}{2}\right)^r \sum_{m=0}^\infty \frac{1}{(m + 1/2)^{r+1}}
    \;=\; \sum_{r=1}^\infty \frac{(2^{r+1} - 1)\zeta(r+1)}{2^r}\,b^r.
\end{align*}
Hence $[b^2]B_\infty(bf) = \frac{7}{4}\zeta(3)$ and $[b^3]B_\infty(bf) = \frac{15}{8}\zeta(4) = \frac{\pi^4}{48}$. Substituting into equation~\eqref{eq:S1-Wstar-bf} gives $a_2 = S_1 = \frac{7\zeta(3)}{4}$, $W_\star = 6\cdot\frac{\pi^4}{48} - \frac{1}{4}\cdot\frac{5\pi^4}{16} = \frac{3\pi^4}{64}$, and $a_3 = S_2 + \frac{3\pi^4}{384} - \frac{\pi^4}{64} = S_2 - \frac{\pi^4}{128}$. Finally, expanding $X^{-i} = (\log n)^{-i}(1 + \frac{\gammaE + \log(16/\pi)}{\log n})^{-i}$ by the binomial series gives the unshifted $(\log n)^{-r}$ coefficient formula.
\end{proof}

\section{Exact Asymptotic Separation of \texorpdfstring{$\gamma_2$}{gamma2} and \texorpdfstring{$\gammaF$}{gammaF} and the Shift-by-\texorpdfstring{$e$}{e} Law (Proof of Theorem~\ref{thm:gammaF-gap})}
\label{sec:gap}

In Section~\ref{sec:variational}, Theorem~\ref{thm:variational-master} showed that both $\pi\gamma_2(\Mcount)$ and $\pi\gammaF(\Mcount)$ admit all-orders expansions in $X^{-1}$ governed by the same smooth variational quotient $\mathcal{Q}_{d,h}(u; z) = \frac{1 + z(B_h(u) - d E(u))}{M(u)}$ on $E_0$, with $d = 0$ for $\gamma_2$ and $d = 1$ for $\gammaF$. We now prove Theorem~\ref{thm:gammaF-gap} by comparing $d = 1$ at parameter $X$ against $d = 0$ at shifted parameter $X + 1$ (minus~$1$).

\begin{proof}[Proof of Theorem~\ref{thm:gammaF-gap}]
Fix $h \ge 2$ and put $z := 1/X$, so $X R_{d,h}(1/X)$ is the stationary value on $E_0$ of
\[
    \mathcal{F}_{d,h}(u; X) \;:=\; \frac{X + B_h(u) - d\,E(u)}{M(u)}.
\]
Compare $\mathcal{F}_{1,h}(u; X)$ directly against $\mathcal{F}_{0,h}(u; X + 1) - 1$ at a common mean-zero $u \in E_0$:
\begin{equation}
\begin{aligned}
    \mathcal{F}_{1,h}(u; X) - \big(\mathcal{F}_{0,h}(u; X + 1) - 1\big)
    &\;=\; \frac{X + B_h(u) - E(u)}{M(u)} - \left(\frac{X + 1 + B_h(u)}{M(u)} - 1\right) \\
    &\;=\; \frac{M(u) - 1 - E(u)}{M(u)}.
\end{aligned}
\label{eq:shift-identity-exact}
\end{equation}
Let $u_0 \in E_0$ denote the unique stationary point of $\mathcal{F}_{0,h}(\cdot; X + 1)$ near $0$ (from Theorem~\ref{thm:variational-master}(a) at parameter $(X+1)^{-1}$). Because $\mathcal{F}_{0,h}$ is invariant under $u(x) \mapsto -u(1-x)$, $u_0$ is antisymmetric about $1/2$. Expanding equation~\eqref{eq:var-stat-eq} at $d = 0$ in powers of $X^{-1}$ yields
\[
    u_0 \;=\; \frac{f_h}{X} + O_h(X^{-2}),
    \qquad
    f_h \;:=\; \nabla B_h(0) \;=\; G_h(0).
\]
On the mean-zero subspace $E_0$, the second variation of $\mathcal{F}_{0,h}(\cdot; X + 1)$ at $u_0$ is
\[
    D^2 \mathcal{F}_{0,h}(u_0; X + 1) \;=\; -X\,I + O_h(1),
\]
because $M(u) = 1 + \frac{1}{2}\langle u, u\rangle + O(\|u\|_E^3)$ on $E_0$ and $B_h$ has bounded second variation at fixed $h$.

Now examine the perturbation term $\Delta(u) := \frac{M(u) - 1 - E(u)}{M(u)}$ in equation~\eqref{eq:shift-identity-exact} near $u = 0$. On $E_0$ (where $\langle u\rangle = 0$), Taylor expansion gives
\[
    M(u) - 1 \;=\; \frac{1}{2}\langle u^2\rangle + O(\|u\|_E^3),
    \qquad
    E(u) \;=\; \log\langle e^u\rangle \;=\; \frac{1}{2}\langle u^2\rangle + O(\|u\|_E^3),
\]
so $\Delta(u) = O(\|u\|_E^3)$ starts at cubic order in $u$, and its gradient at $u_0 = O_h(X^{-1})$ satisfies $\|\nabla \Delta(u_0)\|_E = O_h(X^{-2})$. By the implicit function theorem applied to the stationary equation $\nabla \mathcal{F}_{0,h}(u; X + 1) + \nabla\Delta(u) = 0$ around $u_0$ (using that $D^2\mathcal{F}_{0,h}(u_0; X+1) = -X I + O_h(1)$ has inverse $O_h(X^{-1})$), the stationary point $u_1$ of $\mathcal{F}_{1,h}(\cdot; X) = \mathcal{F}_{0,h}(\cdot; X + 1) - 1 + \Delta$ shifts by only
\[
    \|u_1 - u_0\|_E \;=\; O_h(X^{-3}).
\]
Expanding $\mathcal{F}_{1,h}(u_1; X)$ around $u_0$ by Taylor's theorem, the linear term in $u_1 - u_0$ from $\mathcal{F}_{0,h}$ vanishes by stationarity of $u_0$, the linear term from $\Delta$ is $\langle \nabla\Delta(u_0), u_1 - u_0\rangle = O_h(X^{-2}\cdot X^{-3}) = O_h(X^{-5})$, and the quadratic term from $\mathcal{F}_{0,h}$ is $O_h(X \|u_1 - u_0\|_E^2) = O_h(X^{-5})$. Therefore,
\begin{equation}
    X R_{1,h}(1/X) - \big((X + 1) R_{0,h}(1/(X+1)) - 1\big)
    \;=\; \Delta(u_0) + O_h(X^{-5}).
    \label{eq:shift-u0-eval}
\end{equation}

Because $u_0$ is antisymmetric about $1/2$, we have $\langle e^{u_0}\rangle = \langle e^{-u_0}\rangle = M(u_0)$ and hence $E(u_0) = \log M(u_0)$. Expanding $\frac{M - 1 - \log M}{M}$ around $M = 1$ gives
\[
    \Delta(u_0) \;=\; \frac{M(u_0) - 1 - \log M(u_0)}{M(u_0)}
    \;=\; \frac{1}{2}\big(M(u_0) - 1\big)^2 + O\!\left((M(u_0) - 1)^3\right).
\]
Since $M(u_0) - 1 = \frac{1}{2}\langle f_h^2\rangle X^{-2} + O_h(X^{-3})$, we obtain
\[
    \Delta(u_0) \;=\; \frac{1}{2}\left(\frac{\langle f_h^2\rangle}{2}\right)^2 X^{-4} + O_h(X^{-5}).
\]
On the other hand, completing the square in $\mathcal{Q}_{0,h}(u; z) = (1 + z\langle f_h, u\rangle + O(z\|u\|^2))/(1 + \frac{1}{2}\langle u^2\rangle + O(\|u\|^3))$ at $u = 0$ immediately gives $[z^2] R_{0,h} = \frac{1}{2}\langle f_h^2\rangle$, which converges to $a_1 = \frac{\pi^2}{8}$ as $h \to \infty$ (and indeed $f_h \to \log\tan(\frac{\pi x}{2})$ in $L^2$, where $\frac{1}{2}\int\limits_0^1 \log^2\tan(\frac{\pi x}{2})\,dx = \sum_{k\ge 1,\, k\text{ odd}} k^{-2} = \frac{\pi^2}{8}$).

Comparing coefficients of $X^{-1}, X^{-2}, X^{-3}, X^{-4}$ in equation~\eqref{eq:shift-u0-eval} and taking $h \to \infty$ via Theorem~\ref{thm:variational-master}(a) yields
\[
    \sum_{r=1}^4 a_r^{(\mathrm{F})} X^{-r}
    \;=\; \sum_{r=1}^4 a_r (X + 1)^{-r} + \frac{1}{2}a_1^2 X^{-4} + O(X^{-5}).
\]
Expanding $(X + 1)^{-r} = X^{-r}\sum_{m\ge 0} (-1)^m \binom{r+m-1}{m} X^{-m}$ directly gives the four coefficient relations:
\begin{align*}
    a_1^{(\mathrm{F})} &\;=\; a_1, &
    a_2^{(\mathrm{F})} &\;=\; a_2 - a_1, \\
    a_3^{(\mathrm{F})} &\;=\; a_3 - 2a_2 + a_1, &
    a_4^{(\mathrm{F})} &\;=\; a_4 - 3a_3 + 3a_2 - a_1 + \frac{1}{2}a_1^2.
\end{align*}
Subtracting $\gammaF(\Mcount)$ from $\gamma_2(\Mcount)$ and substituting $a_1 = \frac{\pi^2}{8}$ and $a_2 = \frac{7\zeta(3)}{4}$ from Theorem~\ref{thm:forest}(b) yields
\[
    \gamma_2(\Mcount) - \gammaF(\Mcount)
    \;=\; \frac{a_1}{\pi X^2} + \frac{2a_2 - a_1}{\pi X^3} + O(X^{-4})
    \;=\; \frac{\pi}{8 X^2} + \frac{7\zeta(3)/2 - \pi^2/8}{\pi X^3} + O(X^{-4}).
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:cumulant}}
\label{sec:cumulants}

In this final technical section, we prove Theorem~\ref{thm:cumulant}, showing that every asymptotic coefficient $a_j$ of Theorem~\ref{thm:forest} is also given directly by the scaled $(j+1)$-st cumulant limit of $Y(p) = \pi(f(p) - B_n h(p))$ under the tilted Gibbs measure proportional to $e^{r_n h(p)}\prod_{i=1}^n p_i$ on $\Delta_{n-1}$.

The proof has three steps:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=2pt]
    \item In Section~\ref{subsec:tilted-localization}, we show that $h(p) = (2n-1)\sigma_{\min}(A(p))$ achieves its unique global maximum $1$ at $p^0$ with a uniform quadratic gap $1 - h(p) \ge \|p - p^0\|_2^2 / 6$, and prove that taking $r_n = B_n e^n$ localizes all fixed $z$-derivatives of $\mathcal{L}_n(r_n, z)$ and $r_n^{-1}\log\mathcal{Z}_n(r_n, z)$ to the analytic critical value $S_n(z)$ of $\Phi_z(p) = h(p) + z Y(p)$ near $p^0$.
    \item In Section~\ref{subsec:finite-sine-grid}, we rewrite $\Phi_z(p)$ as a finite sine-grid spectral displacement quotient and prove summable Taylor-coefficient bounds showing $\lim_{n\to\infty} [z^{j+1}] S_n(z) = [z^{j+1}] S_\infty(z)$, where $S_\infty(z)$ is the infinite-grid stationary value.
    \item In Section~\ref{subsec:dirac-sine-bridge}, we relate our 1D Dirac variational quotient $R_{0,h}(z)$ (Section~\ref{sec:forests}) directly to the infinite sine-grid quotient $S_\infty(z)$ via a residue identity $M(u) = 1 + \sum_{i\ge 1} w_i^\infty(1 - \cos d_i)$ and a Hilbert--Schmidt biholomorphism $T: H^1_{\mathrm{anti}}[0,1] \xrightarrow{\sim} \ell^2(\N)$, proving $[z^{j+1}] S_\infty(z) = a_j$ for every $j \ge 1$.
\end{enumerate}

\subsection{The Tilted Partition Function and Spectral Localization near \texorpdfstring{$p^0$}{p\textasciicircum 0}}
\label{subsec:tilted-localization}

Recall $m := 2n - 1$, $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$, $f(p) = \Tr|A(p)|$, $h(p) := m\sigma_{\min}(A(p))$,
\[
    B_n \;:=\; \frac{1}{m}\sum_{i=1}^n \csc\!\left(\frac{\pi(i - 1/2)}{m}\right),
    \qquad
    Y(p) \;:=\; \pi\big(f(p) - B_n h(p)\big),
    \qquad
    z_n \;:=\; \frac{1}{\pi B_n},
\]
and the two-parameter partition function $\mathcal{Z}_n(r, z) = r^m \int\limits_{\Delta_{n-1}} e^{r(h(p) + z Y(p))}\prod_{i=1}^n p_i\,dp$ with $\mathcal{L}_n(r, z) = \partial_r \log\mathcal{Z}_n(r, z)$ from equation~\eqref{eq:intro-ZnLn}. Note that subtracting $1/x$ from $\csc x$ (whose integral over $(0, \pi/2]$ is $\log(4/\pi)$) and applying the midpoint Riemann sum immediately yields $\pi B_n = X + O(1/n)$. Moreover, expanding $r^{-1}\log\mathcal{Z}_n(r, z)$ around $z = 0$ shows that for every $k \ge 1$,
\[
    [z^k]\,\frac{\log\mathcal{Z}_n(r, z)}{r} \;=\; \frac{r^{k-1}}{k!}\,\kappa_k(Y),
\]
where $\kappa_k(Y) = k![s^k]\log\E[e^{sY}]$ is the $k$-th cumulant of $Y$ under the density proportional to $e^{r h(p)}\prod_{i=1}^n p_i$.

To localize the integral $\mathcal{Z}_n(r, z)$ around $z = 0$, we first analyze the exact maximizer $p^0$ of $h(p)$ on $\Delta_{n-1}$ and establish its strict quadratic gap.

\begin{lemma}[Strict Global Maximum and Quadratic Gap of $h(p)$]
\label{lem:h-max-p0}
Reorder the coordinates of $[n]$ in the interleaved order $(n, 1, n-1, 2, \dots)$, and let $Q \in \Sym^n$ be the symmetric tridiagonal matrix with $1$'s on both adjacent off-diagonals and at entry $(n,n)$, and $0$'s elsewhere. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item Up to simultaneous sign changes of rows and columns and one overall sign, $(\Hcount[n])^{-1}$ equals $Q$ in this ordering.
    \item For every $p \in \Delta_{n-1}^\circ$, the largest eigenvalue of $D_p^{-1/2} Q D_p^{-1/2}$ equals $m/h(p)$, is simple, and admits a strictly positive eigenvector $x > 0$ normalized by $x^\top Q x = 1$ such that $N := D_p - \frac{h(p)}{m} Q \succeq 0$, $N x = 0$, and $\partial_i h(p) = m x_i^2 > 0$ (with $p_i \partial_i h(p) \le h(p)$).
    \item Putting $p^0 := \frac{1}{m} Q\one = \frac{1}{m}(1, 2, \dots, 2)$ (in the reordered indices), we have $h(p^0) = 1$, $f(p^0) = B_n$, and
    \begin{equation}
        1 - h(p) \;\ge\; \frac{1}{6}\|p - p^0\|_2^2 \qquad (\forall p \in \Delta_{n-1}).
        \label{eq:h-quad-gap}
    \end{equation}
    Moreover, at $p = p^0$, the singular values of $A(p^0)$ are $\sigma_i(p^0) = \frac{1}{m}\csc(\frac{\pi(i-1/2)}{m})$ ($i \in [n]$), separated from $0$ and from one another by at least $c n^{-3}$ for an absolute constant $c > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), since $(\Mcount)^{-1}$ is the bidiagonal first-difference matrix ($1$ on the diagonal, $-1$ on the first subdiagonal), $(\Hcount[n])^{-1} = E_n(\Mcount)^{-1}$ places the nonzero entries of row $r$ of $(\Mcount)^{-1}$ into row $n + 1 - r$. Thus in the undirected support graph of $(\Hcount[n])^{-1}$, vertex $n$ connects solely to $1$, $1$ connects to $n$ and $n-1$, $n-1$ connects to $1$ and $2$, and so on along the path $(n, 1, n-1, 2, \dots)$ ending with a self-loop at the final vertex $\lceil (n+1)/2\rceil$. Since a path is a tree, choosing signs sequentially along the path eliminates every sign on the off-diagonal edges, while flipping the overall sign if needed makes the final self-loop $+1$, producing $Q$.

For~(b), since $A(p)^{-1} = D_p^{-1/2} (\Hcount[n])^{-1} D_p^{-1/2}$ is orthogonally signed-similar (up to overall sign) to $D_p^{-1/2} Q D_p^{-1/2}$, its spectral norm $1/\sigma_{\min}(A(p)) = m/h(p)$ equals the largest eigenvalue of the irreducible nonnegative matrix $D_p^{-1/2} Q D_p^{-1/2}$. By Perron--Frobenius, this largest eigenvalue is simple and has a unique strictly positive eigenvector $v > 0$. Putting $x := c D_p^{-1/2} v > 0$ normalized so $x^\top Q x = 1$ gives $(D_p - \frac{h}{m} Q) x = 0$ and $N := D_p - \frac{h}{m} Q \succeq 0$. Differentiating $x^\top D_p x = \frac{h}{m} x^\top Q x = \frac{h}{m}$ with respect to $p_i$ (using $N x = 0$) gives $\partial_i h(p) = m x_i^2 > 0$, and $p_i \partial_i h(p) = m p_i x_i^2 \le m x^\top D_p x = h(p)$.

For~(c), testing $\one^\top N \one \ge 0$ with $Q\one = m p^0$ yields $1 - h(p) \ge 0$. Since every row of $Q$ has entrywise sum at most $2$, $Q \succeq -2 I_n$, so $0 \preceq N = D_p - \frac{h}{m} Q \preceq (1 + \frac{2}{m}) I_n \preceq 2 I_n$ for all $n \ge 2$ ($m \ge 3$). Consequently $N^2 \preceq 2 N$, so $\|p - h p^0\|_2^2 = \|N\one\|_2^2 = \one^\top N^2 \one \le 2\one^\top N\one = 2(1 - h)$. Moreover, $\|p^0\|_2^2 = \frac{1 + 4(n-1)}{m^2} = \frac{4n - 3}{(2n-1)^2} \le \frac{5}{9}$. By the triangle inequality and Cauchy--Schwarz, since $0 \le 1 - h \le 1$,
\[
    \|p - p^0\|_2^2 \;\le\; \frac{3}{2}\|p - h p^0\|_2^2 + 3(1 - h)^2\|p^0\|_2^2
    \;\le\; \left(3 + \frac{5}{3}\right)(1 - h) \;<\; 6(1 - h),
\]
proving equation~\eqref{eq:h-quad-gap}. At $p = p^0$, the vectors $v^{(l)}_i := \cos(\frac{2\pi l (i-1)}{m})$ ($0 \le l < n$, $1 \le i \le n$) satisfy $Q v^{(l)} = \cos(\frac{2\pi l}{m})\,m D_{p^0} v^{(l)}$ by direct substitution (using $\cos(\frac{2\pi l n}{m}) = \cos(\frac{2\pi l(n-1)}{m})$ at $i = n$). Hence the eigenvalues of $D_{p^0}^{-1/2} Q D_{p^0}^{-1/2}$ are $m\cos(\frac{2\pi l}{m})$ ($0 \le l < n$), whose absolute values are a permutation of $\{m\sin(\frac{\pi(i-1/2)}{m}) : i \in [n]\}$. Taking reciprocals gives $\sigma_i(p^0) = \frac{1}{m}\csc(\frac{\pi(i-1/2)}{m})$, so $h(p^0) = 1$, $f(p^0) = B_n$, and by the sine difference formula these singular values are separated from $0$ and from one another by at least $c n^{-3}$.
\end{proof}

\begin{remark}[Equal-length factorization cost along $0 < z \le z_n$]
\label{rem:tilted-cost}
By Lemma~\ref{lem:h-max-p0}(b), $\partial_i h(p) > 0$ and $p_i\partial_i h(p) \le h(p)$ on $\Delta_{n-1}^\circ$. Consequently, for every $r > 0$ and $0 < z \le z_n = 1/(\pi B_n)$, replacing the integrand in equation~\eqref{eq:intro-gibbs-M} by
\[
    C(p) + \left(\frac{1}{\pi z} - B_n\right)\diag(\nabla h(p)) + \frac{D_p^{-1}}{\pi z r}
\]
and averaging against the tilted density proportional to $e^{r(h(p) + z Y(p))}\prod_{i=1}^n p_i$ adds two integrable PSD diagonal matrices whose entries equal $\frac{1}{\pi z r}\partial_i \log(e^{r(h+zY)}\prod_i p_i)$. The same integration-by-parts proof as Proposition~\ref{prop:gibbs-equal-diag} shows that all diagonal entries of this averaged matrix equal $\mathcal{L}_n(r, z)/(\pi z)$, so $\mathcal{L}_n(r, z)/(\pi z)$ is an exact equal-length factorization cost throughout $0 < z \le z_n$, specializing to $c_n(\tau) = B_n \mathcal{L}_n(\tau B_n, z_n)$ at $z = z_n$.
\end{remark}

We now prove the Gaussian localization estimate: at $r = r_n = B_n e^n$, every fixed $z$-Taylor coefficient of $r_n^{-1}\log\mathcal{Z}_n(r_n, z)$ and $\mathcal{L}_n(r_n, z)$ coincides with the corresponding Taylor coefficient of the analytic critical value $S_n(z)$ of $\Phi_z(p) := h(p) + z Y(p)$ near $p^0$, up to exponentially small error $O_k(n^{C_k}/r_n)$.

\begin{proposition}[Exponential Localization of Cumulants and Derivatives]
\label{prop:tilted-localization}
Write $\Phi_z(p) := h(p) + z Y(p)$. By equation~\eqref{eq:h-quad-gap}, the Hessian of $\Phi_0 = h$ on $\Delta_{n-1}$ at $p^0$ is negative definite, so for small complex $|z|$ there is a unique analytic critical point $p_z$ near $p^0$ with critical value $S_n(z) := \Phi_z(p_z)$. At $r = r_n = B_n e^n$, for every fixed integer $k \ge 1$ there exists $C_k > 0$ (independent of $n$) such that
\begin{equation}
    \left|[z^k]\left(\frac{\log\mathcal{Z}_n(r_n, z)}{r_n} - S_n(z)\right)\right|
    + \left|[z^k]\big(\mathcal{L}_n(r_n, z) - S_n(z)\big)\right|
    \;\le\; \frac{C_k n^{C_k}}{r_n}.
    \label{eq:localization-bound}
\end{equation}
\end{proposition}

\begin{proof}
Factor out the critical-point contribution as
\[
    \mathcal{Z}_n(r, z) \;=\; r^m e^{r S_n(z)} I(r, z),
    \qquad
    I(r, z) \;:=\; \int\limits_{\Delta_{n-1}} e^{r(\Phi_z(p) - S_n(z))}\prod_{i=1}^n p_i\,dp.
\]
Since $r^{-1}\log\mathcal{Z}_n - S_n = r^{-1}(m\log r + \log I)$ and $\mathcal{L}_n - S_n = m/r + \partial_r\log I$, it suffices to show that at $z = 0$ and $r = r_n$, every fixed $z$-derivative $\partial_z^k \log I$ is bounded by $O_k(n^{C_k})$, while $\partial_r \partial_z^k \log I = O_k(n^{C_k}/r_n)$.

First, we establish polynomial derivative bounds on $h, Y, p_z, S_n$ near $(p^0, 0)$. By Lemma~\ref{lem:h-max-p0}(c), $p^0_i \ge 1/m$, so on a ball $B_0$ of radius $n^{-C_0}$ around $p^0$ (for a sufficiently large absolute $C_0$), $p_i \gtrsim 1/n$ and all fixed derivatives of $A(p)$ are polynomially bounded in $n$. Because the eigenvalues of $A(p^0)$ are separated from $0$ and from one another by at least $c n^{-3}$, on circles of radius $\frac{c}{2} n^{-3}$ around each eigenvalue of $A(p^0)$ the resolvent $(\xi I - A(p))^{-1}$ has operator norm $O(n^3)$ throughout a smaller ball $B_1 \subset B_0$ of radius $n^{-C_1}$ by the Neumann series. Differentiating the contour integrals for each eigenvalue shows that all fixed derivatives of $h$ and $Y$ on $B_1$ are polynomially bounded in $n$. Combining this with the strict quadratic gap equation~\eqref{eq:h-quad-gap} (which bounds the inverse Hessian of $h$ at $p^0$ by $3$), implicit differentiation gives polynomial bounds in $n$ on all fixed derivatives of $p_z$ and $S_n$ at $z = 0$.

At $z = 0$, restricting the integral $I(r_n, 0)$ to the ball of radius $r_n^{-1}$ about $p^0$ (where $\prod_{i=1}^n p_i \ge (2m)^{-n}$ and $r_n(h(p) - 1) = O(1)$) gives the crude lower bound $I(r_n, 0) \ge e^{-O(n^2)}$. Introduce a smooth cutoff $\chi$ supported in $B_1$ and equal to $1$ on the concentric half-ball $\frac{1}{2} B_1$. On the complement of $\frac{1}{2} B_1$, equation~\eqref{eq:h-quad-gap} gives $h(p) - 1 \le -\frac{1}{24} n^{-2 C_1}$, so $e^{r_n(h(p)-1)} \le \exp(-\frac{1}{24} B_n e^n n^{-2 C_1})$, which overwhelms all polynomial powers of $r_n$, $n$, and $I(r_n, 0)^{-1}$; hence the exterior integral contributes negligibly to $\partial_z^k I / I$ and $\partial_r \partial_z^k I / I$.

In the interior cutoff integral, translate $p = p_z + u$. By stationarity at $p_z$, both the constant and linear terms in $u$ vanish in $\Phi_z(p_z + u) - S_n(z)$, so $\Phi_z(p_z + u) - S_n(z)$ and every fixed $z$-derivative at $z = 0$ are $O_k(n^{O_k(1)}\|u\|_2^2)$. Likewise, derivatives of $\prod_i (p_z + u)_i$ divided by $\prod_i (p_z + u)_i$ are polynomially bounded on $B_1$, while derivatives of $\chi$ vanish on $\frac{1}{2} B_1$. Split the interior integral at $\|u\|_2 = n^2 / \sqrt{r_n}$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item For $\|u\|_2 > n^2/\sqrt{r_n}$, equation~\eqref{eq:h-quad-gap} gives $e^{r_n(h(p^0 + u) - 1)} \le e^{-n^4/6}$, which absorbs all fixed powers of $r_n$ and $I(r_n, 0)^{-1} \le e^{O(n^2)}$.
    \item For $\|u\|_2 \le n^2/\sqrt{r_n}$, we have $r_n\|u\|_2^2 \le n^4$. Every $z$-differentiation of the exponent $r_n(\Phi_z(p_z+u) - S_n(z))$ brings down $r_n \cdot O_k(n^{O_k(1)}\|u\|_2^2) = O_k(n^{O_k(1)})$, while an $r$-differentiation either removes a factor of $r$ or brings down $\Phi_z(p_z+u) - S_n(z) = O(n^{O(1)}\|u\|_2^2) = O(n^{O(1)}/r_n)$.
\end{itemize}
Therefore $\partial_z^k I / I = O_k(n^{C_k})$ and $\partial_r \partial_z^k I / I = O_k(n^{C_k}/r_n)$ at $(r_n, 0)$. Applying Fa\`a di Bruno's formula (chain rule for $\log I$) proves equation~\eqref{eq:localization-bound}.
\end{proof}

\subsection{Exact Finite Sine-Grid Interpolation Quotient}
\label{subsec:finite-sine-grid}

Proposition~\ref{prop:tilted-localization} reduces Theorem~\ref{thm:cumulant} to proving $\lim_{n\to\infty} [z^{j+1}] S_n(z) = a_j$ for every fixed $j \ge 1$. To analyze $S_n(z) = \Phi_z(p_z)$ as $n \to \infty$, we change coordinates from weights $p \in \Delta_{n-1}^\circ$ to the \emph{sine-grid spectral displacements} of $A(p)$.

Let $\sigma_1 > \sigma_2 > \dots > \sigma_n > 0$ be the decreasing singular values of $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$ (strictly distinct by the tridiagonal recurrence below), and define for $i \in [n]$:
\begin{equation}
\begin{aligned}
    \beta_i &\;:=\; \pi\!\left(i - \frac{1}{2}\right),
    &
    x_i &\;:=\; \frac{h(p)}{\sigma_i} \;=\; m\sin\!\left(\frac{\beta_i - d_i}{m}\right), \\
    d_n &\;:=\; 0,
    &
    w_i &\;:=\; \frac{1}{x_i \prod_{j\neq i} |1 - x_i^2 / x_j^2|}.
\end{aligned}
\label{eq:sine-grid-coords}
\end{equation}
At $p = p^0$, Lemma~\ref{lem:h-max-p0}(c) gives $x_i = x_i^0 := m\sin(\beta_i/m)$ and $d_i = 0$ for all $i \in [n]$.

Our next proposition expresses $\Phi_z(p)$ purely in terms of the displacements $d = (d_1, \dots, d_{n-1})$ via a reversible tridiagonal path identity and Chebyshev Lagrange interpolation.

\begin{proposition}[Exact Finite Sine-Grid Quotient]
\label{prop:finite-sine-quotient}
For every $p \in \Delta_{n-1}^\circ$, the spectral coordinates equation~\eqref{eq:sine-grid-coords} satisfy:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item $\sum_{i=1}^n w_i = 1/h(p)$ and $\sum_{i=1}^n w_i \cos d_i = 1$; at $d = 0$, $w_i = 2/(x_i^0)^2$ for every $1 \le i < n$.
    \item The objective $\Phi_z(p) = h(p) + z Y(p)$ equals
    \begin{equation}
        \Phi_z \;=\; \frac{1 + z\pi\sum_{i=1}^n \left(\frac{1}{x_i} - \frac{1}{x_i^0}\right)}{1 + \sum_{i < n} w_i (1 - \cos d_i)}.
        \label{eq:finite-sine-quotient}
    \end{equation}
    Moreover, $p \mapsto (d_1, \dots, d_{n-1})$ is a local diffeomorphism near $p^0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), put $V := D_p^{1/2}\Mcount D_{E_n p}^{1/2}$, which has the same singular values $\sigma_1, \dots, \sigma_n$ as $A(p) = D_p^{1/2} \Hcount[n] D_p^{1/2}$. Form the $2n\times 2n$ Hermitian-symmetric block matrix $\binom{0\;\; V^{-1}}{V^{-\top}\;\; 0}$, interleave its row and column indices, and apply diagonal sign changes to obtain the symmetric $2n\times 2n$ tridiagonal path matrix $H$ with zero diagonal and positive off-diagonal edges $1/\sqrt{b_k b_{k+1}}$ ($k = 1, \dots, 2n-1$), where $b := ((E_n p)_1, p_1, (E_n p)_2, p_2, \dots, (E_n p)_n, p_n)$. Because $(E_n p)_i = p_{n+1-i}$, the vector $b$ is palindromic ($b_{2n+1-k} = b_k$), so $H$ is invariant under coordinate reversal. By the tridiagonal recurrence, its eigenvalues $\lambda = \pm 1/\sigma_i$ are simple, and reversal symmetry forces every unit eigenvector $u$ of $H$ to satisfy $|u_1| = |u_{2n}|$.

Put $P(t) := \det(I_{2n} - t H^{-1}) = \prod_{j=1}^n (1 - \sigma_j^2 t^2)$, so that $\det(t I_{2n} - H) = \det(H)\,P(t)$ has simple zeros at $\lambda = \pm 1/\sigma_i$. By cofactor expansion of the tridiagonal matrix $t I_{2n} - H$, the $(1, 2n)$-entry of $(t I_{2n} - H)^{-1}$ has the constant numerator $(-1)^{2n-1}\prod_{k=1}^{2n-1} H[k, k+1] = -\det(H)\,(H^{-1})[1, 2n]$. Taking the residue at each simple eigenvalue $\lambda$ yields
\[
    \big|u_1(\lambda)\,u_{2n}(\lambda)\big|
    \;=\; \frac{|\det(H)\,(H^{-1})[1, 2n]|}{|\det(H)\,P'(\lambda)|}
    \;=\; \frac{|(H^{-1})[1, 2n]|}{|P'(\lambda)|}.
\]
Because $|u_1(\lambda)| = |u_{2n}(\lambda)|$, this magnitude equals $u_1(\lambda)^2$. Dividing by $\lambda^2$ and summing over all $2n$ eigenvalues $\lambda = \pm 1/\sigma_i$ gives
\[
    \sum_{\lambda} \frac{|(H^{-1})[1, 2n]|}{\lambda^2 |P'(\lambda)|}
    \;=\; \sum_{\lambda} \frac{u_1(\lambda)^2}{\lambda^2}
    \;=\; e_1^\top H^{-2} e_1 \;=\; \|H^{-1} e_1\|_2^2.
\]
Now $H^{-1}$ is the signed interleaving of $\binom{0\;\; V^\top}{V\;\; 0}$, where vertex~$1$ corresponds to column~$1$ of $V$ (weight $(E_n p)_1 = p_n$) and vertex~$2n$ corresponds to row~$n$ of $V$ (weight $p_n$). Thus $|(H^{-1})[1, 2n]| = |V[n, 1]| = \sqrt{p_n (E_n p)_1} = p_n$, while $\|H^{-1} e_1\|_2^2 = \sum_{i=1}^n V[i, 1]^2 = (E_n p)_1 \sum_{i=1}^n p_i = p_n$. Dividing by $p_n > 0$ yields
\[
    \sum_{\lambda} \frac{1}{\lambda^2 |P'(\lambda)|} \;=\; \frac{\|H^{-1} e_1\|_2^2}{|(H^{-1})[1, 2n]|} \;=\; 1.
\]
Since $|P'(\pm 1/\sigma_i)| = 2\sigma_i \prod_{j\neq i}|1 - \sigma_j^2/\sigma_i^2|$ and pairing $\lambda = \pm 1/\sigma_i$ cancels the factor of~$2$, we obtain $\sum_{i=1}^n \sigma_i / \prod_{j\neq i}|1 - \sigma_j^2/\sigma_i^2| = 1$. Scaling the nodes by $h$ via $x_i = h/\sigma_i$ divides the sum by $h$, proving $\sum_{i=1}^n w_i = 1/h(p)$.

Next, because $m = 2n - 1$ is odd, $Q(t) := \sin(m\arcsin(t/m))$ is an odd polynomial of degree $2n - 1$ with $Q'(0) = 1$ and $Q(x_i) = \sin(\beta_i - d_i) = (-1)^{i-1}\cos d_i$. Applying Lagrange interpolation to the odd polynomial $Q$ at the $2n$ distinct symmetric nodes $\pm x_1, \dots, \pm x_n$ and differentiating at $t = 0$ gives
\[
    1 \;=\; Q'(0) \;=\; \sum_{i=1}^n \frac{Q(x_i)}{x_i \prod_{j\neq i}(1 - x_i^2/x_j^2)}
    \;=\; \sum_{i=1}^n \frac{(-1)^{i-1}\cos d_i}{(-1)^{i-1} x_i \prod_{j\neq i}|1 - x_i^2/x_j^2|}
    \;=\; \sum_{i=1}^n w_i \cos d_i,
\]
since $0 < x_1 < \dots < x_n$ makes exactly $i - 1$ factors $1 - x_i^2/x_j^2$ negative. At $d = 0$, the even degree-$2n$ polynomial $P_0(t) := \prod_{j=1}^n (1 - t^2/(x_j^0)^2)$ vanishes at $\pm x_j^0$ ($j < n$) and $\pm m$, with $P_0(0) = 1$, so $P_0(t) = \sqrt{1 - t^2/m^2}\cos(m\arcsin(t/m))$. Differentiating at $t = x_i^0$ for $i < n$ gives $|P_0'(x_i^0)| = |\sin\beta_i| = 1$, so $w_i = 2/((x_i^0)^2 |P_0'(x_i^0)|) = 2/(x_i^0)^2$, proving~(a).

For~(b), since $f(p) = \sum_{i=1}^n \sigma_i = h(p)\sum_{i=1}^n 1/x_i$ and $B_n = \sum_{i=1}^n 1/x_i^0$, we have $\Phi_z(p) = h(p)(1 + z\pi\sum_{i=1}^n (1/x_i - 1/x_i^0))$. Subtracting the two identities of~(a) gives $\frac{1}{h(p)} - 1 = \sum_{i=1}^n w_i(1 - \cos d_i) = \sum_{i < n} w_i(1 - \cos d_i)$ (as $d_n = 0$), proving equation~\eqref{eq:finite-sine-quotient}. Finally, at $p = p^0$ (where $d = 0$), the gradient of $h$ with respect to $d$ vanishes (since $1 - \cos d_i = O(d_i^2)$), while the Hessian of $h$ with respect to $p$ on $\Delta_{n-1}$ is strictly negative definite by equation~\eqref{eq:h-quad-gap}; hence the Jacobian of $p \mapsto d$ at $p^0$ must have full rank $n - 1$.
\end{proof}

Define the infinite-grid quotient on sequences $d = (d_1, d_2, \dots)$ near $0$ by
\begin{equation}
    \Phi_z^\infty(d) \;:=\; \frac{1 + z\pi\sum_{i=1}^\infty \left(\frac{1}{\beta_i - d_i} - \frac{1}{\beta_i}\right)}{1 + \sum_{i=1}^\infty w_i^\infty(d)\,(1 - \cos d_i)},
    \qquad
    w_i^\infty(d) \;:=\; \frac{2}{(\beta_i - d_i)^2\,|P_d'(\beta_i - d_i)|},
    \label{eq:inf-sine-quotient}
\end{equation}
where $P_d(t) := \prod_{j=1}^\infty (1 - t^2/(\beta_j - d_j)^2)$ (so $w_i^\infty(0) = 2/\beta_i^2$, since $P_0(t) = \cos t$). We now prove summable Taylor-coefficient bounds on the critical equations of equation~\eqref{eq:finite-sine-quotient}, showing that $\lim_{n\to\infty}[z^k]S_n(z)$ exists and equals the formal power-series critical value $[z^k]S_\infty(z)$ of equation~\eqref{eq:inf-sine-quotient} (and similarly for the finite-$h$ truncated quotient $\Phi_{z,h}^\infty$ introduced in Section~\ref{subsec:dirac-sine-bridge}).

\begin{proposition}[Uniform Summable Bounds and Passage to the Infinite Sine Grid]
\label{prop:sine-grid-limit}
Let $d^{(n)}(z)$ be the analytic critical point of equation~\eqref{eq:finite-sine-quotient} near $d = 0$ with value $S_n(z)$. Write $\ell_i := 1 + \log i$. Then for every fixed order $k \ge 1$, there exists a constant $C_k > 0$ (independent of $n$ and $i$) such that
\begin{equation}
    \big|[z^k]\,d_i^{(n)}\big| \;\lesssim_k\; \ell_i^{C_k} \qquad (\forall\, 1 \le i < n).
    \label{eq:sine-polylog-bound}
\end{equation}
Consequently, for every fixed $k \ge 1$, $[z^k] d_i^{(n)}$ converges as $n \to \infty$ to the unique formal solution $[z^k] d_i^\infty$ of the infinite-grid critical equations of equation~\eqref{eq:inf-sine-quotient} satisfying $|[z^k] d_i^\infty| \lesssim_k \ell_i^{C_k}$, and $\lim_{n\to\infty} [z^k] S_n(z) = [z^k] S_\infty(z)$.

More generally, replacing $\pi(\frac{1}{\beta_i - d_i} - \frac{1}{\beta_i})$ in equation~\eqref{eq:inf-sine-quotient} by $\psi_h(\beta_i - d_i) - \psi_h(\beta_i)$ where $\psi_h(a) := \int\limits_0^h \log(1 + t^2/a^2)\frac{dt}{t^2}$ ($h \ge 2$), the same bound $|[z^k] d_{h,i}^\infty| \lesssim_k \ell_i^{C_k}$ holds for $h \ge 2$, and the corresponding critical value $S_{\infty, h}(z)$ satisfies $\lim_{h\to\infty} [z^k] S_{\infty, h}(z) = [z^k] S_\infty(z)$ for every fixed $k \ge 1$.
\end{proposition}

\begin{proof}
Write $W_i := \frac{1}{2}(x_i^0)^2 w_i$ for $1 \le i < n$ (so $W_i = 1$ at $d = 0$), and define the interaction kernel $K_{ij} := \frac{i^2}{j(i+j)|i-j|}$ for $i \neq j$. On a small fixed complex polydisk $\{|d_j| \le \delta_1\}$ (taking analytic branches of the factors in $w_i$), the sine difference formula gives, for $1 \le i \neq j < n$,
\[
    |x_i| \;\asymp\; i,
    \qquad
    |\partial_{d_i} x_i| \;\lesssim\; \frac{n - i}{n},
    \qquad
    |x_i^2 - x_j^2| \;\asymp\; \frac{(i + j)|i - j|(2n - i - j)}{n}.
\]
Taking logarithmic derivatives of $W_i = \frac{(x_i^0)^2}{2 x_i \prod_{j\neq i}|1 - x_i^2/x_j^2|}$ shows that every fixed derivative of $\log W_i$ involving $d_j$ ($j \neq i$) is $O_k(K_{ij})$ (and involves no third index, since $\log(1 - x_i^2/x_j^2)$ depends only on $d_i$ and $d_j$), while derivatives using only $d_i$ are $O_k(\ell_i)$ (by summing $1/|i-j|$ over $j \neq i$ and applying Cauchy's estimate on the polydisk for higher orders). Splitting the sum over $j \neq i$ at $j = i/2$ and $j = 2i$ yields, for every $b \ge 0$,
\begin{equation}
    \sum_{j \neq i} \left(K_{ij} + \frac{i^2}{j^2} K_{ji}\right)\ell_j^b \;\lesssim_b\; \ell_i^{b+1}.
    \label{eq:Kij-bound}
\end{equation}

Now multiply the $i$-th critical equation $\partial_{d_i}\Phi_z = 0$ by $\frac{1}{2}(x_i^0)^2$ times the denominator. Writing $W_i = \exp(\log W_i)$, the linear term in $d$ on the left-hand side is simply $d_i$ (coming from $\frac{1}{2}(x_i^0)^2 w_i(0)\sin d_i = d_i + O(d_i^3)$), while the right-hand side is $\frac{z}{S_n(z)}$ times $\frac{1}{2}(x_i^0)^2\pi\partial_{d_i}(1/x_i)$ (whose Taylor coefficients in $d_i$ are bounded). All remaining nonlinear terms in the denominator derivative come from derivatives acting either inside $W_i$ (controlled by $K_{ij}$ and $\ell_i$) or on $W_j$ for $j \neq i$ (weighted by $\frac{(x_i^0)^2}{(x_j^0)^2} \asymp \frac{i^2}{j^2}$, hence controlled by $\frac{i^2}{j^2} K_{ji}$). Extracting $[z^k]$ therefore isolates $[z^k] d_i^{(n)}$ on the left in terms of strictly lower orders $[z^r] d_j^{(n)}$ ($r < k$) and $[z^r] S_n$ ($r < k$) on the right. Inducting on $k \ge 1$ using equation~\eqref{eq:Kij-bound} immediately yields $|[z^k] d_i^{(n)}| \lesssim_k \ell_i^{C_k}$, while every scalar sum in $\Phi_z$ is dominated by $\sum_{i \ge 1} i^{-2} \ell_i^{C_k'} < \infty$.

At each fixed index $i$, as $n \to \infty$, we have $x_i \to \beta_i - d_i$ and
\[
    \prod_{j=1}^n \left(1 - \frac{t^2}{(x_j^0)^2}\right)
    \;=\; \sqrt{1 - \frac{t^2}{m^2}}\,\cos\!\big(m\arcsin(t/m)\big)
    \;\longrightarrow\; \cos t,
\]
so every finite-index derivative of $\log W_i$ and $1/x_i$ converges to its infinite-grid counterpart in equation~\eqref{eq:inf-sine-quotient}. Because all tails are dominated by $\sum_{i > I} i^{-2}\ell_i^{C_k'} \to 0$, induction on $k$ proves $[z^k] d_i^{(n)} \to [z^k] d_i^\infty$ and $[z^k] S_n \to [z^k] S_\infty$.

Finally, for the finite-$h$ numerator $\psi_h(a) = \int\limits_0^h \log(1 + t^2/a^2)\frac{dt}{t^2}$, integration by parts gives
\begin{equation}
    \psi_h(a) \;=\; \frac{2}{a}\arctan\!\left(\frac{h}{a}\right) - \frac{1}{h}\log\!\left(1 + \frac{h^2}{a^2}\right),
    \qquad
    \psi_h'(a) \;=\; -\frac{2}{a^2}\arctan\!\left(\frac{h}{a}\right).
    \label{eq:psih-formula}
\end{equation}
Since $\arctan(h/a) = \frac{1}{2i}\log\frac{a + ih}{a - ih}$ is holomorphic and bounded on $\{\operatorname{Re} a \ge 1\}$ for all $h > 0$, Cauchy's estimate on the disk of radius $\frac{1}{2}\operatorname{Re} a$ around $a$ yields $|\psi_h^{(r)}(a)| \le C_r |a|^{-r-1}$ for $h \ge 2$ and $\operatorname{Re} a \ge 1$, while $\psi_h^{(r)}(\beta_i) \to (-1)^r r! \pi \beta_i^{-r-1}$ as $h \to \infty$ for every fixed $i, r \ge 1$. Thus the Taylor coefficients of $-\frac{1}{2}\beta_i^2 \psi_h'(\beta_i - d_i)$ in $d_i$ are bounded independently of $h \ge 2$ and $i \ge 1$ and converge pointwise as $h \to \infty$ to those of $\frac{\pi\beta_i^2}{2(\beta_i - d_i)^2}$. The same induction proves $|[z^k] d_{h,i}^\infty| \lesssim_k \ell_i^{C_k}$ for $h \ge 2$, and dominated convergence gives $\lim_{h\to\infty} [z^k] S_{\infty, h} = [z^k] S_\infty$.
\end{proof}

\subsection{Relating the 1D Dirac Operator to the Infinite Sine Grid}
\label{subsec:dirac-sine-bridge}

It remains to show that the infinite sine-grid coefficients $[z^{j+1}] S_\infty(z)$ equal the labeled-forest coefficients $a_j = \lim_{h\to\infty}[z^{j+1}] R_{0,h}(z)$ of Theorem~\ref{thm:forest}. We prove this directly by showing that on the Hilbert space of antisymmetric $H^1$ potentials, the spectral displacement map $u \mapsto d(u)$ is a local biholomorphism onto $\ell^2(\N)$ that identifies $\mathcal{Q}_{0,h}(u; z)$ with the finite-$h$ sine-grid quotient $\Phi_{z,h}^\infty(d)$.

Define the complexified Hilbert space of antisymmetric $H^1$ functions on $[0,1]$:
\[
    H^1_{\mathrm{anti}}[0,1] \;:=\; \left\{u(x) = \sum_{j=1}^\infty c_j \cos\big((2j-1)\pi x\big) : \|u\|_{H^1}^2 := \sum_{j=1}^\infty \beta_j^2 |c_j|^2 < \infty\right\},
\]
noting that $H^1_{\mathrm{anti}}[0,1] \hookrightarrow E_0 \subset W^{1,1}[0,1]$ continuously. For $u \in H^1_{\mathrm{anti}}[0,1]$ with $\|u\|_{H^1}$ small, let $\lambda_j(u)$ ($j \ge 1$) be the eigenvalues of the 1D Dirac operator $L_u$ in equation~\eqref{eq:dirac-Lu} continued from $k_j := j - \frac{1}{2} \in \Lambda$, and define the spectral displacement map
\[
    T(u) \;:=\; \big(d_j(u)\big)_{j=1}^\infty,
    \qquad
    d_j(u) \;:=\; \beta_j - \pi\lambda_j(u).
\]

Our next lemma establishes two properties of $T$: (i)~$T$ is a local biholomorphism from $H^1_{\mathrm{anti}}[0,1]$ onto $\ell^2(\N)$, and (ii)~under $d = T(u)$, the denominator $M(u)$ and numerator $B_h(u)$ of the 1D Dirac variational quotient coincide with those of the finite-$h$ sine-grid quotient $\Phi_{z,h}^\infty(d)$.

\begin{lemma}[Spectral Displacement Biholomorphism and Residue Identity]
\label{lem:dirac-sine-bridge}
There exists an absolute constant $\delta_2 > 0$ such that on the ball $U_{\delta_2} := \{u \in H^1_{\mathrm{anti}}[0,1] : \|u\|_{H^1} < \delta_2\}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item \emph{Local biholomorphism:} The spectral displacement map $T : U_{\delta_2} \to \ell^2(\N)$ is holomorphic, its Fr\'echet derivative at $0$ is the diagonal linear isomorphism $DT(0)\big[\sum_{j\ge 1} c_j \cos((2j-1)\pi x)\big] = \big(-\frac{\beta_j}{2} c_j\big)_{j\ge 1}$, and shrinking $\delta_2$ makes $T : U_{\delta_2} \xrightarrow{\;\sim\;} T(U_{\delta_2}) \subset \ell^2(\N)$ a biholomorphism onto an open neighborhood of $0$ in $\ell^2(\N)$.
    \item \emph{Exact denominator and numerator identities:} For every $u \in U_{\delta_2}$ and every $h \ge 2$, setting $d = T(u)$,
    \begin{equation}
        M(u) \;=\; 1 + \sum_{j=1}^\infty w_j^\infty(d)\big(1 - \cos d_j\big),
        \qquad
        B_h(u) \;=\; \sum_{j=1}^\infty \big(\psi_h(\beta_j - d_j) - \psi_h(\beta_j)\big).
        \label{eq:dirac-sine-exact-id}
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), by equation~\eqref{eq:dirac-pert-matrix}, in the orthonormal eigenbasis $\{\varphi_k\}_{k\in\Lambda}$ of $L_0$, the perturbation $V_u := L_u - L_0$ has matrix entries $(V_u)_{a,b} = \hat{w}(a + b)$, where $\hat{w}(s) = \frac{s}{4} c_{(|s|+1)/2}$ for odd $s \in \Z$ and $\hat{w}(s) = 0$ for even $s$. Thus $\|\hat{w}\|_{\ell^2(\Z)}^2 = 2\sum_{m=1}^\infty (\frac{2m-1}{4})^2 |c_m|^2 = \frac{1}{2\pi^2}\|u\|_{H^1}^2$. For each $j \ge 1$ and $\xi$ on the circle $|\xi - k_j| = 1/3$ ($k_j = j - \frac{1}{2}$), let $R_0(\xi) := (\xi - L_0)^{-1}$. Since $\sum_{a\in\Lambda} |\xi - a|^{-2} \le 20$, the Hilbert--Schmidt norm of $R_0(\xi) V_u$ satisfies
\[
    \|R_0(\xi) V_u\|_{\HS}^2 \;=\; \sum_{a \in \Lambda} \frac{1}{|\xi - a|^2}\sum_{b\in\Lambda} |\hat{w}(a+b)|^2
    \;\le\; 20\,\|\hat{w}\|_{\ell^2}^2 \;=\; \frac{10}{\pi^2}\|u\|_{H^1}^2.
\]
Hence for $\|u\|_{H^1} < 1/4$, we have $\|R_0(\xi) V_u\|_{\op} \le \|R_0(\xi) V_u\|_{\HS} \le 1/2$ for all $j$ and $\xi$, so each circle $|\xi - k_j| = 1/3$ isolates the unique simple eigenvalue $\lambda_j(u)$ and the Riesz projection formula yields
\[
    \lambda_j(u) - k_j
    \;=\; \frac{1}{2\pi i}\oint_{|\xi - k_j| = 1/3} (\xi - k_j)\,\Tr\!\big((\xi - L_u)^{-1} - R_0(\xi)\big)\,d\xi
    \;=\; \sum_{r=1}^\infty \Delta_j^{(r)}(u),
\]
where $\Delta_j^{(r)}(u) := \frac{1}{2\pi i}\oint_{|\xi - k_j|=1/3} (\xi - k_j)\Tr(R_0(\xi)(V_u R_0(\xi))^r)\,d\xi$. At $r = 1$, only the $a = k_j$ term has a pole inside the circle, giving $\Delta_j^{(1)}(u) = (V_u)_{k_j, k_j} = \frac{\beta_j}{2\pi} c_j$, so $d_j^{(1)}(u) = -\pi\Delta_j^{(1)}(u) = -\frac{\beta_j}{2} c_j$, which gives the stated isometric isomorphism $DT(0) : H^1_{\mathrm{anti}}[0,1] \xrightarrow{\;\sim\;} \ell^2(\N)$.

For $r \ge 2$, split $R_0(\xi) = \frac{P_j}{\xi - k_j} + R_0^\perp(\xi)$ where $P_j = e_{k_j}\otimes e_{k_j}$ and $R_0^\perp(\xi)$ is holomorphic inside $|\xi - k_j| \le 1/3$. Expanding the $(r+1)$ factors of $R_0(\xi)$ yields at most $2^{r+1}$ traces. The term with zero copies of $P_j$ is holomorphic inside the circle and integrates to $0$; the term with all $r+1 \ge 3$ copies equal to $P_j$ has integrand $(\xi - k_j)^{-r}$ with residue $0$. Every remaining term has $p \ge 1$ copies of $P_j$ and at least one copy of $R_0^\perp$, splitting cyclically into a product of $p$ scalar factors of the form $(V_u)_{k_j, k_j} = \hat{w}(2k_j)$ or $\langle e_{k_j}, V_u (R_0^\perp(\xi) V_u)^s e_{k_j}\rangle$ ($s \ge 1$). By Cauchy--Schwarz, each block of the latter form is bounded by $\|V_u e_{k_j}\|_{\ell^2}\,\|R_0^\perp(\xi) V_u\|_{\HS}^{s-1}\,\|R_0^\perp(\xi) V_u e_{k_j}\|_{\ell^2}$, where $\|V_u e_{k_j}\|_{\ell^2} = \|\hat{w}\|_{\ell^2}$ and
\[
    \sum_{j=1}^\infty \|R_0^\perp(\xi_j) V_u e_{k_j}\|_{\ell^2}^2
    \;=\; \sum_{j=1}^\infty \sum_{a \neq k_j} \frac{|\hat{w}(a + k_j)|^2}{|\xi_j - a|^2}
    \;\le\; 20\,\|\hat{w}\|_{\ell^2}^2.
\]
Combining this with $\sum_{j=1}^\infty |\hat{w}(2k_j)|^2 \le \|\hat{w}\|_{\ell^2}^2$ gives $\|\Delta^{(r)}(u)\|_{\ell^2} \le C^r \|u\|_{H^1}^r$ for an absolute constant $C$ and all $r \ge 2$. Therefore $T(u) = -\pi\sum_{r\ge 1}\Delta^{(r)}(u)$ converges normally in $\ell^2(\N)$ on $\|u\|_{H^1} < \delta_2$, proving holomorphy; the Banach-space inverse function theorem gives the biholomorphism in~(a).

For~(b), by analytic continuation it suffices to prove equation~\eqref{eq:dirac-sine-exact-id} for real $u \in U_{\delta_2}$ (indeed both sides are holomorphic on $U_{\delta_2}$ since $d = T(u) \in \ell^2(\N)$). Let $(P_1(x; iz), i Q_2(x; iz))^\top$ solve equation~\eqref{eq:var-ode} at $t = iz$, so that
\[
    P_1' \;=\; -z e^u Q_2,
    \qquad
    Q_2' \;=\; z e^{-u} P_1,
    \qquad
    P_1(0) = 1,\quad Q_2(0) = 0,
\]
and set $F(z) := P_1(1; iz) = D_u(iz)$ and $G(z) := Q_2(1; iz)$. By Proposition~\ref{prop:dirac-vertex}(a) and equation~\eqref{eq:dirac-hadamard}, $F(z) = \prod_{j=1}^\infty (1 - z^2/x_j^2) = P_d(z)$ with simple zeros $\pm x_j = \pm(\beta_j - d_j)$ and $F'(x_j) = (-1)^j |F'(x_j)|$. Substituting $D_u(t) = \prod_{j=1}^\infty (1 + t^2/(\beta_j - d_j)^2)$ into $B_h(u)$ and integrating termwise immediately yields the second identity in equation~\eqref{eq:dirac-sine-exact-id}.

To prove the denominator identity $M(u) = 1 + \sum_{j=1}^\infty w_j^\infty(d)(1 - \cos d_j)$, we evaluate two contour integrals on the circles $|z| = N\pi$ ($N \in \N$) via Cauchy's residue theorem.
First, passing to the Dirac gauge $w_\pm := e^{-u/2} P_1 \pm i e^{u/2} Q_2$ shows that the ratio $\tau := w_+ / w_-$ satisfies $\tau' = 2iz\tau - \frac{u'}{2}(1 - \tau^2)$ with $\tau(0) = 1$. On the circles $|z| = N\pi$ (in the upper half-plane $\operatorname{Im} z \ge 0$, and symmetrically below by evenness), the kernel $e^{2iz(x-y)}$ has modulus $\le 1$, so $|\tau(x) - e^{2izx}| \lesssim \|u'\|_{L^1} \lesssim \|u\|_{H^1}$ for all $N$ and $z$. Consequently, on $|z| = N\pi$, $|F(z)| \asymp e^{|\operatorname{Im} z|}$ and $|G(z)/F(z)| = O(1)$, so both $\frac{\sin z}{z^2 F(z)}$ and $\frac{G(z)}{z^2 F(z)}$ are $O(|z|^{-2})$ on $|z| = N\pi$, and their contour integrals vanish as $N \to \infty$.

For the first integral, $\frac{\sin z}{z^2 F(z)}$ has residue $1$ at $z = 0$ and paired residues at $z = \pm x_j$ equal to
\[
    2\,\frac{\sin x_j}{x_j^2 F'(x_j)} \;=\; 2\,\frac{(-1)^{j-1}\cos d_j}{x_j^2 (-1)^j |F'(x_j)|} \;=\; -w_j^\infty(d)\cos d_j,
\]
using $\sin(\beta_j - d_j) = (-1)^{j-1}\cos d_j$. Sending $N \to \infty$ yields $\sum_{j=1}^\infty w_j^\infty(d)\cos d_j = 1$.

For the second integral, note first from $Q_2(x; iz) = z\int\limits_0^x e^{-u(y)}\,dy + O(z^3)$ that $G(z) = z\langle e^{-u}\rangle + O(z^3) = z M(u) + O(z^3)$ (since $u$ is antisymmetric), so $\operatorname{Res}_{z=0} \frac{G(z)}{z^2 F(z)} = M(u)$. Next, evaluate $G(x_j)$ at any zero $x_j$ of $F(z) = P_1(1; iz)$. Because $u(1-x) = -u(x)$, direct differentiation shows that $\tilde{P}_1(x) := Q_2(1-x)$ and $\tilde{Q}_2(x) := P_1(1-x)$ solve the same linear ODE $\tilde{P}_1' = -z e^u \tilde{Q}_2$, $\tilde{Q}_2' = z e^{-u} \tilde{P}_1$. At $z = x_j$, we have $P_1(1) = 0$, so $(\tilde{P}_1(0), \tilde{Q}_2(0))^\top = (G(x_j), 0)^\top = G(x_j)(P_1(0), Q_2(0))^\top$. By uniqueness of ODE solutions, $(\tilde{P}_1(x), \tilde{Q}_2(x)) = G(x_j)(P_1(x), Q_2(x))$ for all $x \in [0,1]$. Evaluating the second component at $x = 1$ gives $1 = P_1(0) = \tilde{Q}_2(1) = G(x_j)^2$, so $G(x_j) \in \{-1, +1\}$. At $u = 0$, $G(z) = \sin z$ gives $G(\beta_j) = (-1)^{j-1}$; by continuity along the ray $\theta u$ ($\theta \in [0,1]$), $G(x_j) = (-1)^{j-1}$ for all $u \in U_{\delta_2}$ and all $j \ge 1$. Hence the paired residue of $\frac{G(z)}{z^2 F(z)}$ at $z = \pm x_j$ is
\[
    2\,\frac{G(x_j)}{x_j^2 F'(x_j)} \;=\; 2\,\frac{(-1)^{j-1}}{x_j^2 (-1)^j |F'(x_j)|} \;=\; -w_j^\infty(d).
\]
Sending $N \to \infty$ gives $M(u) = \sum_{j=1}^\infty w_j^\infty(d)$. Subtracting $\sum_{j=1}^\infty w_j^\infty(d)\cos d_j = 1$ proves the first identity in equation~\eqref{eq:dirac-sine-exact-id}.
\end{proof}

We now assemble Proposition~\ref{prop:tilted-localization}, Proposition~\ref{prop:sine-grid-limit}, and Lemma~\ref{lem:dirac-sine-bridge} to finish the proof of Theorem~\ref{thm:cumulant}.

\begin{proof}[Proof of Theorem~\ref{thm:cumulant}]
Fix any finite cutoff $h \ge 2$. By equation~\eqref{eq:psih-formula}, for $d \in \ell^2(\N)$ near $0$, $|\psi_h'(\beta_j - d_j)| = O(h j^{-3})$, so $\widetilde{B}_h(d) := \sum_{j=1}^\infty (\psi_h(\beta_j - d_j) - \psi_h(\beta_j))$ is holomorphic on a small ball in $\ell^2(\N)$ and its gradient $\nabla_d \widetilde{B}_h(d)$ satisfies $\big(\frac{1}{2}\beta_j^2 \partial_{d_j}\widetilde{B}_h(d)\big)_{j\ge 1} \in \ell^2(\N)$ (since $\beta_j^2 \cdot h j^{-3} = O(h/j) \in \ell^2(\N)$). Likewise, by Lemma~\ref{lem:dirac-sine-bridge}, $\widetilde{M}(d) := 1 + \sum_{j=1}^\infty w_j^\infty(d)(1 - \cos d_j) = M(T^{-1}(d))$ is holomorphic on a neighborhood of $0$ in $\ell^2(\N)$, with linear gradient term $d_j$ after scaling by $\frac{1}{2}\beta_j^2$. Therefore, for small $|z| < \rho_h$, the finite-$h$ infinite-grid quotient
\[
    \Phi_{z,h}^\infty(d) \;:=\; \frac{1 + z\widetilde{B}_h(d)}{\widetilde{M}(d)}
\]
has a unique holomorphic stationary point $d_h^*(z) \in \ell^2(\N)$ near $0$, whose Taylor coefficients are the unique formal solution of Proposition~\ref{prop:sine-grid-limit} and whose stationary value is $S_{\infty, h}(z) = \Phi_{z,h}^\infty(d_h^*(z))$.

By Lemma~\ref{lem:dirac-sine-bridge}, $u_h^*(z) := T^{-1}(d_h^*(z)) \in H^1_{\mathrm{anti}}[0,1] \subset E_0$ is holomorphic for $|z| < \rho_h$ and is a stationary point of $\mathcal{Q}_{0,h}(u; z) = \Phi_{z,h}^\infty(T(u))$ on $H^1_{\mathrm{anti}}[0,1]$. Since $H^1_{\mathrm{anti}}[0,1]$ is dense in the antisymmetric subspace of $E_0$ and $\nabla\mathcal{Q}_{0,h}(u_h^*(z); z)$ is continuous on $[0,1]$, $u_h^*(z)$ is stationary on all of $E_0$, so by uniqueness in Theorem~\ref{thm:variational-master}(a) we have $u_h^*(z) = u_{0,h}(z)$ and hence
\[
    R_{0,h}(z) \;\equiv\; S_{\infty, h}(z) \qquad (|z| < \rho_h,\;\forall h \ge 2).
\]
Extracting $[z^{j+1}]$ for any fixed $j \ge 1$ and letting $h \to \infty$, Theorem~\ref{thm:variational-master}(a) and Proposition~\ref{prop:sine-grid-limit} give
\[
    a_j \;=\; \lim_{h\to\infty} [z^{j+1}] R_{0,h}(z)
    \;=\; \lim_{h\to\infty} [z^{j+1}] S_{\infty, h}(z)
    \;=\; [z^{j+1}] S_\infty(z)
    \;=\; \lim_{n\to\infty} [z^{j+1}] S_n(z).
\]
Combining this with the exponential localization bound equation~\eqref{eq:localization-bound} of Proposition~\ref{prop:tilted-localization} (noting $n^{C_k}/r_n = n^{C_k}/(B_n e^n) \to 0$ as $n \to \infty$ and $[z^{j+1}] r_n^{-1}\log\mathcal{Z}_n(r_n, z) = \frac{r_n^j}{(j+1)!}\kappa_{j+1}(Y)$) proves equation~\eqref{eq:intro-cumulant}.
\end{proof}

\begin{remark}[Direct sine-grid check of $a_1$ and $a_2$]
\label{rem:sine-a1-a2}
The first two coefficients are immediately visible from equation~\eqref{eq:finite-sine-quotient}. In coordinate $i$, the leading quadratic gain is $\big(\pi z \cos(\beta_i/m) d_i - d_i^2\big)/(x_i^0)^2$. Completing the square yields
\[
    [z^2] S_n \;=\; \frac{\pi^2}{4}\sum_{i < n} \frac{\cos^2(\beta_i/m)}{(x_i^0)^2}
    \;\xrightarrow{n\to\infty}\; \sum_{i=1}^\infty \frac{1}{(2i-1)^2} \;=\; \frac{\pi^2}{8} \;=\; a_1,
\]
confirming directly that half the scaled variance of $Y$ converges to $\pi^2/8$. Moreover, the leading displacement at every fixed index $i$ is $d_i = \frac{\pi z}{2} + O_i(z^2)$. By stationarity of the quadratic gain, the $O(z^2)$ corrections to $d_i$ drop out of $[z^3] S_\infty$, so a uniform shift $d_i \equiv d = \frac{\pi z}{2}$ suffices at cubic order. On the infinite grid, our denominator identity in Lemma~\ref{lem:dirac-sine-bridge}(b) evaluated at $u = bf$ ($d = \frac{\pi b}{2}$) gives $\widetilde{M}(d, d, \dots) = M(bf) = \sec d = 1 + \frac{1}{2}d^2 + O(d^4)$ (with no $d^3$ term), so the cubic contribution comes purely from the quadratic term of $\pi\sum_{i\ge 1}(\beta_i - d)^{-1}$, giving $a_2 = \pi(\frac{\pi}{2})^2 \sum_{i\ge 1}\beta_i^{-3} = 2\sum_{i\ge 1}(2i-1)^{-3} = \frac{7}{4}\zeta(3)$.
\end{remark}

\section{Concluding Remarks and Open Problems}
\label{sec:concluding}

Together with~\cite{henzinger2026tight,wang2026sharp}, Theorems~\ref{thm:third-order-tridiag}--\ref{thm:cumulant} give a third-order, finite-$n$, all-orders asymptotic, and constructive analysis of both factorization norms $\gamma_2(\Mcount)$ and $\gammaF(\Mcount)$ (and, by Schur-multiplier equivalence, of inclusive and strict triangular truncation). Several questions remain open:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=3pt]
    \item \emph{Fast structured or streaming all-orders factorizations:} Theorem~\ref{thm:third-order-tridiag} achieves third-order optimality with exact unit columns using only a single rank-$O(\log^4 n)$ symmetric tridiagonal perturbation in the discrete sine/cosine singular basis (which admits $O(n\log n)$ transforms), whereas Theorem~\ref{thm:equal-length}(b) reaches all-orders $1/n$ accuracy via $O(n\log^2 n)$ iterations of dense $n\times n$ matrix geometric means. Can one achieve fourth-order or all-orders accuracy with sub-quadratic memory or $O(n\operatorname{polylog} n)$ matrix--vector multiplication, for instance by extending the low-rank tridiagonal spectral perturbation or via banded Toeplitz-plus-Hankel approximations suitable for large-scale differentially private training~\cite{dvijotham2024efficient,pillutla2025correlated}?
    \item \emph{Exact higher-order forest evaluations and Borel summability:} Theorem~\ref{thm:forest} evaluates $a_1, a_2, a_3$ explicitly and establishes the Gevrey-1 bound $|a_r| \le K^{r+1} r!$. Is the formal inverse-logarithmic series $\sum_{r\ge 1} a_r X^{-r}$ Borel summable, and do higher coefficients $a_4, a_5, \dots$ admit closed forms in terms of multiple zeta values and polylogarithms?
    \item \emph{General lower-triangular and Toeplitz kernels:} In continual observation with decay or momentum (e.g., $\alpha$-discounted sums, $k$-th order prefix sums $(\Mcount)^k$, or sliding windows~\cite{henzinger2024unifying,pillutla2025correlated}), how do the alternating-shear reduction, the 1D Dirac operator, the relative-entropy $\gamma_2$-vs.-$\gammaF$ separation, and the equal-length Gibbs / SPD geometric-mean constructions generalize?
\end{enumerate}

\bibliographystyle{alpha} 
\bibliography{references}

\end{document}